%% file: main.tex
\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{booktabs,array}
\usepackage{enumitem}
\usepackage{microtype}
\usepackage{xcolor}
\usepackage{xurl}
\usepackage[colorlinks=true,linkcolor=blue!55!black,citecolor=blue!55!black,urlcolor=blue!55!black]{hyperref}

\newcommand{\papertitle}{Thompson's Group $V$ as a Phase of Ising-Weighted Graph Covers}
\hypersetup{pdfauthor={Yusuke Watanabe},pdftitle={Thompson's Group V as a Phase of Ising-Weighted Graph Covers}}

\newtheorem{maintheorem}{Theorem}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{conjecture}[theorem]{Conjecture}

\newtheorem{inputthm}[theorem]{Input}

\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}

\newtheorem{problem}[theorem]{Problem}

\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\numberwithin{equation}{section}

\newcommand{\R}{{\mathbb R}}
\newcommand{\Z}{{\mathbb Z}}
\newcommand{\N}{{\mathbb N}}
\newcommand{\E}{{\mathbb E}}
\renewcommand{\P}{{\mathbb P}}
\newcommand{\Sym}{{\mathfrak S}}
\newcommand{\Fr}{{F}}
\newcommand{\cX}{{\mathcal X}}

\newcommand{\cU}{{\mathcal U}}
\newcommand{\cH}{{\mathcal H}}
\newcommand{\bsigma}{{\boldsymbol\sigma}}
\newcommand{\one}{{\mathbf 1}}
\newcommand{\Fix}{\operatorname{Fix}}
\newcommand{\Sub}{\operatorname{Sub}}
\newcommand{\Tr}{\operatorname{Tr}}
\newcommand{\rk}{\operatorname{rank}}
\newcommand{\sech}{\operatorname{sech}}
\newcommand{\abs}[1]{\lvert#1\rvert}
\newcommand{\norm}[1]{\lVert#1\rVert}
\newcommand{\pB}{p_{\mathrm B}}
\newcommand{\pV}{p_V}
\newcommand{\pG}{p_G}
\newcommand{\lin}{\lambda_{\rm in}}
\newcommand{\lout}{\lambda_{\rm out}}
\newcommand{\Dinf}{D_\infty}

\title{\small Statistical Mechanics on the Space of Graph Covers, VIII\\[0.6em]
\Large\bfseries \papertitle}
\author{Yusuke Watanabe}
\date{}

\begin{document}
\maketitle

\input{sections/abstract}

\tableofcontents

\input{sections/introduction}
\input{sections/setting}
\input{sections/normal}
\input{sections/tests}
\input{sections/linear}
\input{sections/selection}
\input{sections/simple}
\input{sections/chains}
\input{sections/open}

\appendix
\input{appendices/expansion}
\input{appendices/genus-two}

\input{references}
\end{document}

%% file: sections/abstract.tex
\begin{abstract}
Can a random finite graph cover look locally like the regular action
of an infinite group whose every finite action is trivial?  We study
labelled $M$-sheeted covers $H$ of a fixed finite graph, sampled with
probability proportional to $Z_H^{\,q}$, where $Z_H$ is the ferromagnetic
Ising partition function and $q$ grows on the scale of $\log M$.  We choose a base whose
triangles, when filled with discs, present Thompson's group $V$.

Two estimates hold without assuming that $V$ is sofic.
Fix a finite presentation of $V$.  For a permutation tuple on $m$ points,
let $D$ count relator violations and $f$ count common fixed points.
Every word $w$ non-trivial in $V$ fixes at most
$f+C(1+|w|)^{\delta}D$ points, with $C,\delta$ independent of $m$ and $w$.
At most $m!\,e^{o(m)}m^{Cb}$ tuples have $D+f\le b$.

Fix a common real field and a sufficiently small positive uniform coupling.
We identify a threshold $\Lambda$ with the following unconditional property.
At $q=\Lambda\log M+y$ for fixed $y\ge0$, the fraction $x$ of sheets in
one-sheet components (copies of the base) tends to one in probability
under the law on all covers.  For $y>0$ we also determine the power of
$M$ governing the decay of the probability that some component has more
than one sheet.  Given this event, with high probability there is just
one such component and it has the fewest possible violations.

Now assume that $V$ is sofic, as asserted in a preprint of Chaudkhari,
Juschenko and Muliarchyk.  For $q=\lambda\log M$ the tilted local law
concentrates on the regular action of $V$ throughout an open interval
ending at $\Lambda$.  For connected covers this phase persists at all
larger $\lambda$.  In the unrestricted model at $\lambda=\Lambda$, the maximizers
at order $M\log M$ are exactly the mixtures of the regular and trivial
actions.  The unconditional estimate above singles out $x=1$ at order
$M$ even at $y=0$.  We give a convergence criterion
for the second-order limit across the window and relate it to the size
of finite approximations to $V$.

At arbitrary temperature, a strict pressure inequality for fibre products
gives necessary conditions for selection.
\end{abstract}

%% file: sections/introduction.tex
\section{Introduction}\label{sec:intro}

\subsection{Which group actions can a pressure select?}

Let $G$ be a finite connected simple graph with $n$ vertices and cycle rank
$r=\abs{E(G)}-n+1$.  An $M$-sheeted labelled cover $H\to G$ is given by one
permutation of $[M]$ for each edge in a chosen orientation, using its
inverse in the reverse direction.  Choose these permutations independently
and uniformly; after aligning the sheets along a spanning tree it is an
$r$-tuple $\bsigma\in\Sym_M^r$, that is, an action of the free group
$\Fr_r=\pi_1(G)$ on $[M]$.  Pull back to $H$ a ferromagnetic Ising model
with edge couplings $J_e>0$ and a common real field $h$, let $Z_H$ be its
partition function and $p_H=M^{-1}\log Z_H$ the pressure per sheet.  We
tilt the uniform law $\P_0$ by
\[
 \P_q(H)\ \propto\ \P_0(H)\,Z_H^{\,q},\qquad q=q_M,\quad q_M/\log M\to\lambda\in(0,\infty).
\]
At the scale $M\log M$ two quantities compete.  The tilt of a cover with pressure $p$ contributes
$\lambda p+o(1)$ on the logarithmic scale $M\log M$.  To measure the
competing cost, record the stabilizer of a uniform sheet.  Its distribution
$\nu$ is an invariant random subgroup of $\Fr_r$, called the \emph{local law}.
Count the tuples whose local law is close to $\nu$, take the upper or
lower limit of the log count divided by $\log M!$, then shrink the
neighbourhood.  This gives two exponents $h^+(\nu)$ and $h^-(\nu)$.
The upper limit of $(M\log M)^{-1}\log\E_0Z_H^{q_M}$ is the maximum of
\begin{equation}\label{eq:intro-functional}
 \Psi_\lambda(\nu)=\lambda\,p(\nu)+h^+(\nu)-r ,
\end{equation}
where $p(\nu)$ is the pressure of the local law and $h^+$ the upper
counting exponent (Section~\ref{sec:setting}).  Earlier papers of this
series studied the lines $\lambda\mapsto\Psi_\lambda(\nu)$ for explicit
quotients of $\Fr_r$ and the costs $r-h^+(\nu)$ they carry
\cite{watanabe2026partI,watanabe2026partII}.  Part~III
\cite{watanabe2026partIII} interprets the counting exponents.
Part~IV~\cite{watanabe2026partIV} studies the effect of connectivity on $K_4$.
Parts~V and~VI~\cite{watanabe2026partV,watanabe2026partVI} use uniform lifts to study
complex zeros, while Part~VII~\cite{watanabe2026partVII} counts fixed points of
belief propagation on tilted covers.  We use Part~VII only for context.
Here we ask \emph{which group actions can maximize
\eqref{eq:intro-functional}, and in particular which groups can occur as the
single normal quotient $\Fr_r/N$ selected by the model on an open interval
of $\lambda$?}

When the stabilizer law is a point mass $\delta_N$ at a normal subgroup, the
typical cover looks locally like the regular cover with deck group
$\Gamma=\Fr_r/N$, and we write $s^\pm(\Gamma)=h^\pm(\delta_N)$ for the upper and lower sofic
dimensions of $\Gamma$ in the sense of Dykema, Kerr and
Pichot~\cite{dykemaKerrPichot2012sofic}.  Being selected requires that
$\Gamma$ be sofic (otherwise $\delta_N$ is not a limit of finite covers),
and it is natural to guess that it also forces strong finiteness properties.
Subject to the soficity input below, the example of $V$ rules out both
residual finiteness and the existence of a non-trivial finite action as
necessary conditions.

\subsection{The first example}\label{subsec:intro-example}

Thompson's group $V$ is the group of homeomorphisms of the Cantor set
$\{0,1\}^{\N}$ that cut the set into finitely many cylinders and replace the
prefixes of one cylinder partition by those of another.  It is infinite,
simple and finitely presented (Higman~\cite{higman1974finitely}; see
Cannon, Floyd and Parry~\cite{cannonFloydParry1996}), and since every
non-trivial quotient of a simple group is the group itself, every action of
$V$ on a finite set is trivial.  From a finite presentation of $V$ one builds
(Section~\ref{subsec:base}) a finite connected simple graph $G$ whose
$2$-complex $X(G)$, obtained by filling every triangle of $G$ with a disc,
has $\pi_1(X(G))\cong V$.  Fix such a $G$, a common field $h\in\R$, and the
same coupling $J$ on all edges, and write
\[
 t=\tanh J,\qquad a=\sech^2 h .
\]
Let $\omega=\delta_N$ be the local law of the regular action of $V$ ($N$ is
the kernel of $\Fr_r\to V$), $\iota=\delta_{\Fr_r}$ the law of the trivial
action (every sheet a copy of $G$), and
\[
 \pV=p_t(\omega),\qquad \pG=p(\iota)=\log Z_G .
\]
Here $\pV$ denotes the local high-temperature series on the regular
cover (Appendix~\ref{app:expansion}).  It is defined even if $\omega$
is not approximable by finite tuples.
Let $g\ge4$ be the length of a shortest simple cycle of $G$ that is
non-trivial in $V$ and $b_g\ge1$ the number of such cycles.  For a local law
$\eta$ let $d(\eta)$ be the expected number, per sheet, of triangles of $G$
whose lift at that sheet does not close.

\subsection{Results that do not use soficity of \texorpdfstring{$V$}{V}}

The heart of the paper is a pair of estimates on arbitrary finite
permutation tuples that almost satisfy a presentation of $V$.

\begin{maintheorem}[linear estimates for approximate actions of $V$]\label{thm:A}
Fix a finite presentation $\langle S\mid B\rangle$ of $V$.  For a tuple
$\bsigma\in\Sym_m^S$ let
\[
 D(\bsigma)=\sum_{b\in B}\#\{x:b(\bsigma)x\ne x\},\qquad
 f(\bsigma)=\#\{x:\sigma_sx=x\ \forall s\in S\},\qquad H=D+f .
\]
There is a constant $C$ such that:
\begin{enumerate}[label=(\alph*)]
\item for every $m$, every $\bsigma\in\Sym_m^S$ and every word $w$ that is
 non-trivial in $V$,
 \[
  \#\Fix\bigl(w(\bsigma)\bigr)\ \le\ f(\bsigma)+C(1+\abs w)^{\delta}D(\bsigma),
 \]
 where $\delta$ is any exponent with $\delta_V(n)=O(n^\delta)$ for the Dehn
 function of $V$ (for instance $\delta=11$ by Guba~\cite{guba2000polynomial});
\item for all $m\ge1$ and $b\ge0$,
 \[
  \#\{\bsigma\in\Sym_m^S:\ H(\bsigma)\le b\}\ \le\ m!\,e^{o(m)}\,m^{Cb},
 \]
 with $o(m)$ uniform in $b$.
\end{enumerate}
\end{maintheorem}

For a transitive tuple on more than one point, $f=0$.  Part (a)
then bounds the number of unintended returns of a word by the number
of relator violations.  Part (b) bounds the extra logarithmic count
above $\log m!$, the scale of a single orbit under relabelling.
Under Input~\ref{input:CJM} the order in $D$ in (a) is sharp for every
fixed word, and the upper counting exponent has positive right
slope at zero violation density
(Propositions~\ref{prop:sharp} and~\ref{prop:chi}).
The proof (Section~\ref{sec:linear}) replaces a logarithmic loss by a
recursion: a large elementary abelian $2$-subgroup $K\le V$ is first made to
act exactly, using the uniform stability of finite groups of Becker and
Chapman~\cite{beckerChapman2023stability}, the generators of a copy of $V$
commuting with $K$ are then repaired by a majority vote, and finally every
free $K$-orbit is contracted to a point.  The contracted tuple is again an
approximate action of $V$, and its violation count drops by a fixed factor.

With a high-temperature expansion these estimates become statements about
pressures.

\begin{maintheorem}[pressure gaps and the end point]\label{thm:B}
Let $G$ be as in Section~\ref{subsec:intro-example}, fix $h\in\R$, and let
$t=\tanh J>0$ be the common edge parameter.  There are $t_0>0$ and $C$ such
that for $0<t\le t_0$:
\begin{enumerate}[label=(\alph*)]
\item for every approximable local law $\eta$ that puts no mass on one-point
 orbits,
 \[
  \abs{\pV-p(\eta)-(at)^3d(\eta)}\le C\,t^4d(\eta);
 \]
\item $\pG-\pV=b_g(at)^g+O(t^{g+1})$, in particular $\pG>\pV$;
\item let $\Lambda=1/(\pG-\pV)$ and $q_M=\Lambda\log M+y+o(1)$ with a fixed
 $y\ge0$.  Under the tilted law on all covers, the fraction $x$ of sheets
 lying in one-sheet components (sheets fixed by every generator) satisfies,
 for every $\varepsilon>0$,
 $\P_{q_M}(1-x\ge\varepsilon)\le e^{-c_\varepsilon M}$ for large $M$.
\end{enumerate}
\end{maintheorem}

Part (a) separates the loss from failed triangle relations, of order
$t^3d$, from all higher-order effects, including unintended returns,
of order $O(t^4d)$ uniformly as $d\downarrow0$.  Part (c) concerns the
fraction of sheets.  For $y>0$, Corollary~\ref{cor:defect} also gives
the probability that even one non-trivial component remains and shows
that, conditional on this event, a single component with the fewest
possible violations is typical.

\subsection{The input on soficity and the selection of \texorpdfstring{$V$}{V}}

Salo~\cite{salo2021veelike} related the soficity of $V$ to that of
mapping class groups of mixing subshifts of finite type.  Fournier-Facio showed
in an appendix to~\cite{sauerSchesler2026higher} that the higher
Brin--Thompson groups $nV$ are not sofic for large $n$.

\begin{inputthm}[Chaudkhari--Juschenko--Muliarchyk, preprint]\label{input:CJM}
Thompson's group $V$ is sofic~\cite[Theorem~1.1]{chaudkhariJuschenkoMuliarchyk2026sofic}.
Equivalently, for every finite generating set, the local law of the regular
action of $V$ is a limit of local laws of finite permutation tuples.
\end{inputthm}

We treat this assertion as an external hypothesis.  The preprint (version~1, October 2026) gives an explicit construction for $F$ and
describes the modifications for $V$ in Section~6, Theorem~6.1.  We use only the
qualitative existence of approximations; no quantitative feature of the
construction enters the selection theorem.

\begin{maintheorem}[the phase of $V$; conditional on Input~\ref{input:CJM}]\label{thm:C}
In the setting of Theorem~\ref{thm:B}, \emph{assume that $V$ is sofic}.
Then, for every fixed $0<t\le t_0$, with
\[
 \lin(t)=\sup\Bigl\{\frac{h^+(\eta)-1}{\pV-p(\eta)}:\ \eta\ \text{approximable},\ \text{infinite orbits},\ d(\eta)>0\Bigr\},
 \qquad \lout(t)=\frac1{\pG-\pV},
\]
we have $0<\lin<\lout<\infty$ and:
\begin{enumerate}[label=(\alph*)]
\item \emph{connected covers:} $\omega$ maximizes $\Psi_\lambda$ over local laws
 with infinite orbits if and only if $\lambda\ge\lin$, uniquely if
 $\lambda>\lin$;
\item \emph{all covers:} $\omega$ maximizes $\Psi_\lambda$ if and only if
 $\lin\le\lambda\le\lout$, uniquely in the interior; at $\lambda=\lout$
 the maximizers are exactly $(1-x)\omega+x\iota$, $0\le x\le1$, and for
 $\lambda>\lout$ the unique maximizer is $\iota$;
\item for $q_M/\log M\to\lambda$, take $\lambda>\lin$ for connected covers
 and $\lin<\lambda<\lout$ for all covers.  In each case
 \[
  \lim_{M\to\infty}\frac{\log\E_0Z_H^{q_M}}{M\log M}=\lambda\pV+1-r
 \]
 and the empirical local law of the
 tilted cover lies outside any fixed neighbourhood of $\omega$ with
 probability $e^{-\Omega(M\log M)}$;
\item as $t\downarrow0$,
 $\lin=\chi\,(at)^{-3}(1+O(t))$ with $(r-1)/\abs{B_\triangle}\le\chi<\infty$
 ($B_\triangle$ the set of triangles), and $\lout=(1+O(t))/(b_g(at)^g)$.
\end{enumerate}
\end{maintheorem}

\begin{table}[!htbp]
\centering
\small
\begin{tabular}{@{}lll@{}}
\toprule
Range & All covers & Connected covers\\
\midrule
$\lin<\lambda<\lout$ & $\omega$, $L_V$ & $\omega$, $L_V$\\
$\lambda=\lout$ & $(1-x)\omega+x\iota$ for $0\le x\le1$, $L_V=L_G$ & $\omega$, $L_V$\\
$\lambda>\lout$ & $\iota$, $L_G$ & $\omega$, $L_V$\\
\bottomrule
\end{tabular}
\caption{Maximizing local laws and leading exponents
$L_V=\lambda\pV+1-r$ and $L_G=\lambda\pG-r$ at fixed common field and
small $t=\tanh J$, assuming $V$ is sofic (Theorem~\ref{thm:C}).
The table starts strictly above the entry threshold.  At the crossing
the maximizing laws for all covers form a segment.  Independently of
soficity, for
$q_M=\lout\log M+y+o(1)$ with fixed $y\ge0$, the fraction of sheets in
copies of $G$ tends to one (Theorem~\ref{thm:B}(c)).  As $t\downarrow0$,
$\lin\sim\chi/(at)^3$ and $\lout\sim1/(b_g(at)^g)$ with $g\ge4$.}
\label{tab:phase}
\end{table}

Table~\ref{tab:phase} compares the maximizers at order $M\log M$ above
$\lin$.  Connectivity removes the one-sheet components, so the transition
at $\lout$ occurs only in the unrestricted model.

For transitive tuples, $\chi$ is the right derivative at zero of the
upper counting exponent for $d\le u$, extended at $u=0$ by its right limit $1$ (Proposition~\ref{prop:chi}).
Consequently a question raised by the structure of the cases treated
earlier---whether an infinite normal quotient of upper sofic dimension one
selected at a positive finite strength must be $\Z$ or the infinite
dihedral group $\Dinf$---has a negative answer, conditionally on
Input~\ref{input:CJM}: $V$ has sofic dimension one and is neither.  Since
$V$ is finitely presented, the example is consistent with the conjecture
that a normal quotient selected on an open interval is finitely presented
(Conjecture~\ref{conj:IV}).

At the right end point $\lout$ the leading term does not decide between the
mixtures $(1-x)\omega+x\iota$.  Theorem~\ref{thm:B}(c) shows that the next
order selects $x=1$ for nonnegative shifts.  The following theorem
analyses the whole window.  Conjecture~8.1 of Part~I
\cite{watanabe2026partI} predicts a second-order function $S_c$ wherever
the limiting leading term is locally the maximum of two crossing lines.

\begin{maintheorem}[the second-order term at $\lout$; conditional on Input~\ref{input:CJM}]\label{thm:D}
In the setting of Theorem~\ref{thm:C}, write $\Delta=\pG-\pV$,
$\Lambda=\lout=1/\Delta$ and let $p_{\bsigma}$ denote pressure per sheet.
Let $\mathcal R_m$ be the set of
tuples on $m\ge2$ points with no common fixed point, $E(\bsigma)=\Lambda
m(\pV-p_{\bsigma})$, and
\[
 \beta_m=\frac1m\log\Bigl(\frac1{m!}\sum_{\bsigma\in\mathcal R_m}m^{-E(\bsigma)}\Bigr).
\]
Then $\limsup\beta_m\le0$, and Conjecture~\ref{conj:III} holds at $\lout$ if
and only if $\beta_m$ converges to a finite limit $\beta$.  In that case
\[
 S_c\bigl(\pV+x(\pG-\pV)\bigr)=r-1+x(1-\log x)+(1-x)\beta,\qquad0\le x\le1,
\]
and for $q_M=\lout\log M+y+o(1)$ with fixed $y\in\R$ the fraction of sheets
in one-sheet components tends to $\min(1,e^{y(\pG-\pV)-\beta})$.  Moreover
$\liminf_m\beta_m>-\infty$ if and only if, for every finite $E\subset V$, the
sofic profile satisfies $\log\sigma_E(R)=O_E(R)$, and $\beta_m\to0$ if and
only if $\log\sigma_E(R)=o_E(R)$ for every $E$.
\end{maintheorem}

The explicit construction of~\cite{chaudkhariJuschenkoMuliarchyk2026sofic}
gives $\log\sigma_E(R)=O_E(R\log R)$, which does not decide either condition
(Remark~\ref{rem:profile-CJM}).

\subsection{Necessary conditions for selection}

The example sits among general restrictions, valid at every temperature.
The basic tool is a strict comparison under fibre products: if $\nu,\eta$
are local laws and $\nu\wedge\eta$ is the law of the intersection of
independent stabilizers (the fibre product of the covers over $G$), then
\begin{equation}\label{eq:intro-fibre}
 p(\eta)-p(\nu\wedge\eta)\ \ge\ a_w\,R_\eta(w)\bigl(1-R_\nu(w)\bigr)
\end{equation}
for every word $w$, where $R_\eta(w)$ is the probability that $w$ returns to
the root and $a_w>0$ (Theorem~\ref{thm:fibre}).  It refines the non-strict
inequality $p(\nu\wedge\eta)\le p(\eta)$ that follows from Ruozzi's
theorem~\cite{ruozzi2012bethe}.

\begin{maintheorem}[restrictions on selected normal quotients]\label{thm:E}
Fix any base, any finite positive couplings and any common field, and
suppose that the local law of an infinite sofic quotient $\Gamma=\Fr_r/N$
maximizes $\Psi_\lambda$, over all local laws or over those with infinite
orbits, at one finite $\lambda>0$.
\begin{enumerate}[label=(\alph*)]
\item If a subgroup of index $d$ of $\Gamma$ maps onto an infinite sofic
 group $Q$ with non-trivial kernel, then $s^+(\Gamma)>1+(s^+(Q)-1)/d$.
\item If $s^+(\Gamma)=1$, every $g\ne1$ has uniformly boundedly many fixed
 points in all finite transitive $\Gamma$-sets; if moreover a finite index
 subgroup maps onto $\Z$, then $\Gamma\cong\Z$ or $\Dinf$; the same holds if
 a finite index subgroup has an infinite linear image (this case uses a
 proposition from a preprint of Lubotzky and
 Yao~\cite{lubotzkyYao2026nonuniform} and is proved in
 Section~\ref{sec:simple}).
\item If $\Gamma$ is elementary amenable, then $\Gamma\cong\Z$ or $\Dinf$.
\end{enumerate}
\end{maintheorem}

Part (c) does not follow from the strict decrease of $s^+$ under proper
quotients alone: $\Z^2\rtimes C_4$ has no infinite proper quotient, and is
excluded by (a) applied to its subgroup $\Z^2$ of index four.

\begin{maintheorem}[two finite tests at high temperature]\label{thm:F}
Let $\Gamma$ be an infinite sofic group with a finite presentation whose
Dehn function is at most exponential, and consider zero field and a common
small $t$.  Say that $\Gamma$ passes test (F) if the fixed points of every
non-trivial word in every finite transitive tuple are at most
$C^{1+\abs w}(1+D)$, and test (E) if every approximable law with infinite
orbits has $h^+\le1+C\,d$.  If $s^+(\Gamma)=1$ and the regular action of
$\Gamma$ is selected at one small $t$ and one finite $\lambda$, both tests
hold.  Conversely, if both tests hold, then for every base whose filled
triangles present $\Gamma$ and every sufficiently small $t$, the regular
action is the unique maximizer for $\lambda\ge Kt^{-3}$ (connected) and for
$Kt^{-3}\le\lambda\le k_0t^{-4}$ (all covers).
\end{maintheorem}

$\Z$ and $\Dinf$ pass both tests (Proposition~\ref{prop:Z-Dinf}), and
Theorem~\ref{thm:A} shows that $V$ does; the sharper estimates of
Theorem~\ref{thm:B} replace the window $Kt^{-3}\le\lambda\le k_0t^{-4}$ by
the exact interval of Theorem~\ref{thm:C}.  In Section~\ref{sec:simple} we
show that the commutator subgroups of topological full groups of infinite
minimal subshifts---infinite, simple, finitely generated, amenable and not
finitely presented~\cite{matui2006full,juschenkoMonod2013cantor}---can never be
selected, at any temperature, even as vertex groups of a finite graph of
groups with finite edge groups.  The obstruction is an action on another set
with return probabilities arbitrarily close to one.

\subsection{What is proved where}

\begin{center}
\begin{tabular}{@{}p{0.34\textwidth}p{0.6\textwidth}@{}}
\toprule
statement & inputs\\
\midrule
Theorems~\ref{thm:A}, \ref{thm:B}, \ref{thm:E}, \ref{thm:F} & proved here, with
the expansion in Appendix~\ref{app:expansion}. The infinite linear image
case of Theorem~\ref{thm:E}(b) uses the preprint
\cite{lubotzkyYao2026nonuniform}.\\
Theorems~\ref{thm:C}, \ref{thm:D}; Proposition~\ref{prop:sharp} and the constrained-count lower bounds of Proposition~\ref{prop:chi} &
conditional on Input~\ref{input:CJM}\\
Section~\ref{sec:chains} (genus two) & uses Part~II \cite{watanabe2026partII} as stated in Input~\ref{input:genus-two}\\
Conjectures~\ref{conj:III}, \ref{conj:II}, \ref{conj:IV} & open\\
\bottomrule
\end{tabular}
\end{center}

\paragraph{Scope of the Lean formalization.}
The \href{https://github.com/ywatanabex/ising-graph-covers-lean/tree/v1.7.0}{Part~VIII code (v1.7.0)}
uses Lean and Mathlib 4.37.0.  It covers the majority
repair (Lemma~\ref{lem:majority}) and distance estimates given an exact
auxiliary action in Proposition~\ref{prop:exact}.  It verifies the joint
bound on violations and fixed points under orbit contraction
(Proposition~\ref{prop:contraction}) and the induction for the partial
swap (Proposition~\ref{prop:swap-linear}), given the group, averaging,
repair and conjugacy estimates used there.  For Theorem~\ref{thm:C}(a),(b)
it derives the ordering of the thresholds and the classification of
maximizers from the admissibility of the regular law, the orbit
decomposition and the bounds on pressure and counting exponents.
The formalization leaves the soficity input, uniform stability theorem,
general word and counting estimates, pressure expansion and probabilistic
concentration outside its scope.

\subsection{Comparison with known results}

\emph{Sofic dimension.}  For a normal quotient, $h^\pm(\delta_N)$ are the
sofic dimensions of~\cite{dykemaKerrPichot2012sofic}, where they are computed
for amenable groups ($1-1/\abs\Gamma$) and free groups.  The comparison
for equivalence relations in Part~III \cite{watanabe2026partIII} concerns finite
dynamical generating sets of ergodic probability-measure-preserving
relations.  We count tuples directly in Proposition~\ref{prop:irrational}.  Theorem~\ref{thm:A}(b) applied to transitive tuples with $D\le um$ gives the
upper bound $1+Cu$.  Taking $u\downarrow0$ and using the orbit lower
bound gives $s^\pm(V)=1$ under Input~\ref{input:CJM}.  At $u=0$ there
are no transitive tuples of size $m>1$.  What is new is the uniform linear control
in the violation count $D$ over \emph{all} tuples, not only over sofic
approximations, which is what a pressure comparison requires.

\emph{Exact actions and characters.}  Dudko and
Medynets~\cite{dudkoMedynets2012finite} classify the finite factor
representations of the Higman--Thompson groups; in particular the
indecomposable characters of $V$ are the regular one and the trivial one.
Theorem~\ref{thm:A}(a) is a finitary, quantitative statement about tuples
that need not be actions at all: the normalized trace of a non-trivial word
is at most $f/m+C\abs w^\delta d$.

\emph{Stability.}  Becker, Lubotzky and Thom~\cite{beckerLubotzkyThom2018stability}
relate stability in permutations to co-soficity of invariant random
subgroups.  Under Input~\ref{input:CJM}, $V$ fails permutation
stability~\cite[Corollary~1.2]{chaudkhariJuschenkoMuliarchyk2026sofic}.
We use stability only for finite subgroups of $V$, through the theorem
of Becker and Chapman.  Exact actions of $V$ on finite sets are trivial.

\emph{Word maps and covers.}  The fixed points of a word in the permutations
of a random lift are the closed lifts of the corresponding walk (Linial and
Puder~\cite{linialPuder2009words}).  Here the cover is not uniform but
tilted by $Z_H^q$, and the relevant fixed-point statistics are those of the
selected law.

\emph{Bethe bounds.}  Ruozzi~\cite{ruozzi2012bethe} proved that the Bethe
partition function of a log-supermodular model is a lower bound for $Z$ of
the base, via $Z_H\le Z_G^M$ for covers.  Inequality~\eqref{eq:intro-fibre}
is a strict, quantitative version for fibre products, with a loss
proportional to the number of moved sheets along short cycles.

\subsection{Reading order and conventions}

Section~\ref{sec:setting} fixes the model and recalls, with proofs or exact
references to companion papers, the local-law calculus.
Section~\ref{sec:normal} proves Theorem~\ref{thm:E}, Section~\ref{sec:tests}
Theorem~\ref{thm:F}.  The core is Section~\ref{sec:linear}
(Theorem~\ref{thm:A}) and Section~\ref{sec:selection} (Theorems~\ref{thm:B},
\ref{thm:C}, \ref{thm:D}); a reader interested only in $V$ may read
Section~\ref{sec:setting}, then Sections~\ref{sec:linear}
and~\ref{sec:selection}.  Sections~\ref{sec:simple}--\ref{sec:open} compare
the example with other groups and state open problems.

For the cover limits we take $M\to\infty$ with the base, the couplings and the field
fixed; when $t$ appears, it is fixed before $M\to\infty$, and asymptotics in
$t$ refer to the resulting $M$-limits.  Constants $C,c$ depend on the base,
the presentation and the model unless stated otherwise.  Only the genus-two example uses the phase diagram of Part~II.
Input~\ref{input:genus-two} specifies the results needed there.

%% file: sections/setting.tex
\section{Covers, local laws and the selection functional}\label{sec:setting}

\subsection{Covers as actions of a free group}

Let $G$ be a finite connected simple graph, $n=\abs{V(G)}$,
$r=\abs{E(G)}-n+1\ge1$.  Fix a base vertex $o$, a spanning tree $\mathcal T$
and an orientation of the $r$ edges outside $\mathcal T$; then
$\pi_1(G,o)=\Fr_r$ is free on these edges, each read along the tree.  A
labelled $M$-sheeted cover is a choice of a permutation of $[M]$ for one
orientation of each edge, using its inverse in the other direction.
The uniform law $\P_0$ chooses these permutations independently and
uniformly.  Transport the labels at $o$ along $\mathcal T$ so the tree
permutations become identities.  Retaining the original tree permutations
together with the resulting off-tree tuple gives a bijection onto
$\Sym_M^{n-1}\times\Sym_M^r$, since the tree data undo the relabelling.
Forgetting the first factor gives a uniform tuple $\bsigma\in\Sym_M^r$,
which we view as an action of $\Fr_r$ on $[M]$.  The
\emph{holonomy} of a closed walk at $o$ is the permutation $w(\bsigma)$ of
the corresponding reduced word $w$, and $x\in\Fix w(\bsigma)$ if and only if
the lift of the walk starting on sheet $x$ is closed
(cf.~\cite[eq.~(2)]{linialPuder2009words}).  ``All covers'' means $\P_0$,
``connected covers'' means $\P_0$ conditioned on the action being transitive.
Parallel edges and loops are excluded; the base is simple.

The Ising model on $H$ has couplings $J_e>0$ on the lifts of $e$ and a common
field $h\in\R$ at every vertex,
\[
 Z_H=\sum_{\sigma\in\{\pm1\}^{V(H)}}\exp\Bigl(\sum_{xy\in E(H)}J_{xy}\sigma_x\sigma_y+h\sum_x\sigma_x\Bigr),
 \qquad p_H=\frac1M\log Z_H .
\]
For $q\in\R$ the tilted law is $\P_q(H)\propto\P_0(H)Z_H^q$; we always take
$q=q_M$ with $q_M/\log M\to\lambda\in(0,\infty)$.  We write
$s_M=\log M!=M\log M-M+O(\log M)$.

\subsection{Local laws and counting exponents}

For $\bsigma\in\Sym_M^r$ and a finite set $W\subset\Fr_r$ let
$t_W(\bsigma)$ be the fraction of $x\in[M]$ fixed by every $w(\bsigma)$,
$w\in W$.  The \emph{empirical local law} is the law of
$\mathrm{Stab}_{\bsigma}(x)\in\Sub(\Fr_r)$ for uniform $x$; it is determined by
$(t_W)_W$, and conversely.  Let $\cX_r$ be the closure of the empirical local
laws of all finite tuples; its elements, the \emph{approximable local laws},
are invariant random subgroups of $\Fr_r$ (co-sofic ones in the terminology
of~\cite{beckerLubotzkyThom2018stability}).  Equivalently, $\nu\in\cX_r$ is
the law of a rooted Schreier graph that is invariant under moving the root,
approximable by finite Schreier graphs.  For $\nu\in\cX_r$ and $w\in\Fr_r$ we
write
\[
 R_\nu(w)=\nu\{K:w\in K\},\qquad c(\nu)=\E_\nu\bigl[1/\abs{\text{orbit of the root}}\bigr]\quad(1/\infty=0),
\]
and $\cX_r^\infty$ for the closed set of laws whose root orbit is almost
surely infinite.  A law is \emph{normal} if it is a point mass $\delta_N$
with $N\lhd\Fr_r$; it is the local law of the regular action of
$\Gamma=\Fr_r/N$, and it is approximable if and only if $\Gamma$ is
sofic.

\begin{definition}[counting exponents]\label{def:h}
For $\nu\in\cX_r$,
\[
 h^\pm(\nu)=\inf_{\cU\ni\nu}\ \genfrac{}{}{0pt}{}{\limsup}{\liminf}_{M\to\infty}
 \frac{\log\#\{\bsigma\in\Sym_M^r:\ \text{local law of }\bsigma\in\cU\}}{s_M},
\]
the infimum over open neighbourhoods; $h^+$ uses $\limsup$ and $h^-$ uses
$\liminf$.  For a normal law, $s^\pm(\Gamma)=h^\pm(\delta_N)$ are the upper
and lower sofic dimensions of $\Gamma$.
\end{definition}

The comparison with the sofic dimensions
of~\cite{dykemaKerrPichot2012sofic} for normal laws and with the
dimensions of the marked root relation in general is given in
Part~III~\cite[Theorem~5.1 and Example~5.8]{watanabe2026partIII}.
We use only Definition~\ref{def:h}.  Changing the finite
generating set of $\Gamma$ (``the label'') does not change $s^\pm(\Gamma)$:
each letter is a fixed word in the other letters, the translated tuples
satisfy the back-and-forth relations up to $o(M)$ wrong arrows, and recording
these costs $e^{o(s_M)}$ (Lemma~\ref{lem:relabel}).

We collect the properties of $h^\pm$ that we use.  Proofs are short and are
included, or are standard counting.

\begin{lemma}\label{lem:h-basic}
\begin{enumerate}[label=(\alph*)]
\item $h^+$ is upper semicontinuous and $0\le h^-\le h^+\le r$ on $\cX_r$.
\item (\emph{orbit count}) $h^-(\nu)\ge1-c(\nu)$ for every $\nu\in\cX_r$, with
 equality $h^+(\nu)=h^-(\nu)=1-c(\nu)$ if the root orbit is almost surely
 finite.
\item (\emph{splitting}) If an invariant event of probability $0<\alpha<1$ splits $\nu$ into $\nu_1,\nu_2$
 with weights $\alpha,1-\alpha$, then $\nu_1,\nu_2\in\cX_r$ and
 $h^+(\nu)\le\alpha h^+(\nu_1)+(1-\alpha)h^+(\nu_2)$; also
 $h^-(\alpha\nu_1+(1-\alpha)\nu_2)\ge\alpha h^-(\nu_1)+(1-\alpha)h^-(\nu_2)$.
\item (\emph{connected tuples}) Counting only transitive tuples gives the same
 exponents on $\cX_r^\infty$ and $-\infty$ off it; on $\cX_r^\infty$,
 $1\le h^-\le h^+\le r$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) is immediate from the definition.  (b) The simultaneous centralizer of a
tuple with $k$ orbits has at most $M^k$ elements, since an element is
determined by the image of one point per orbit; the number of orbits of
tuples near $\nu$ is $(c(\nu)+o(1))M$ (orbits of size $>L$ contribute at most
$M/L$), so the conjugacy class of one such tuple has at least
$M!/M^{(c+o(1))M}=(M!)^{1-c-o(1)}$ elements, all near $\nu$.  Approximating
tuples exist for every large $M$ by repeating a fixed approximating tuple
and adding common fixed points.  If the orbits are almost surely finite, fix $\delta>0$
and choose $L$ so that orbits of size $>L$ have mass below $\delta$.
For nearby tuples these orbits use at most $2\delta M$ points.  Record
their vertex set and all arrows there at cost $2^M M^{2r\delta M}$.
On the rest there are only $D_L$ possible orbit types.  Given the
multiplicities $n_i$, the count there is at most
$M!/\prod_i n_i!\le M!\,D_L^k/k!$ with $k=\sum_i n_i$.
There are at most $(M+1)^{D_L}$ multiplicity vectors and
$k/M=c(\nu)+O(\delta)$ after shrinking the neighbourhood.
Apply Stirling's formula first, then let $\delta\downarrow0$.

(c) Approximate the indicator of
the event in $L^1(\nu)$ by an event determined by a ball of fixed radius;
colour the points of a nearby tuple accordingly, cut the $O(\delta M)$ arrows
between colours, and complete each colour class to a tuple.  The colouring
costs $2^M$, the cut arrows $M^{O(\delta M)}$, and the two pieces are near
$\nu_1,\nu_2$; this proves $\nu_i\in\cX_r$ and the upper bound.  The lower
bound takes block-diagonal tuples.  (d) Lower bound $h^-\ge1$ on
$\cX_r^\infty$: (b) with $c=0$.  Given a tuple near $\nu\in\cX_r^\infty$ with
$k\le\delta M$ orbits, exchange the images of one generator at one point of
each of two orbits; since each arrow lies on a cycle of its permutation, the
orbits merge.  After $k-1$ exchanges the tuple is transitive and still near
$\nu$, and each output has at most $M^{2\delta M+O(1)}$ preimages.  Near a law
with a positive mass of orbits of bounded size there are no large transitive
tuples.
\end{proof}

\subsection{Pressure and the variational formula}

\begin{lemma}\label{lem:pressure}
The pressure per sheet extends from finite tuples to a continuous affine
function $p$ on $\cX_r$.  For every fixed $\lambda>0$ and $q_M/\log M\to\lambda$,
\[
 \limsup_{M\to\infty}\frac{\log\E_0Z_H^{q_M}}{M\log M}
   =\max_{\nu\in\cX_r}\Psi_\lambda(\nu),\qquad
 \liminf_{M\to\infty}\frac{\log\E_0Z_H^{q_M}}{M\log M}
   \ge\sup_{\nu\in\cX_r}\bigl(\lambda p(\nu)+h^-(\nu)-r\bigr),
\]
and the same holds for connected covers with $\cX_r^\infty$ in place of
$\cX_r$.  If $\nu_*$ is the unique maximizer and $h^-(\nu_*)=h^+(\nu_*)$, the
limit exists and the tilted empirical local law lies outside any fixed
neighbourhood of $\nu_*$ with probability $e^{-\Omega(M\log M)}$.  Every
maximizing set contains an ergodic maximizer.
\end{lemma}

\begin{proof}
Continuity and affinity: by the Lee--Yang theorem~\cite{leeYang1952lattice} the zeros in the activity
$z=e^{-2h}$ lie on the unit circle, so for $h\ne0$ the coefficients of the
power series of $M^{-1}\log$ of the normalized partition function in $z$ (or
$1/z$) are bounded by $n/j$, and each coefficient is a local function of the
cover, i.e.\ a finite linear combination of the $t_W$.  The family is
uniformly Lipschitz in $h$, which handles $h=0$.  The variational formula
follows from $Z_H^{q_M}=e^{q_MMp_H}$, $s_M/(M\log M)\to1$, a finite cover of
the compact space $\cX_r$ by small neighbourhoods (upper bound) and a single
neighbourhood (lower bound); for connected covers the probability of
transitivity is at least $1/M$.  If $\nu_*$ is the unique maximizer, the
complement of an open neighbourhood is compact and $\Psi_\lambda$ is strictly
smaller there by upper semicontinuity, which gives the concentration.  For
the ergodic maximizer: by Lemma~\ref{lem:h-basic}(c) and affinity of $p$, the
positive-mass parts of any invariant splitting are again maximizers.
Successively maximize the countable family of coordinates $t_W$ on
the remaining compact sets.  If a law in the intersection admits a
nontrivial invariant splitting, both parts must attain every coordinate
maximum by affinity.  They are therefore identical, a contradiction.
\end{proof}

\subsection{Fibre products and the coordinate \texorpdfstring{$d$}{d}}

For $\nu,\eta\in\cX_r$ let $\nu\wedge\eta$ be the law of $K\cap T$ for
independent $K\sim\nu$, $T\sim\eta$.  For finite covers $A,B$ of $G$ with
laws $\nu,\eta$, the fibre product $A\times_GB$ is a cover whose law is
$\nu\wedge\eta$; hence $\nu\wedge\eta\in\cX_r$ and
$R_{\nu\wedge\eta}(w)=R_\nu(w)R_\eta(w)$.

Given a finite presentation $\langle S\mid B\rangle$ of a quotient $\Gamma$
of $\Fr_r$ (with $S$ the tree-aligned letters or fixed words in them), we set
for a finite tuple
\[
 D(\bsigma)=\sum_{b\in B}\#\{x:b(\bsigma)x\ne x\},\qquad d=D/M,
\]
and $d(\nu)=\sum_{b\in B}(1-R_\nu(b))$ for local laws; $d$ is continuous.

\subsection{The base for \texorpdfstring{$V$}{V}}\label{subsec:base}

For a finite simple graph $G$ let $X(G)$ be the $2$-complex obtained by
gluing a disc along every triangle (once for each unordered triangle).

\begin{lemma}\label{lem:base}
For every finitely presented group $\Gamma$ there is a finite connected
simple graph $G$ with $\pi_1(X(G))\cong\Gamma$.  If the tree-aligned letters
are used and every triangle gives one relator, the resulting presentation of
$\Gamma$ is called the \emph{triangle presentation}; its violation coordinate
$d(\nu)$ is the expected number, per sheet, of triangles whose lift at the
root does not close.
\end{lemma}

\begin{proof}
Start with a graph consisting of one three-edge loop for each generator.
The loops meet only at their common base point and have no filled faces.
Omit empty relators.  Read each remaining relator as written, traversing a
whole loop for each letter, backwards for an inverse.  A word of length
$m$ gives an attaching walk of length $l=3m$, so even words of length one
or two give three or six edges.  We retain backtracking steps.
The walk $v_0\cdots v_{l-1}v_0$ may visit a vertex or an edge several times, so
use a fresh inner cycle $y_0,\ldots,y_{l-1}$ for each relator, with
one vertex per occurrence.  Add the triangles
\[
 (v_i,v_{i+1},y_{i+1}),\qquad(v_i,y_i,y_{i+1}),\qquad(c,y_i,y_{i+1})
 \quad (i\bmod l)
\]
with a fresh centre $c$.  Since $l\ge3$ and consecutive $v_i$ are
distinct, these form a simplicial mapping cylinder capped by a cone.
Its attaching map imposes exactly this relator.  The resulting
simplicial complex thus has fundamental group $\Gamma$.
Only now take the barycentric subdivision $K$.  Each original generator
loop becomes a six-edge loop.  Its three original vertices are no longer
pairwise adjacent, so filling triangles at this stage adds no relation
merely because the generator was drawn with three edges.  In the
$1$-skeleton $G$ of $K$ every triangle bounds a $2$-simplex of $K$: three
pairwise adjacent vertices of a barycentric subdivision are barycentres of a
chain of faces, hence span a simplex.  Hence $X(G)$ is the $2$-skeleton of
$K$ with no extra discs, and $\pi_1(X(G))=\pi_1(K)\cong\Gamma$.
\end{proof}

For $\Gamma=V$ we use the finite presentations of
Higman~\cite{higman1974finitely} or of Cannon, Floyd and
Parry~\cite{cannonFloydParry1996}.  Fix such a base $G$ once and for all.
Every triangle of $G$ is trivial in $V$; since $\pi_1(G)$ is generated by
conjugates of simple cycles (a fundamental cycle of each off-tree edge) and
$V\ne1$, some simple cycle is non-trivial in $V$.  Let $g$ be the least
length of such a cycle and $b_g$ the number of such unoriented cycles of
length $g$; then $4\le g<\infty$ and $b_g\ge1$.

%% file: sections/normal.tex
\section{Which local laws can be a single group}\label{sec:normal}

A local law $\nu$ is the law of a single labelled quotient $\Fr_r/N$ if and
only if every word returns with probability $0$ or $1$: if $R_\nu(w)\in\{0,1\}$
for all $w$, the set $N=\{w:R_\nu(w)=1\}$ is a subgroup carrying $\nu$, and
it is normal by invariance under moving the root.  Two such laws
$\delta_N,\delta_{N'}$ are related by a surjection $\Fr_r/N\to\Fr_r/N'$
compatible with the labels if and only if $R_{\delta_N}\le R_{\delta_{N'}}$
pointwise.  In this section we show that the pressure itself detects the
variance of the return indicators.

\subsection{A strict Bethe-type inequality along short cycles}

\begin{lemma}[one fibre]\label{lem:one-fibre}
Let $a_1\ge\dots\ge a_m$ lie in $[-2K,2K]$ and let $\alpha:2^{[m]}\to\R$ be
supermodular with $\alpha(S)\le\sum_{i\le\abs S}a_i$ for all $S$.  Suppose
there are $b$ pairwise disjoint pairs $\{i,j\}$ such that for every fixed
choice of the other coordinates
$\alpha_{11}+\alpha_{00}-\alpha_{10}-\alpha_{01}\ge\eta>0$ (with the obvious
notation for the four values on the pair).  Then
\[
 \sum_{S\subseteq[m]}e^{\alpha(S)}\ \le\ (1-\kappa)^b\prod_{i=1}^m(1+e^{a_i}),
 \qquad \kappa=(1+e^{2K})^{-2}\bigl(1-e^{-\eta/2}\bigr).
\]
\end{lemma}

\begin{proof}
\emph{Step 1: a dominating vector in the permutohedron.}  Let $P$ be the
convex hull of the permutations of $(a_i)$.  We claim there is $x\in P$ with
$\alpha(S)\le\sum_{i\in S}x_i$ for all $S$.  Otherwise the compact convex set
$\{(\sum_{i\in S}x_i)_S:x\in P\}$ is disjoint from $\alpha+\R_+^{2^m}$, and a
separating functional gives $\lambda_S\ge0$ with
$\max_{x\in P}t\cdot x<\sum_S\lambda_S\alpha(S)$, $t_i=\sum_{S\ni
i}\lambda_S$.  Order the coordinates by decreasing $t_i$, let $T_i$ be the
first $i$ of them and $t_{m+1}=0$.  By supermodularity, adding the elements
of any $S$ in this order has increments at most
$\alpha(T_i)-\alpha(T_{i-1})$, hence
\[
 \sum_S\lambda_S\alpha(S)\le\alpha(\varnothing)\Bigl(\sum_S\lambda_S-t_1\Bigr)
 +\sum_{i}(t_i-t_{i+1})\alpha(T_i)\le\sum_it_ia_i=\max_{x\in P}t\cdot x,
\]
using $\alpha(\varnothing)\le0$ and $\alpha(T_i)\le a_1+\dots+a_i$; a
contradiction.

\emph{Step 2: averaging.}  Put $U(S)=\exp(\alpha(S)-\sum_{i\in S}x_i)\le1$
and let $\xi_i$ be independent with $\P(\xi_i=1)=e^{x_i}/(1+e^{x_i})$.  Then
$\sum_Se^{\alpha(S)}=\prod_i(1+e^{x_i})\,\E\,U(\{i:\xi_i=1\})$.  Average over
one pair $\{i,j\}$ with the others fixed; if $A$ bounds the four values of
$U$, the mixed difference gives $U_{10}U_{01}\le e^{-\eta}A^2$, so one of
$U_{10},U_{01}$ is at most $Ae^{-\eta/2}$, and since every cell has
probability at least $(1+e^{2K})^{-2}$ (as $\abs{x_i}\le2K$) the average is at
most $(1-\kappa)A$.  Averaging out a pair preserves the mixed-difference bound
for the remaining pairs: the factor $\exp(\eta\one_{i\in S}\one_{j\in S})$ can
be removed leaving a log-supermodular function, the independent Bernoulli weights are log-modular, and
marginalizing this jointly log-supermodular function preserves
log-supermodularity~\cite{ruozzi2012bethe}.  Putting back the factor
restores the same lower bound on the mixed difference.  After $b$ pairs, $\E U\le(1-\kappa)^b$.  Finally
$\prod(1+e^{x_i})\le\prod(1+e^{a_i})$ because $x$ is majorized by $a$ and
$x\mapsto\log(1+e^x)$ is convex.
\end{proof}

\begin{proposition}[strict loss along vertex-disjoint short cycles]\label{prop:strict-loss}
Fix the base, couplings and field.  Let $B\to G$ be any finite cover and
$H\to B$ an $m$-sheeted cover (neither need be connected).  Let $\mathcal C$
be a family of vertex-disjoint simple cycles of $B$ of length at most $L$,
and let $d_C$ be the number of sheets of $H\to B$ moved by the holonomy of
$C$.  Then
\[
 m\log Z_B-\log Z_H\ \ge\ c_L\sum_{C\in\mathcal C}d_C,
\]
with $c_L>0$ depending only on $G$, the couplings, $h$ and $L$.
\end{proposition}

\begin{proof}
The left side is non-negative by Ruozzi's comparison of covers of
log-supermodular models~\cite[Theorems~3.8 and~4.1]{ruozzi2012bethe}; we run
his fibre-by-fibre elimination keeping track of a gain.  Choose one vertex
$v_C$ on each $C$.  Sum out the fibres of $H$ over the vertices of $B$ one at
a time, first all vertices other than the $v_C$, then the $v_C$.  Inductively
the partial sum of $H$ is bounded by the product, over the order statistics,
of partial sums of $B$ (with the remaining spins of each fibre sorted in
decreasing order), times a coefficient; initially the coefficient is one.

When a vertex $v$ is eliminated, fix all other remaining spins and let $S$ be
the set of $+$ spins in the fibre over $v$.  With $g(S)$ the partial sum of
$H$, $D$ the coefficient so far and $f_i(\pm)$ the $i$-th sorted partial sums
of $B$ with $\sigma_v=\pm$, the functions
\[
 \alpha(S)=\log g(S)-\log D-\sum_i\log f_i(-),\qquad a_i=\log\frac{f_i(+)}{f_i(-)}
\]
meet the conditions of Lemma~\ref{lem:one-fibre}. We obtain supermodularity and the
order of the $a_i$ from log-supermodularity on both sides and its
preservation under marginalization. We get the bound
$\alpha(S)\le\sum_{i\le\abs S}a_i$ from the induction hypothesis, and
$\abs{a_i}\le2K$ with $K=\max_u(\abs h+\sum_{e\ni u}J_e)$.  With $b=0$ the
induction proceeds.

When $v=v_C$, the holonomy of $C$ moves $d_C$ sheets; in each non-trivial
cycle of this permutation choose pairs of adjacent sheets $i\to j$, pairwise
disjoint, at least $d_C/3$ of them.  The lift of $C$ from sheet $i$ ends on
sheet $j$ and all its interior vertices are already eliminated.  Inside the
subgraph spanned by this lift take a chordless shortest path, fix everything
outside it and sum its interior: the resulting $2\times2$ table of the two
end spins is a product of edge matrices $\bigl(e^{J_e\sigma\sigma'}\bigr)$
with positive diagonal weights, so its determinant is positive; since its
length is at most $L$ and the fields from outside take finitely many values,
its log cross-ratio is at least some $\eta_L>0$.  Summing out the outside
variables preserves this lower bound by the argument of Step 2 above.  So the
step contributes a factor $(1-\kappa)^{d_C/3}$.  Since the cycles are vertex-disjoint, no other retained vertex
$v_{C'}$ lies in the path interior.  The bounds hold for every choice
of the remaining spins, so the factors multiply through elimination.
\end{proof}

\subsection{Fibre products}

\begin{theorem}[strict pressure loss under fibre products]\label{thm:fibre}
For every word $w\in\Fr_r$ there is $a_w>0$, depending on $G$, the
couplings, $h$ and $w$, such that for all $\nu,\eta\in\cX_r$
\[
 p(\eta)-p(\nu\wedge\eta)\ \ge\ a_wR_\eta(w)\bigl(1-R_\nu(w)\bigr).
\]
In particular $p(\nu\wedge\eta)=p(\eta)$ if and only if $T\subseteq K$ almost
surely for independent $K\sim\nu,T\sim\eta$, and $p(\nu\wedge\nu)=p(\nu)$ if
and only if $\nu$ is normal.  Moreover, if $w$ is represented by a closed
walk of length $\ell$, one may take $a_w\ge\exp(-C(1+\ell))$.
\end{theorem}

\begin{proof}
Let $A,B$ be finite $m$- and $n$-sheeted covers with laws $\nu,\eta$; then
$H=A\times_GB$ is an $m$-sheeted cover of $B$.  For each of the
$nR_\eta(w)$ sheets of $B$ over $o$ at which the closed walk $w$ (length
$\ell$) lifts to a closed walk $\gamma$ in $B$, the holonomy of $\gamma$ in
$H\to B$ moves $m(1-R_\nu(w))$ sheets.  If $R_\eta(w)(1-R_\nu(w))=0$ the non-strict cover inequality
suffices.  Otherwise $\ell>0$.  Cutting out repeatedly a shortest
closed subwalk of $\gamma$ writes its holonomy as a product of conjugates of
holonomies of simple cycles of length $\le\ell$ (and of back-tracks, which
are trivial); so one of these cycles, within distance $\ell$ of the starting
point, moves at least $m(1-R_\nu(w))/\ell$ sheets.  A maximal vertex-disjoint
subfamily of the cycles obtained this way has at least $nR_\eta(w)/D_\ell$
members, since every starting point is within distance $2\ell$ of a chosen
cycle and the degree is bounded.  Proposition~\ref{prop:strict-loss} and
division by $mn$ give the inequality for finite laws, and continuity of $p$
(Lemma~\ref{lem:pressure}) extends it to $\cX_r$, since the joint return
fractions of finite families of words are multiplicative under fibre
products.  The equality cases follow because $\Fr_r$ is countable; for
$\nu=\eta$ they say that every $R_\nu(w)\in\{0,1\}$.  The bound on $a_w$
follows by tracking the constants: the determinant of a product of at most
$\ell$ edge matrices is at least $e^{-O(\ell)}$, its entries at most
$e^{O(\ell)}$, and $D_\ell\ell$ grows at most exponentially in $\ell$.
\end{proof}

\subsection{Consequences for selected quotients}

For an infinite sofic quotient $\Gamma=\Fr_r/N$ say that $\Gamma$ is
\emph{selected at $\lambda$} (for all, resp.\ connected covers) if $\delta_N$
maximizes $\Psi_\lambda$ over $\cX_r$ (resp.\ $\cX_r^\infty$).  This is the
upper-limit maximality of Lemma~\ref{lem:pressure}; it holds, for instance,
if the tilted empirical local law converges in probability to $\delta_N$
along $q_M/\log M\to\lambda$ (restrict to a closed neighbourhood).  We never
assume uniqueness or an open interval in this section.

\begin{corollary}\label{cor:quotients}
Let $\Gamma$ be selected at some $0<\lambda<\infty$.
\begin{enumerate}[label=(\alph*)]
\item Every $\eta\ne\delta_N$ in $\cX_r$ (resp.\ $\cX_r^\infty$) concentrated
 on subgroups containing $N$ has $p(\eta)>p(\delta_N)$ and
 $h^+(\eta)<s^+(\Gamma)$.  In particular $s^+$ strictly decreases when passing
 to an infinite sofic proper quotient.
\item If a subgroup $U\le\Gamma$ of index $d$ maps onto an infinite sofic
 group $Q$ with non-trivial kernel, then
 \[
  s^+(\Gamma)>1+\frac{s^+(Q)-1}{d}.
 \]
\item If $s^+(\Gamma)=1$, then for every $g\ne1$ the number of fixed points
 of $g$ in finite transitive $\Gamma$-sets is bounded (by $1/(\lambda a_w)$
 for all covers, $2\max_eJ_e/a_w$ for connected covers, $w$ a word for $g$).
\item If $s^+(\Gamma)=1$ and some finite index subgroup of $\Gamma$ maps onto
 $\Z$, then $\Gamma\cong\Z$ or $\Gamma\cong\Dinf$.
\end{enumerate}
\end{corollary}

\begin{proof}
(a) Apply Theorem~\ref{thm:fibre} with $\nu=\delta_N$: then
$\delta_N\wedge\eta=\delta_N$ and some $w\notin N$ has $R_\eta(w)>0$, so
$p(\eta)>p(\delta_N)$, and maximality forces $h^+(\eta)<h^+(\delta_N)$.

(b) Let the $d$ cosets of $U$ be the vertices of the Schreier graph of
$\Gamma/U$, choose a spanning tree rooted at $U$ with tree words $t_i$, and
label an arrow $i\xrightarrow{a}j$ by the image in $Q$ of $t_j^{-1}at_i\in U$.
Tree labels are trivial and the off-tree labels generate $Q$.  Replace each
coset by $m$ points, put identities on tree arrows and a near-approximation
of the labelled $Q$ on off-tree arrows.  The limit law $\eta$ is the
pull-back of the conjugates of $\ker(U\to Q)$; since this kernel is
non-trivial and of infinite index, (a) applies.  If $A_m$ tuples of $Q$ lie
in the chosen neighbourhood, allowing all labellings of the $dm$ points
gives at least $(dm)!A_m/(d^{dm}m!)$ outputs (a colouring of the points by
cosets and the labelling of the root fibre determine the rest).  Hence
$h^+(\eta)\ge1+(s^+(Q)-1)/d$; for connected covers
Lemma~\ref{lem:h-basic}(d) gives the same.  Combine with (a).

(c) For all covers, the law $\eta$ of a transitive $n$-point action has
$h^+(\eta)=1-1/n$ (Lemma~\ref{lem:h-basic}(b)); maximality and
Theorem~\ref{thm:fibre} give $\lambda a_wR_\eta(w)\le1/n$.  For connected
covers, take $m$ copies of the $n$-point action, choose in each copy the same
arrow of one generator and permute its end points cyclically among the
copies.  Removing one arrow of a cycle of a permutation keeps its ends
connected, so the result is transitive; only $m$ arrows change, so every
limit $\eta'$ as $m\to\infty$ lies in $\cX_r^\infty$ with
$p(\eta')\ge p(\eta)-2\max_eJ_e/n$ and $h^+(\eta')\ge1$.  Compare with
$\delta_N$.

(d) If $U\to\Z$ is onto, (b) with $Q=\Z$ ($s^+(\Z)=1$) shows that it is
injective, so $\Gamma$ is virtually infinite cyclic.  Let $A$ be the
intersection of the finitely many conjugates of $U$, a normal infinite cyclic
subgroup of finite index, and $W$ its centralizer, of index at most two.
With coset representatives $u_i$ of $W/A$, the transfer
$v\mapsto\prod_iu_{vi}^{-1}vu_i\in A$ is a homomorphism, equal to the
$[W:A]$-th power on $A$; its image is infinite cyclic, so by (b) again $W$ is
infinite cyclic.  An element outside $W$ inverts $W$ and its square, lying in
$W$ and fixed by inversion, is trivial; so $\Gamma\cong\Dinf$ in that case.
\end{proof}

\subsection{Amenable subgroups and elementary amenable quotients}

\begin{proposition}[amenable intersections force dimension one]\label{prop:folner}
Let $\nu\in\cX_r$ and let $\Lambda$ be the quotient of $\Fr_r$ by the
normal subgroup of words returning almost surely.  Suppose $A\le\Lambda$ is
an infinite subgroup acting almost surely freely, satisfying the F\o lner
condition, and that $\Lambda$ has a finite generating set $Y$ with
$A\cap y^{-1}Ay$ infinite for all $y\in Y$.  Then $h^+(\nu)=h^-(\nu)=1$.
\end{proposition}

\begin{proof}
The lower bound is Lemma~\ref{lem:h-basic}(d).  For the upper bound fix $k$,
choose $k$ distinct elements $a_{yi}\in A\cap y^{-1}Ay$ for each $y$, and let
$S$ be the finite set of the $a_{yi}$ and $b_{yi}=ya_{yi}y^{-1}$.  Near $\nu$,
finitely many prescribed relations among these elements hold outside an
arbitrarily small fraction of points.  \emph{Recording $S$ costs exponent at
most one}: choose a F\o lner set $D\subset A$ for $S$ with error $\delta$, put
$C_x=\{\sigma_d^{-1}x:d\in D\}$ and mark $x$ by the first point of $C_x$ in a
random total order.  Points with the same mark number at most $\abs D$, and,
outside a set of at most $\delta M$ exceptional points, the sets
$C_x,C_{\sigma_sx}$ have size $\abs D$ and overlap in at least
$(1-\delta)\abs D$ points, using $sD\cap D$ and the prescribed
relations and freeness on this finite set.  The marks differ only if
the first point of the union lies in the symmetric difference, with
probability at most $2\delta$.  Thus some order works simultaneously
in the sum over $s$, and after
removing $O(\abs S\delta M)$ arrows all orbits of the $S$-tuple have at most
$\abs D$ points, so there are $M!\,e^{o(M\log M)}$ such tuples and
$M^{O(\delta M)}$ ways to restore the removed arrows.  \emph{Recording the
generators $y$ costs $O(1/k)$}: the permutation $P$ of $y$ satisfies
$P\sigma_{a_{yi}}=\sigma_{b_{yi}}P$ outside a small set of points; after
deleting the violating arrows, one image per weakly connected component of
the graph of the $\sigma_{a_{yi}}$ determines $P$, and there are at most
$M/k+\epsilon M$ components because almost every point has $k$ distinct
images.  The original letters are fixed words in $Y$ up to a small fraction
of exceptions.  So $h^+\le1+\abs Y/k$; let $k\to\infty$.
\end{proof}

\begin{corollary}\label{cor:elementary-amenable}
If an infinite elementary amenable group $\Gamma$ is selected at some
$0<\lambda<\infty$ (all or connected covers), then $\Gamma\cong\Z$ or
$\Gamma\cong\Dinf$.
\end{corollary}

\begin{proof}
$\Gamma$ is finitely generated and amenable, hence sofic, and
Proposition~\ref{prop:folner} with $A=\Lambda=\Gamma$ gives
$s^+(\Gamma)=1$.  A finitely generated infinite elementary amenable group has
a finite index subgroup mapping onto $\Z$; this is Lemma~1.7
of~\cite{hillmanFourManifolds} (a normal subgroup $K$ of a finite index
subgroup $H$ with $H/K$ free abelian of positive rank).  For completeness:
the class of groups all of whose sections satisfy the F\o lner condition and
whose finitely generated infinite sections virtually map onto $\Z$ contains
finite and abelian groups and is closed under subgroups, quotients, directed
unions and extensions (for an extension, if the quotient is infinite pull
back its virtual map to $\Z$; if it is finite, the kernel is a finitely
generated infinite subgroup of finite index).  Corollary~\ref{cor:quotients}(d)
concludes.
\end{proof}

\begin{remark}[why finite index subgroups are needed]
The strict decrease of $s^+$ under proper quotients
(Corollary~\ref{cor:quotients}(a)) does not by itself exclude, say,
$\Gamma=\Z^2\rtimes C_4$ with $C_4$ rotating the plane by a quarter
turn.  A nontrivial normal subgroup meets $\Z^2$ nontrivially
(commute a nontranslation with a suitable translation if necessary).
The intersection contains a nonzero vector and its quarter turn,
so it has finite index.  Thus all proper quotients are finite.  It is excluded by
Corollary~\ref{cor:quotients}(b) applied to $U=\Z^2$, $d=4$, $Q=\Z$.  The
corollary does not assert that $\Z$ or $\Dinf$ is selected on every base;
realizations are in Section~\ref{sec:tests}.
\end{remark}

\subsection{The last slope on connected covers}

\begin{proposition}\label{prop:last-slope}
Consider connected covers, any couplings and field.  If at some
$\lambda_0>0$ the maximum of $\Psi_{\lambda_0}$ over $\cX_r^\infty$ is
attained at a law $\nu_0$ with $h^+(\nu_0)=1$ (for instance a law satisfying
Proposition~\ref{prop:folner}), then $p(\nu_0)=\max_{\cX_r^\infty}p$, and for
all $\lambda\ge\lambda_0$
\[
 \lim_{M\to\infty}\frac{\log\E_0[Z_H^{\lambda\log M}\mid\text{connected}]}{M\log M}=\lambda p(\nu_0)-(r-1),
\]
the maximizing set for $\lambda>\lambda_0$ being $\{p=p(\nu_0)\}\cap\cX_r^\infty$.
\end{proposition}

\begin{proof}
All competitors have $h^+\ge1$ (Lemma~\ref{lem:h-basic}(d)), so a law with
larger pressure would already win at $\lambda_0$.  For $\lambda>\lambda_0$
compare slopes, and use $h^-(\nu_0)\ge1$ for the lower bound.
\end{proof}

For all covers the argument fails, since finite orbits have cost
$r-(1-c)$, which may exceed $r-1$.

\subsection{Single-word statistics do not determine the pressure}

The fibre-product inequality uses joint returns.  The following example
shows that the one-word statistics $R_\eta(w)$ alone cannot determine the
pressure.  For a finite $\Gamma$-set $\Omega$ of size $d$ write
$\chi_\Omega(\gamma)=\abs{\Fix_\Omega\gamma}/d$ (the normalized permutation
character) and $\psi_\Omega(g,h)=\abs{\Fix_\Omega g\cap\Fix_\Omega h}/d$.  If
$\pi_1(X(G))\cong\Gamma$, a finite $\Gamma$-set $\Omega$ defines a cover
$H_\Omega\to G$ (pull back along $\pi_1(G)\to\Gamma$), and we write
$p_\Omega=d^{-1}\log Z_{H_\Omega}$.

\begin{proposition}\label{prop:joint-returns}
For every finite group $\Gamma$ and $g,h\in\Gamma$ there is a finite simple
base $G$ with $\pi_1(X(G))\cong\Gamma$ containing a copy $B$ of $K_{2,3}$,
with parts $\{u,v\}$ and $\{p_0,p_1,p_2\}$, such that the closed walks
$up_1vp_0u$ and $up_2vp_0u$ represent $g$ and $h$ (up to a common
conjugation), and every closed walk of length at most four that is
non-trivial in $\pi_1(X(G))$ is a simple $4$-cycle of $B$.  For this base, at
zero field and a common coupling with $t=\tanh J$, any two finite
$\Gamma$-sets $\Omega,\Omega'$ with $\chi_\Omega=\chi_{\Omega'}$ satisfy
\[
 p_\Omega(t)-p_{\Omega'}(t)=-6\bigl(\psi_\Omega(g,h)-\psi_{\Omega'}(g,h)\bigr)t^8+O(t^9)
 \qquad(t\to0).
\]
For $\Gamma=\mathrm{GL}_3(\mathbb F_2)$ acting on the seven non-zero vectors
and on the seven non-zero linear forms, $g=I+E_{12}$, $h=I+E_{13}$, the
characters agree and the difference is $\frac{12}7t^8+O(t^9)$.
\end{proposition}

\begin{proof}
\emph{Step 1: the base.}  Take a finite presentation $\langle S\mid R\rangle$
of $\Gamma$ with non-empty relators and words $w_g,w_h$ for $g,h$.  Let $L$
be the $2$-complex obtained from a wedge, at a vertex $u'$, of one triangle
for each $s\in S$ and a theta graph $\Theta_0$ with arcs $u'm_iv'$
($i=0,1,2$), by attaching a disc along the closed walk of each relator and
along $P_1P_0^{-1}w_g^{-1}$ and $P_2P_0^{-1}w_h^{-1}$, where $P_i=u'm_iv'$.  Its
fundamental group is $\langle S,a,b\mid R,\,a=w_g,\,b=w_h\rangle\cong\Gamma$,
with $a,b$ the two loops of $\Theta_0$.  The $1$-skeleton is a simple graph
and each attaching walk $v_0\cdots v_{m-1}v_0$ has $m\ge3$; replace each disc
by new vertices $y_0,\dots,y_{m-1}$, $c$ and the triangles
$(v_i,v_{i+1},y_{i+1})$, $(v_i,y_i,y_{i+1})$, $(c,y_i,y_{i+1})$ (indices mod
$m$), a mapping cylinder of the walk followed by a cone.  The result $L'$ is a
simplicial complex homotopy equivalent to $L$, in which $u'$ and $v'$ are not
adjacent and $m_i,m_j$ are not adjacent.  Let $K$ be the barycentric
subdivision of $L'$ and $G_K$ its $1$-skeleton.  Three pairwise adjacent
vertices of $K$ form a chain of faces, so $X(G_K)$ is the $2$-skeleton of $K$
and $\pi_1(X(G_K))\cong\Gamma$.  Every closed walk of length at most four in
$G_K$ is null-homotopic in $X(G_K)$: walks of length at most three are
back-tracks or triangles, and a chordless $4$-cycle $a,b,c,d$ alternates in
the face order, say $a,c\subset b,d$; then $e=a\cup c$ is a face of $b$ and of
$d$, different from all four (otherwise there is a chord), so the cycle is
coned off by $e$.  The theta graph becomes the subgraph $B'$ of $G_K$ with
arcs $f_0f_1^if_2^if_3^if_4$, where $f_0=u'$, $f_1^i=[u'm_i]$, $f_2^i=m_i$,
$f_3^i=[m_iv']$, $f_4=v'$; by the face order, $G_K[B']=B'$.

Add new vertices $u,v,p_0,p_1,p_2$ and, for each $i$, the triangles
\[
 (u,f_0,f_1^i),\ (u,p_i,f_1^i),\ (p_i,f_1^i,f_2^i),\ (p_i,f_2^i,f_3^i),\
 (p_i,v,f_3^i),\ (v,f_3^i,f_4)
\]
with their edges; let $G$ be the resulting graph and $T$ the set of the new
vertices together with $B'$.  Every edge and triangle of $G$ lies in $G_K$ or
in $G[T]$, and $X(G_K)\cap X(G[T])=B'$.  The six triangles listed for each $i$ exhaust the triangles there.
Indeed, the neighbours in $B'$ of $u,p_i,v$ are respectively
$\{f_0,f_1^j: j=0,1,2\}$, $\{f_1^i,f_2^i,f_3^i\}$ and
$\{f_4,f_3^j: j=0,1,2\}$, and both layers are triangle-free.
For each $i$ collapse the triangles successively along the free edges
$up_i,vp_i,uf_1^i,vf_3^i,p_if_1^i,p_if_3^i$, then remove the pendant
$p_i$. Removing the pendant $u,v$ leaves $B'$.

An \emph{excursion} has endpoints in $B'$ and only new interior vertices.
In the retraction send $u,p_i,v$ to $f_0,f_2^i,f_4$ and each top edge to
its half-arc, as justified by the triangles. A two-step excursion thus
shortens to at most two edges. A three-step excursion passes through
$u,p_i$ or $v,p_i$ up to reversal. Its reduced path runs along arc $i$,
possibly preceded by a single edge from another arc to their common end.
If its endpoints coincide or are adjacent, this path has length at most
one. A closed four-step excursion must backtrack, since $u,v$ have no
common bottom neighbour and neither do distinct $p_i,p_j$.
By van Kampen's theorem and the collapse,
$\pi_1(X(G))\cong\pi_1(X(G_K))\cong\Gamma$, and the top graph
$B=G[\{u,v,p_0,p_1,p_2\}]\cong K_{2,3}$ reads $g,h$, since the collapse moves
$up_iv$ onto $P_i$.  Let $\gamma$ be a closed walk of length at most four.  If
it uses only new vertices it lies in $B$ and is a back-track or a simple
$4$-cycle of $B$.  If it uses only vertices of $G_K$, it is null-homotopic.
Otherwise it is a union of excursions and paths in $G_K$; since $G_K[B']=B'$,
two vertices of $B'$ that are distinct and non-adjacent are at distance at
least two in $G_K$, so neither a three-step excursion with non-adjacent distinct endpoints nor a non-closed four-step excursion can occur, and replacing
each excursion by its path in $B'$ gives a homotopic closed walk in $G_K$ of
length at most four, which is null-homotopic.

\emph{Step 2: localization.}  Let $\Phi$ be a connected multigraph with all
degrees even and at most eight edges, with a graph map $f:\Phi\to G$.  If the
image $\rho(\pi_1\Phi)\subseteq\Gamma$ is not cyclic, then $f(\Phi)\subseteq B$.
Indeed, some simple cycle $C$ of $\Phi$ has non-trivial image, so
$\abs{E(C)}\ge4$.  The components $R$ of $\Phi-E(C)$ with edges have even
degrees.  If some $R$ contains a cycle with non-trivial image, both cycles
have length exactly four and exhaust $\Phi$, so they are simple $4$-cycles of
$B$ by Step~1.  Otherwise every $R$ has trivial image.  Every closed walk at a
point $c_0\in C$ is a product of arcs of $C$ and of paths inside the $R$
between points of $C$; as the image is not contained in
$\langle\rho(C)\rangle$, some $R$ and $x\ne y$ in $C\cap R$ have an $R$-path
$Q$ from $x$ to $y$ whose closure by arcs of $C$ is not in
$\langle\rho(C)\rangle$.  All $R$-paths from $x$ to $y$ have the same image.
Split an Euler circuit of $R$ at $x$ and $y$ into $Q_1,Q_2$ and $C$ into arcs
$A_1,A_2$ from $x$ to $y$; the four closed walks $Q_iA_j^{-1}$ have images
outside $\langle\rho(C)\rangle$ (they differ by powers of $\rho(C)$), so they
are non-trivial and have length at least four, while their total length is
$2(\abs{E(R)}+\abs{E(C)})\le16$.  So each is a non-trivial closed walk of
length four, hence a $4$-cycle of $B$, and $\Phi=C\cup R$ maps into $B$.

\emph{Step 3: reduction to $B$.}  At zero field
$p_\Omega=n\log2+\abs{E(G)}\log\cosh J+d^{-1}\log W_{H_\Omega}(t)$ with
$W_H(t)=\sum_Ft^{\abs F}$ over the even edge sets of $H$.  Give each edge of
$H$ its own variable $x_e$; in the formal power series $\log W_H(x)$ the
monomial $x^\alpha$ has a non-zero coefficient only if $\mathrm{supp}\,\alpha$ is
connected (the series of a vertex-disjoint union is a sum) and $\alpha$ has
even degrees (each monomial of $(W_H-1)^m$ is a product of even sets), and
its coefficient $c(\alpha)$ depends only on the multigraph
$(\mathrm{supp}\,\alpha,\alpha)$.  Group the $\alpha$ with $\abs\alpha\le8$ by
the isomorphism type $(\Phi,\mu,f)$ of $(\mathrm{supp}\,\alpha,\alpha)$ with its
projection to $G$; the number of $\alpha$ of a type is the number of injective
lifts of $f$ to $H_\Omega$ divided by the automorphisms of the type.  By
M\"obius inversion over partitions of $V(\Phi)$ into blocks inside the fibres
of $f$, the injective lifts are a fixed integer combination of the numbers of
all lifts of the quotients $\Phi/\pi$.  A connected multigraph with a map to
$G$ lifts from a given sheet exactly when the sheet is fixed by the image of
its fundamental group.  If $f(\Phi)\not\subseteq B$, then the same holds for
every $\Phi/\pi$ (with edges repeated according to $\mu$, still even, with at
most eight edges), so by Step~2 its image is generated by one element $w$, and
the number of lifts is $d\chi_\Omega(w)$.  Hence all terms of degree at most
eight with $f(\Phi)\not\subseteq B$ agree for $\Omega,\Omega'$, and the
remaining terms are those of $\log W_{H_\Omega[B]}$ for the preimage
$H_\Omega[B]$ of $B$.

\emph{Step 4: the computation on $B$.}  In $H_\Omega[B]$ the lifts of the
three paths $up_iv$ join $(u,x)$ to $(v,\sigma_ix)$ with $\sigma_0=1$ and
$\sigma_1,\sigma_2$ the actions of $g,h$ (or of their inverses).  An even set
uses both or neither edge at each lift of $p_i$, so
$W_{H_\Omega[B]}(t)=W_Q(t^2)$, where $Q$ is the bipartite multigraph on two
copies of $\Omega$ with the edges $x\to\sigma_ix$, $i=0,1,2$.  Let
$m_{xy}=\#\{i:\sigma_ix=y\}$, $P=\sum\binom{m_{xy}}2$ and
$T=\sum\binom{m_{xy}}3=d\psi_\Omega(g,h)$.  The even sets of $Q$ of size two
are the $P$ pairs of parallel edges; those of size four are the $C_4$
four-cycles on four vertices and the vertex-disjoint pairs of parallel pairs,
of which there are $\binom P2-3T$ (two parallel pairs meeting at a vertex of
degree three lie in a triple edge).  So
$[s^4]\log W_Q=C_4+\binom P2-3T-P^2/2=C_4-P/2-3T$.  Counting closed $4$-walks
and removing those with a repeated vertex,
\[
 4C_4=\Tr\bigl((MM^{\mathsf T})^2\bigr)-\sum_x\Bigl(\sum_ym_{xy}^2\Bigr)^2
 -\sum_y\Bigl(\sum_xm_{xy}^2\Bigr)^2+\sum_{x,y}m_{xy}^4
 =\Tr\bigl((MM^{\mathsf T})^2\bigr)-15d-18P-12T,
\]
where $M=(m_{xy})$; the last equality follows by sorting rows and columns
into the types $1+1+1$, $2+1$, $3$.  Hence
\[
 [t^8]\,d^{-1}\log W_{H_\Omega[B]}=\frac{\Tr((MM^{\mathsf T})^2)}{4d}-\frac{15}4-5\frac Pd-6\,\psi_\Omega(g,h),
\]
and $\Tr((MM^{\mathsf T})^2)=\sum_{i,j,k,l}\abs{\Fix(\sigma_i\sigma_j^{-1}\sigma_k\sigma_l^{-1})}$
and $P=\abs{\Fix\sigma_1}+\abs{\Fix\sigma_2}+\abs{\Fix\sigma_1^{-1}\sigma_2}$ are
one-word statistics.  The terms of degree at most seven on $B$ are $Pt^4/d$.
This proves the formula; the remainder is $O(t^9)$ for fixed $\Omega,\Omega'$
because $\log W$ is analytic at $t=0$.

For the example, a matrix $A$ fixes $2^{\dim\ker(A-I)}-1$ non-zero vectors
and $2^{\dim\ker(A^{-\mathsf T}-I)}-1$ non-zero forms, and the two kernels have
the same dimension, so the characters agree.  The common fixed vectors of
$g,h$ are those with $x_2=x_3=0$ (one), the common fixed forms those with
$f_1=0$ (three), so the difference is $-6(1/7-3/7)=12/7$.
\end{proof}

%% file: sections/tests.tex
\section{Two finite tests for dimension one at high temperature}\label{sec:tests}

Throughout this section the field is zero and all edges carry the same
$t=\tanh J>0$, which is small.  Let $\Gamma=\Fr_r/N$ be an infinite sofic
quotient, $\omega=\delta_N$, and fix a finite presentation
$\mathcal P=\langle S\mid B\rangle$ of $\Gamma$ whose Dehn function is at most exponential:
every word of length $j$ that is trivial in $\Gamma$ is a product of at most
$A^{j+1}$ conjugates of relators and their inverses.  For a tuple on $m$
points let $D,d=D/m$ be as in Section~\ref{sec:setting} and $c=k/m$ with $k$
the number of orbits.

In the tests, use tuples indexed by $S$ and the corresponding space
$\cX_{\abs S}$.  In pressure comparisons always use the presentation
on the $r$ tree-aligned letters.  If the original presentation uses
different letters, adjoin the tree letters with their defining words,
express the old letters in the new ones and eliminate the old letters.
In particular, $d$ in the pressure estimates tests a full defining
set of relations on the actual wiring.

\subsection{The tests and their invariance}

\begin{definition}\label{def:tests}
$\Gamma$ passes \emph{test (F)} if for some $C$, every finite transitive
tuple and every word $w$ non-trivial in $\Gamma$,
\begin{equation}\label{eq:F}
 \#\Fix\bigl(w(\bsigma)\bigr)\le C^{1+\abs w}(1+D(\bsigma)).
\end{equation}
It passes \emph{test (E)} if for some $C$ and every $\eta\in\cX_{\abs S}^\infty$
\begin{equation}\label{eq:E}
 h^+(\eta)\le1+C\,d(\eta).
\end{equation}
\end{definition}

Here and in the rest of this subsection write $r=\abs S$.
Summing \eqref{eq:F} over orbits shows that (F) is equivalent to
$R_\eta(w)\le C^{1+\abs w}(c(\eta)+d(\eta))$ for all $\eta\in\cX_r$.
Test (E) gives an equivalent counting bound.  For every $u\ge0$, the transitive $m$-point tuples
with $D\le um$ number at most $(m!)^{1+Cu+o(1)}$; indeed limits of transitive
tuples lie in $\cX_r^\infty$, the set $\{d\le u\}$ is compact, and
for the converse one counts in $d<u$ with $u>d(\eta)$ and lets
$u\downarrow d(\eta)$ using Lemma~\ref{lem:h-basic}(d).  Under (E), for all
$\eta\in\cX_r$,
\begin{equation}\label{eq:E-all}
 h^+(\eta)\le1-c(\eta)+C\,d(\eta),
\end{equation}
by splitting $\eta$ into its finite-orbit part (Lemma~\ref{lem:h-basic}(b))
and its infinite-orbit part (Lemma~\ref{lem:h-basic}(c)).

\begin{lemma}\label{lem:tests-invariant}
Whether $\Gamma$ passes (F), (E), and has an exponential Dehn bound, does not
depend on the finite presentation.
\end{lemma}

\begin{proof}
Express the letters of each presentation as fixed words in the other.  Each
relator of the new presentation and each back-and-forth identity is a fixed
product of conjugates of old relators, so after translation $D'=O(D)$, and
the back-and-forth translation changes $O(D)$ arrows.  The number of orbits
grows by at most $O(D)$, since losing one arrow raises the number of weak
components by at most one.  For (F) use in addition that a word of length
$l$ changes at $O(lD)$ points under translation; for (E) start with a transitive tuple with $D\le um$.
Join the at most $1+O(um)$ translated orbits by swapping images
as in Lemma~\ref{lem:h-basic}(d).  This gives a transitive tuple with
$D'=O(um)$, with at most $e^{O(m)}m^{O(um)}$ choices to undo the swaps
and translation errors.  Applying the counting bound in the second
presentation proves it in the first.  Finally a null word of length
$l$ translates to length $O(l)$, each relator in its filling translates
back at bounded area cost, and undoing the substitutions takes
$O(l)$ further relators.  This preserves an exponential area bound.
\end{proof}

\subsection{The pressure of fibre products}

\begin{lemma}\label{lem:pressure-gap-generic}
There is $C_G$ such that for $t$ small enough, every $\eta\in\cX_r$ and
$\zeta=\omega\wedge\eta$,
\[
 0\le p(\omega)-p(\zeta)\le C_Gt^3d(\eta).
\]
If moreover the presentation is the triangle presentation of $G$
(Lemma~\ref{lem:base}) and $\Gamma$ passes (F), then
\begin{equation}\label{eq:pressure-gap-F}
 \bigl\lvert p(\omega)-p(\eta)-t^3d(\eta)\bigr\rvert\le C_Gt^4\bigl(d(\eta)+c(\eta)\bigr).
\end{equation}
\end{lemma}

\begin{proof}
The left inequality is Theorem~\ref{thm:fibre}.  By the cluster expansion of
Appendix~\ref{app:expansion}, at zero field $\log Z_H/M$ minus a term common
to all covers equals $\sum_{j\ge3}t^j\kappa_j$, where $\kappa_j$ is an average
over sheets of local functions of the ball of radius $j$, bounded by $C_0^j$,
and the series starts at $j=3$ because $G$ is simple.  The ball of radius $j$
at a sheet is determined by which words of length at most $2j+1$ return.
Under $\zeta$ the non-trivial words never return, and a trivial word of
length $l$ fails to return with probability at most $A^{l+1}d(\eta)$ by the
Dehn bound and invariance.  So the ball distributions of $\omega$ and $\zeta$
differ by at most $C^{j}d$ at radius $j$, and summing the geometric series
gives the first claim.  Under (F) the non-trivial words return under $\eta$
with probability at most $C^{1+l}(c+d)$, so the same comparison applies to
$\eta$ itself; for the triangle presentation the third-order coefficient
difference is exactly the density $d$ of unclosed triangles
(Lemma~\ref{lem:cycle-coefficient} with $a=1$).
\end{proof}

\subsection{Necessity and sufficiency}

\begin{theorem}\label{thm:tests}
\begin{enumerate}[label=(\alph*)]
\item (necessity) Suppose $s^+(\Gamma)=1$ and, for one $t$ small enough for
 Lemma~\ref{lem:pressure-gap-generic} and one $0<\lambda<\infty$, $\Gamma$ is
 selected (all or connected covers).  Then $\Gamma$ passes (F) and (E).  No
 triangle presentation is needed.
\item (sufficiency) If $\Gamma$ passes (F) and (E), then for every base whose
 triangle presentation presents $\Gamma$ there are $K,k_0,t_0>0$ such that for
 $0<t\le t_0$ the law $\omega$ is the unique maximizer of $\Psi_\lambda$ for
 \[
  \lambda\ge Kt^{-3}\ \ (\text{connected}),\qquad Kt^{-3}\le\lambda\le k_0t^{-4}\ \ (\text{all covers}).
 \]
 In this range $s^-(\Gamma)=s^+(\Gamma)=1$, the normalized logarithmic
 moments converge to $\lambda p(\omega)+1-r$, and the tilted local law
 concentrates on $\omega$ with deviation probability $e^{-\Omega(M\log M)}$.
\end{enumerate}
\end{theorem}

\begin{proof}
(a) For $\eta\in\cX_r^\infty$, maximality, $p(\eta)\ge p(\zeta)$ and
Lemma~\ref{lem:pressure-gap-generic} give
$h^+(\eta)-1\le\lambda(p(\omega)-p(\eta))\le\lambda C_Gt^3d$, i.e.\ (E).  For
the law $\eta$ of a transitive $m$-point tuple, the cyclic gluing of
Corollary~\ref{cor:quotients}(c) produces a law in $\cX_r^\infty$ with
pressure at least $p(\eta)-2J/m$ and $h^-\ge1$, so
$p(\eta)\le p(\omega)+2J/m$.  On the other hand
$p(\eta)-p(\zeta)\ge a_wR_\eta(w)$ with $a_w\ge e^{-C(1+\abs w)}$
(Theorem~\ref{thm:fibre}).  Adding $p(\omega)-p(\zeta)\le C_Gt^3d$ and
multiplying by $m$ gives \eqref{eq:F}.

(b) By \eqref{eq:E-all} and \eqref{eq:pressure-gap-F}, for every
$\eta\in\cX_r$,
\[
 \Psi_\lambda(\omega)-\Psi_\lambda(\eta)\ \ge\ (\lambda t^3/2-C)\,d(\eta)+(1-C_G\lambda t^4)\,c(\eta),
\]
with $c=0$ for connected covers.  Choosing $K$ large and $k_0$ small, the
right side is a positive multiple of $d+c$.  If $d(\eta)=c(\eta)=0$, then by
(F) no non-trivial word returns and all relators return, so $\eta=\omega$.
The remaining claims follow from Lemma~\ref{lem:pressure}, since
$h^-(\omega)\ge1$ (Lemma~\ref{lem:h-basic}(d)).
\end{proof}

The theorem is a criterion at high temperature for bases one may choose; it
does not say that selection at an arbitrary temperature requires the tests.
Requiring (F) only for exact actions would miss tuples that almost satisfy
the relations, which is where the difficulty lies for $V$.

\subsection{The two virtually cyclic groups}

\begin{proposition}\label{prop:Z-Dinf}
$\Z$ and $\Dinf$ pass (F) and (E).  Hence each is selected, in the sense of
Theorem~\ref{thm:tests}(b), on every base whose triangle presentation
presents it; examples are a square (for $\Z$) and the $1$-skeleton of the
barycentric subdivision of a triangulated $\R P^2\vee\R P^2$ (for $\Dinf$).
\end{proposition}

\begin{proof}
For $\Z=\langle a\rangle$ a transitive tuple is one $m$-cycle, so $a^l$
($l\ne0$) has at most $\abs l$ fixed points, and there are $(m-1)!$ transitive tuples out of $m!$.  For
$\Dinf=\langle a,b\mid a^2,b^2\rangle$, replace in a transitive tuple every
cycle of length at least three of $a$ or $b$ by fixed points; this changes
exactly $D$ arrows and yields two involutions with at most $1+D$ orbits, each
an alternating cycle or an alternating path.  A non-trivial alternating word
of length $l$ fixes on a cycle only if the cycle has length at most $l$, and on
a path only points within distance $l$ of an end; so the original tuple has
at most $2(\abs w+1)(1+D)+\abs wD$ fixed points of $w$.  An involution on $m$
points is chosen in at most $2^mm^{m/2}$ ways, so two of them have exponent at
most one, and undoing the modification costs $2^{2m}m^D$.  Both groups are
residually finite, hence sofic.  The bases: $\pi_1$ of a square with no
triangles is $\Z$; $\pi_1(\R P^2\vee\R P^2)=C_2*C_2\cong\Dinf$, and
Lemma~\ref{lem:base} applies.
\end{proof}

%% file: sections/linear.tex
\section{Linear estimates for approximate actions of \texorpdfstring{$V$}{V}}\label{sec:linear}

This section proves Theorem~\ref{thm:A}.  Nothing here uses the soficity of
$V$, except for Proposition~\ref{prop:sharp} and the matching lower
bounds for constrained counts in Proposition~\ref{prop:chi}.  The model plays no role; only finite permutation tuples
appear.  All errors are \emph{counts} of points, not fractions.

\subsection{Thompson's group \texorpdfstring{$V$}{V}}

Let $\mathfrak C=\{0,1\}^{\N}$ and, for a finite word $u$, let
$U_u=\{u\xi:\xi\in\mathfrak C\}$ be the cylinder of $u$.  $V$ is the group of
homeomorphisms $g$ of $\mathfrak C$ for which there are two partitions of
$\mathfrak C$ into the same number of cylinders, $U_{u_1},\dots,U_{u_k}$ and
$U_{v_1},\dots,U_{v_k}$, with $g(u_i\xi)=v_i\xi$; equivalently, $g$ is given
by a pair of finite rooted binary trees with $k$ leaves and a bijection of
the leaves.  It is infinite, simple and finitely presented
(Higman~\cite{higman1974finitely}; Cannon, Floyd and
Parry~\cite{cannonFloydParry1996}), and it is the topological full group of
the groupoid of the one-sided full shift on two letters~\cite[\S6.1]{matui2015topological}.

A \emph{partial swap} is an element exchanging two disjoint cylinders $U_u$,
$U_v$ by $u\xi\leftrightarrow v\xi$ and fixing the (non-empty) complement.  A
\emph{disjoint swap product} is a product of partial swaps with pairwise
disjoint supports whose union is not all of $\mathfrak C$.

\begin{lemma}\label{lem:V-basic}
\begin{enumerate}[label=(\alph*)]
\item $V$ is generated by finitely many partial swaps.
\item Any two non-trivial disjoint swap products are conjugate in $V$.  If
 they are defined on a common partition with at most $m$ leaves, the
 conjugating element can be given by a tree pair with $O(m+1)$ leaves.
\item Fix a finite generating set.  An element given by a tree pair with $m$
 leaves has word length $O(m^3)$; conversely an element of word length $l$
 has a tree pair with $O(1+l)$ leaves.
\item For every non-empty proper clopen set $U$, the subgroup $V_U$ of
 elements supported in $U$ is isomorphic to $V$ via an isomorphism
 $\theta_U$ induced by a prefix-replacing homeomorphism
 $\mathfrak C\to U$; any two such subgroups are conjugate by an element
 mapping one set onto the other.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) A conjugate of a partial swap exchanges two disjoint clopen sets by a
piecewise prefix replacement; refining into cylinders, it is a disjoint swap
product, hence a product of partial swaps.  So the partial swaps generate a
non-trivial normal subgroup, which is $V$ by simplicity, and finitely many
suffice since $V$ is finitely generated.

(b) Splitting a swapped pair $(U_u,U_v)$ into $(U_{u0},U_{v0})$ and
$(U_{u1},U_{v1})$ does not change the element, and splitting a fixed cylinder
of the complement does not either; so two disjoint swap products can be
written with the same number of swapped pairs and the same number of fixed
cylinders.  The element of $V$ mapping the cylinders of one list onto the
corresponding cylinders of the other conjugates one product to the other.

(c) The second statement holds because the common refinement of two tree
pairs has at most the sum of their numbers of internal vertices.  For the
first, it suffices to treat a set of generators consisting of a rotation $x$
(mapping $U_0,U_{10},U_{11}$ to $U_{00},U_{01},U_1$ in order), its copy
inside $U_1$, the swaps $0\leftrightarrow10$ and $0\leftrightarrow1$,
and their copies inside $U_1$.  For $j\ge1$ conjugating a copy
in $U_1$ by $x^{-(j-1)}$ gives its copy in $U_{1^j}$ at cost $O(j+1)$.
The two swaps handle consecutive comb leaves and the final pair,
respectively.  Every tree with $m$ leaves becomes the
right comb after at most $m$ rotations, each moving the left subtree of a node
on the right spine onto the spine, and a permutation of the leaves of a comb
is a product of at most $m^2$ adjacent swaps.  Doing this for both trees of
the pair gives $O(m)$ operations of length $O(m)$ plus $O(m^2)$ swaps of
length $O(m)$.

(d) Choose any homeomorphism $\mathfrak C\to U$ that maps the cylinders of a
partition of $\mathfrak C$ onto the cylinders of a partition of $U$ by prefix
replacement; conjugation by it maps $V$ onto $V_U$.  If $U,U'$ are non-empty
proper clopen sets, an element of $V$ maps $U$ onto $U'$ and the complement
onto the complement (equalize the numbers of cylinders by splitting).
\end{proof}

Fix once and for all a finite generating set $S$ of partial swaps
(Lemma~\ref{lem:V-basic}(a)), a finite presentation $\langle S\mid B\rangle$
of $V$, and a partial swap $s_0\in S$.  For every group element used below we
fix a word.  Let $\delta\ge1$ be such that the Dehn function of this
presentation is $O(n^\delta)$; Guba proved that $V$ has a polynomial Dehn
function, with exponent $\delta=11$~\cite{guba2000polynomial}, and Lorrain's
preprint improves this to $\delta=6$~\cite[Theorem~5.7]{lorrain2026dehn}.  Only the
polynomial bound matters for the results; $\delta$ enters the exponent of
$\abs w$ in Theorem~\ref{thm:A}(a).

For a tuple $\bsigma$ on a finite set $X$, $m=\abs X$, we use
$D,f,H=D+f$ of Theorem~\ref{thm:A}, and $\operatorname{diff}(P,Q)=\#\{x:Px\ne
Qx\}$.

\begin{lemma}[equalities hold up to $D$]\label{lem:hamming}
If two words $u,v$ of total length $l$ are equal in $V$, then
$\operatorname{diff}(u(\bsigma),v(\bsigma))\le C(1+l)^\delta D(\bsigma)$.
\end{lemma}

\begin{proof}
$uv^{-1}$ is freely equal to a product of at most $C(1+l)^\delta$ conjugates
of relators and their inverses.  The permutation of a conjugate $grg^{-1}$
moves exactly as many points as $r(\bsigma)$, at most $D$; a product of such
permutations moves at most the sum.
\end{proof}

\begin{lemma}[local copies]\label{lem:copies}
Let $U$ be a non-empty proper clopen set and $\bsigma^U=(\sigma(\theta_U(s)))_{s\in S}$
the tuple of the copy (each $\theta_U(s)$ evaluated through its fixed word).
Then $D(\bsigma^U)=O_U(D)$ and $\abs{f(\bsigma^U)-f(\bsigma)}=O_U(D)$.
Moreover every tuple has at most $H(\bsigma)$ orbits; in particular
$\bsigma^U$ has $O_U(H)$ orbits.
\end{lemma}

\begin{proof}
The relators of the copy are words equal to $1$ in $V$, so
Lemma~\ref{lem:hamming} gives the first claim.  Common fixed points of
$\bsigma$ are fixed by every word, so $f(\bsigma^U)\ge f(\bsigma)$.  For the
converse we compare copies.  If $U_1\subset U_2$, the generators of the copy
in $U_1$ are words in those of $U_2$, so up to $O(D)$ points
$\Fix(\bsigma^{U_2})\subseteq\Fix(\bsigma^{U_1})$ (here $\Fix$ denotes common
fixed sets).  For any two $U,U'$ the copies are conjugate by an element
$g$ (Lemma~\ref{lem:V-basic}(d)), so their common fixed sets correspond under
$\sigma(g)$ up to $O(D)$ points and have the same size up to $O(D)$.
Together, the common fixed sets of comparable copies differ by $O(D)$ points,
and passing through a small cylinder contained in both (or a union of small
cylinders in each) this holds for all pairs.  Each $s\in S$ is supported in a
proper clopen set $U_s$ and is a word in the generators of the copy in $U_s$;
hence up to $O(D)$ points every common fixed point of $\bsigma^U$ is fixed by
$\sigma_s$, for every $s$.  This gives $f(\bsigma^U)\le f+O(D)$.

Finally, a finite action of $V$ is trivial since $V$ is simple and infinite.
An orbit of $\bsigma$ with at least two points therefore contains a point
moved by some relator, and distinct orbits contain distinct such points; an
orbit with one point is a common fixed point.
\end{proof}

\subsection{Averages of commuting swaps}

We use complex matrices: a permutation $P$ of $X$ acts by $Pe_x=e_{Px}$,
$\tau=\Tr/m$ and $\rho=\rk/m$.  For permutations $\operatorname{diff}(P,Q)/m$
bounds both $\rho(P-Q)$ and $\abs{\tau(P)-\tau(Q)}$.

\begin{lemma}\label{lem:rank-trace}
If $\norm T\le b$ (operator norm), then $\abs{\rho(T)-\tau(T)}\le(1+b)\rho(T^2-T)$.
\end{lemma}

\begin{proof}
$W=\ker(T^2-T)$ is $T$-invariant and $T|_W$ is idempotent, so its rank equals
its trace.  The quotient by $W$ has dimension $a=\rk(T^2-T)$; it changes the
rank by at most $a$ and the trace by at most $ba$.
\end{proof}

\begin{lemma}[averages of swaps]\label{lem:average}
There is $C$, and for every $k\ge1$ a constant $C_k$, such that for every
tuple $\bsigma$ on $m$ points with $k_{\mathrm{orb}}$ orbits
\[
 p:=\#\Fix\sigma(s_0)\ \le\ k_{\mathrm{orb}}+C2^{-k}m+C_kD .
\]
\end{lemma}

\begin{proof}
Write $E=C_kD/m$; constants in $O(E)$ may depend on $k$, all others do not.
Choose a small cylinder $W_0$ such that for every $s\in S$ the complement of
$\operatorname{supp}(s)\cup W_0$ contains a cylinder $W_s$.  In $W_0$ take
$k$ pairs of disjoint cylinders and let $e_1,\dots,e_k$ be the corresponding
partial swaps; in each $W_s$ take another such family $e^s_1,\dots,e^s_k$.
Put
\[
 P=\prod_{i=1}^k\frac{I+\sigma(e_i)}2,\qquad Q_s=\prod_{i=1}^k\frac{I+\sigma(e^s_i)}2,\qquad L_s=\frac{I+\sigma(s)}2 .
\]
Expanding a product of such averages over independent disjoint swaps, every
non-empty partial product is a disjoint swap product, hence conjugate to
$s_0$ by an element of bounded word length (Lemma~\ref{lem:V-basic}(b)); so by
Lemma~\ref{lem:hamming} its normalized trace is $p/m+O(E)$.  Hence
\begin{align*}
 \tau(P)&=2^{-k}+(1-2^{-k})\tfrac pm+O(E),\qquad
 \tau(Q_sP)=2^{-2k}+(1-2^{-2k})\tfrac pm+O(E),\\
 \tau(L_sQ_s)&=\tfrac12\tau(Q_s)+\tfrac12\tfrac pm+O(E),
\end{align*}
the last because $s$ is a partial swap disjoint from the $e^s_i$.  Each factor
of $P$ and $Q_s$ is idempotent up to a rank error $O(E)$, since
$(I+\sigma(e))^2/4-(I+\sigma(e))/2=(\sigma(e)^2-I)/4$ for a swap $e$.
The factors commute up to rank errors $O(E)$ (Lemma~\ref{lem:hamming}); multiplying on either side does not increase
the rank of a difference, so $\rho(P^2-P),\rho(Q_s^2-Q_s)=O(E)$, and $P,Q_s$
commute up to $O(E)$ in rank, as do $Q_s$ and $L_s$.  Therefore $(I-Q_s)P$ and
$(I-L_s)Q_s$ are idempotent up to rank $O(E)$, have norm at most $2$, and
traces $\tau(P)-\tau(Q_sP)=O(2^{-k}+E)$ and
$\tfrac12(\tau(Q_s)-p/m)+O(E)=O(2^{-k}+E)$.  By Lemma~\ref{lem:rank-trace}
their ranks are $O(2^{-k}+E)$.  Writing $P=Q_sP+(I-Q_s)P$ and
$(I-\sigma(s))Q_s=2(I-L_s)Q_s$,
\[
 \rho\bigl((I-\sigma(s))P\bigr)\le C(2^{-k}+E)\qquad(s\in S).
\]
The vectors in the image of $P$ fixed by all $\sigma(s)$ are constant on
orbits, a space of dimension at most $k_{\mathrm{orb}}$; the map
$v\mapsto((I-\sigma(s))v)_s$ on the image of $P$ has this kernel, so
$\rho(P)\le k_{\mathrm{orb}}/m+C(2^{-k}+E)$.  Finally $\norm P\le1$, so by
Lemma~\ref{lem:rank-trace} $\tau(P)\le\rho(P)+O(E)$, and
$(1-2^{-k})p/m\le k_{\mathrm{orb}}/m+C2^{-k}+O(E)$.
\end{proof}

\subsection{Exact finite subgroups and majority repair}

\begin{lemma}[majority repair]\label{lem:majority}
Let a finite group $K$ act on a finite set $Y$ and let $P$ be a permutation
of $Y$.  There is a permutation $Q$ commuting with the action of $K$ such that
\[
 \abs K\cdot\#\{x:Qx\ne Px\}\ \le\ 2\sum_{a\in K}\#\{x:P(ax)\ne aP(x)\}.
\]
\end{lemma}

\begin{proof}
If for some $y$ more than half of the $a\in K$ satisfy $a^{-1}P(ax)=y$, put
$Q_0(x)=y$.  The domain of $Q_0$ is $K$-invariant and $Q_0$ is equivariant
(substitute $ab$ for $a$).  It is injective: if $Q_0(x)=Q_0(x')=y$, two strict
majorities of $K$ intersect, so $P(ax)=ay=P(ax')$ for a common $a$.  A point
$x$ where $Q_0$ is undefined or differs from $P(x)$ violates
$P(ax)=aP(x)$ for at least half of the $a$, which gives the count.  Finally,
the domain and the range of $Q_0$ are $K$-invariant with complements
containing the same number of orbits of each type, so $Q_0$ extends
equivariantly.
\end{proof}

From now on $K\le V$ is an elementary abelian $2$-group of order $L=2^k$
whose non-trivial elements are disjoint swap products on one partition with
$O(1+k)$ leaves, supported in a clopen set $W$, and $U$ is a non-empty proper
clopen set disjoint from $W$, with copy $\theta=\theta_U$.  Every element of
$K$, every product of two, and every commutator $[a,\theta(s)]$ has a word of
length $O((1+k)^3)$ (Lemma~\ref{lem:V-basic}(c)); write
$P_0(k)=C(1+k)^{3\delta}$, where $C$ is chosen independently of $k,m,\bsigma$ to cover
the bounds in Proposition~\ref{prop:exact}.  We fix $U$ and $\theta$
independently of $k$, split a fixed cylinder in $W$ into $2k$ leaves,
and use short representatives for the products of the $k$ swaps.

\begin{proposition}[making $K$ exact]\label{prop:exact}
For every tuple $\bsigma$ on $X$ there are a set $Y\supseteq X$ with
$\abs Y-\abs X\le P_0(k)D$, an action $\rho$ of $K$ on $Y$ with
$\operatorname{diff}(\rho(a),\sigma(a))\le P_0(k)D$ for all $a\in K$ (the
$\sigma(a)$ extended by the identity), and permutations $B_s$ of $Y$
commuting with $\rho(K)$, with $\operatorname{diff}(B_s,\sigma(\theta(s)))\le
P_0(k)D$, such that the $S$-tuple $(B_s)$ has $H\le P_0(k)H(\bsigma)$.
\end{proposition}

\begin{proof}
For all $a,b\in K$, $\operatorname{diff}(\sigma(a)\sigma(b),\sigma(ab))\le
C_0(1+k)^{3\delta}D$ by Lemma~\ref{lem:hamming}.  By the uniform stability of finite groups of Becker and
Chapman~\cite[Theorem~1.2]{beckerChapman2023stability}, applied with
$\delta_{\mathrm{BC}}\le C_0(1+k)^{3\delta}D/m$, there is an action $\rho$ on a set of size at
most $(1+1218\delta_{\mathrm{BC}})m$ within normalized distance
$2039\delta_{\mathrm{BC}}$ of $\sigma$; their distance between permutations of
different sets counts the disagreements on $X$ plus the added points, so the counts have the stated order since $\delta_{\mathrm{BC}}\le1$.
For $m=0$ take $Y$ empty.  The constants do not depend on
$K$.  Since $\theta(s)$ commutes with $K$ in $V$ (disjoint supports), each
$\sigma(\theta(s))$ commutes with every $\sigma(a)$ up to $d=P_1(k)D$ points,
where $P_1(k)=C_1(1+k)^{3\delta}$ bounds the errors obtained so far, and
$\operatorname{diff}(\rho(a),\sigma(a))\le c=P_1(k)D$; so it commutes with
$\rho(a)$ up to $d+2c$ points, and Lemma~\ref{lem:majority} gives $B_s$ at
distance at most $2(d+2c)=6P_1(k)D$, which is at most $P_0(k)D$ once $C\ge6C_1$.
Finally
$H(B)\le H(\bsigma^U)+O(\abs Y-\abs X)+O(\max_s\operatorname{diff})$ by
Lemma~\ref{lem:copies}, since changing an arrow changes each relator at a
bounded number of points.
\end{proof}

\subsection{Contraction of free orbits}

Let $Z_0$ be the set of free $\rho(K)$-orbits ($L$ points each) and $Z_1$ the
set of the other orbits.  Each $B_s$ commutes with $\rho(K)$, so it maps
orbits onto orbits of the same type; we obtain $S$-tuples $\bsigma_0$ on the
set $Z_0$ and $\bsigma_1$ on $Z_1$ (the points of these tuples are orbits).

\begin{proposition}[contraction]\label{prop:contraction}
$H(\bsigma_0)\le P_0(k)H(\bsigma)/L$ and $H(\bsigma_1)\le P_0(k)H(\bsigma)$.
\end{proposition}

\begin{proof}
If a relator moves a free orbit $O$, it moves all $L$ points of $O$.  If $O$
is fixed by every $B_s$, then either all relators hold on $O$, in which case
$(B_s|_O)$ is a finite action of $V$, hence trivial, and all $L$ points are
common fixed points; or some relator acts non-trivially on $O$, and since it
commutes with the free action of $K$ on $O$ it moves all $L$ points.  These
cases are disjoint, so $H(\bsigma_0)\le H(B)/L$.  The bound for $\bsigma_1$
is the same argument with $L$ replaced by $1$.
\end{proof}

The tuple $\bsigma_0$ is again a tuple for the same presentation, and
$P_0(k)/L=C(1+k)^{3\delta}2^{-k}$ can be made small by fixing $k$ once.

\begin{proposition}[linear bound for the partial swap]\label{prop:swap-linear}
For every tuple $\bsigma$,
$\#\Fix\sigma(s_0)\le f(\bsigma)+C\,D(\bsigma)$.  Moreover, for each fixed
choice of $K$ as above, the number of points of $Y$ in non-free
$\rho(K)$-orbits is at most $C_kH(\bsigma)$.
\end{proposition}

\begin{proof}
Let $p=\#\Fix\sigma(s_0)$.  For $a\in K$, $a\theta(s_0)$ is a disjoint swap
product, hence conjugate to $s_0$, so
$\#\Fix(\rho(a)B_{s_0})=p+O_k(D)$.  Average over $a\in K$.  If $B_{s_0}$
maps the orbit of $x$ to another orbit, no $a$ satisfies
$\rho(a)B_{s_0}x=x$; if it preserves the orbit $O\ni x$, the number of such $a$
is the order of the stabilizer of $x$, so the points of $O$ contribute
$\abs O\cdot\abs{\mathrm{Stab}}/\abs K=1$ to the average.  Thus the average of
$\#\Fix(\rho(a)B_{s_0})$ is the number of orbits preserved by $B_{s_0}$.
Hence
\[
 p\le\#\Fix\sigma_0(s_0)+\#\Fix\sigma_1(s_0)+O_k(D).
\]
Every point of a non-free orbit is fixed by some $\rho(a)$, $a\ne1$, which is
conjugate to $s_0$; so $\abs{\bigcup Z_1}\le(L-1)(p+O_k(D))$.  Apply
Lemma~\ref{lem:average} with a fixed integer $j$ in place of $k$ to
$\bsigma_1$, whose number of points is at most $\abs{\bigcup Z_1}$ and whose
number of orbits is at most $H(\bsigma_1)$:
\[
 \#\Fix\sigma_1(s_0)\le C2^{-j}(L-1)p+C_{j,k}H(\bsigma).
\]
Fix $k$ with $P_0(k)/L\le1/4$ and then $j=j(k)$ with
$C2^{-j}(L-1)\le1/4$.  Move the resulting $p/4$ to the left and
absorb the error terms into $C'_k H$ using $D\le H$.  This gives
\[
 p\le\tfrac43\#\Fix\sigma_0(s_0)+C'_k H,\qquad H(\bsigma_0)\le H/4 .
\]
Take $A\ge\tfrac32 C'_k$ and induct on the integer $H$.  For $H=0$
the set is empty by Lemma~\ref{lem:copies}.  For $H>0$ the induction
hypothesis on $\bsigma_0$ gives $p\le(A/3+C'_k)H\le AH$.  Removing the
common fixed points does not change $D$ and makes $f=0$, so
$p\le f+AD$.  For the second claim, every point of a non-free orbit is fixed
by some $\rho(a)$, $a\ne1$, and $\#\Fix\rho(a)\le\#\Fix\sigma(a)+O_k(D)\le
f+O_k(D)$ by the first claim applied to the conjugate $a$ of $s_0$; sum over
$a\ne1$.
\end{proof}

\subsection{Intertwining matrices and all non-trivial words}

Let $\alpha,\beta:V\to V$ be the copies in $U_{00}$ and $U_{10}$ obtained by
prefixing $00$ and $10$.  Write $\norm A_\Sigma=\sum_{x,y}\abs{A_{xy}}$.  For
a tuple $\bsigma$ on $X$ and a non-negative matrix $T$ on $X$ with all row and
column sums at most $1$, put
\[
 e(\bsigma,T)=\sum_{s\in S}\bigl\lVert\sigma(\beta(s))T-T\sigma(\alpha(s))\bigr\rVert_\Sigma .
\]
In a word estimate, $\sigma(\alpha(u))$ denotes substitution of the
chosen words for the letters $\alpha(s)$, and similarly for $\beta$.
Changing representatives costs an additional Hamming error as in
Lemma~\ref{lem:hamming}.
Multiplying by permutation matrices does not change $\norm\cdot_\Sigma$,
$\norm{(P-P')T}_\Sigma\le2\operatorname{diff}(P,P')$, and for a word $u$ of
length $l$ one gets
$\norm{\sigma(\beta(u))T-T\sigma(\alpha(u))}_\Sigma\le l\,e$.

\begin{theorem}[trace bound]\label{thm:trace}
There is $C$ such that $\Tr(T)\le C\bigl(H(\bsigma)+e(\bsigma,T)\bigr)$ for
every tuple $\bsigma$ and every such $T$.
\end{theorem}

\begin{proof}
Inside the copy of $V$ in $U_0$ take $k$ disjoint pairs of cylinders in one
cylinder and let $A$ be the group of the corresponding swaps.  Let
$K=\{\alpha(a)^{-1}\beta(a):a\in A\}$; it is elementary abelian of order
$L=2^k$, supported in $U_{000}\cup U_{100}$.  For $\theta$ use the
prefix-replacing map $00\mapsto001$, $10\mapsto101$, $01\mapsto01$,
$11\mapsto11$, whose image avoids the support of $K$; with $\iota$ the copy
obtained by prefixing $1$ one has
\begin{equation}\label{eq:theta-iota}
 \theta\alpha=\alpha\iota,\qquad\theta\beta=\beta\iota ,
\end{equation}
and these embeddings do not depend on $k$.  Apply
Propositions~\ref{prop:exact} and~\ref{prop:contraction}, extending $T$ by
zero rows and columns on $Y\setminus X$.

\emph{Trace.}  For $g=\alpha(a)^{-1}\beta(a)$,
$\abs{\Tr(\rho(g)T)-\Tr(T)}\le C_k(D+e)$: replace $\rho(g)$ by
$\sigma(\alpha(a))^{-1}\sigma(\beta(a))$ at cost $O_k(D)$, then
$\sigma(\beta(a))T$ by $T\sigma(\alpha(a))$ at cost $O_k(e)$, and use
invariance of the trace under conjugation.  Let $J:\R^{Z_0}\to\R^Y$ send the basis vector of $O\in Z_0$
to $\one_O/\sqrt L$, and put $T_0=J^*TJ$.  Then its
entries are $L^{-1}$ times the total weight of $T$ between two orbits, so
$T_0$ is non-negative with row and column sums at most $1$.  The average
$\Pi=L^{-1}\sum_g\rho(g)$ is the orthogonal projection onto functions
constant on orbits; its part on free orbits is $JJ^*$, and each non-free
orbit contributes at most $1$ to $\Tr(\Pi T)$.  By
Proposition~\ref{prop:swap-linear} there are at most $C_kH$ non-free orbits,
so
\begin{equation}\label{eq:trace-step}
 \Tr(T)\le\Tr(T_0)+C_k(H+e).
\end{equation}

\emph{Error.}  Since $B_s$ commutes with $\rho(K)$ and maps free orbits to
free orbits, $B_sJ=J\sigma_0(s)$ and $J^*B_s=\sigma_0(s)J^*$; hence, with
$B(u)$ the evaluation of a word in the $B_s$,
\[
 \sigma_0(\beta(s))T_0-T_0\sigma_0(\alpha(s))=J^*\bigl\{B(\beta(s))T-TB(\alpha(s))\bigr\}J ,
\]
and $\norm{J^*MJ}_\Sigma\le\norm M_\Sigma/L$.  Replacing $B(\beta(s))$,
$B(\alpha(s))$ by $\sigma(\theta\beta(s))$, $\sigma(\theta\alpha(s))$ costs
$O(P_0(k)D)$ (fixed word lengths), the identities \eqref{eq:theta-iota} cost
$O(D)$, and the remaining difference for the fixed elements $\iota(s)$ is
$O(e)$.  No non-free point is discarded here.  With
Proposition~\ref{prop:contraction},
\[
 H(\bsigma_0)+e(\bsigma_0,T_0)\le\frac{C(1+k)^{3\delta}}{2^k}\bigl(H+e\bigr),
\]
with $C$ independent of $k$.  Fix $k$ so that the factor is at most $1/2$ and
iterate \eqref{eq:trace-step}: the costs form a geometric series bounded by
$2C_k(H+e)$, and since $H$ is a non-negative integer and $H+e$ halves at each
step, after finitely many steps $H=0$, the set is empty and the trace is
zero.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:A}(a)]
Let $w$ be non-trivial in $V$, of length $l$.  It maps some cylinder $U_u$
onto a disjoint cylinder $U_v$ by $u\xi\mapsto v\xi$, with non-empty
complement and $\abs u+\abs v=O(1+l)$ by Lemma~\ref{lem:V-basic}(c).  Start with a pair of
distinct prefixes in a tree diagram.  If one extends the other, append
the bit opposite to the first bit of the extension to both prefixes.
This separates the cylinders.  Append one more common bit if necessary
to leave a nonempty complement.  An element $g$ of
word length $O(1+l)$ maps $U_u$ to $U_{00}$ and $U_v$ to $U_{10}$ preserving
suffixes: while the two prefixes share at least two initial letters, apply
one of finitely many fixed elements moving the cylinder of the first two
letters to $U_0$ (shortening both by one letter); then treat the two
remaining prefixes inside the disjoint cylinders determined by their first
difference, and finish with one of finitely many fixed elements.  Then
$w'=gwg^{-1}$ satisfies $w'\alpha(s)=\beta(s)w'$ for all $s$.  Take
$T=\sigma(g)\sigma(w)\sigma(g)^{-1}$; by Lemma~\ref{lem:hamming},
$e(\bsigma,T)\le C(1+l)^\delta D$, and $\Tr T=\#\Fix\sigma(w)$.  Remove the
common fixed points first (this does not change $D$) and apply
Theorem~\ref{thm:trace}.
\end{proof}

\begin{corollary}[test (F) for $V$]\label{cor:F-V}
For every finite presentation of $V$ the bound of Theorem~\ref{thm:A}(a)
holds with another constant; transitive tuples on at least two points have
$f=0$.  For every $\eta\in\cX_r$ obtained from the tree-aligned generators of
a base presenting $V$,
\[
 R_\eta(w)\le\P_\eta(\text{root orbit has one point})+C(1+\abs w)^\delta d(\eta).
\]
\end{corollary}

\begin{proof}
Translating to another presentation changes $D$ by a constant factor, $f$ by
$O(D)$ (a common fixed point after translation is one before, up to the
arrows changed by the back-and-forth translation) and the word length by a
constant factor.  The second statement follows since $f\le$ number of
one-point orbits and the return frequencies are continuous.
\end{proof}

\subsection{Counting}

\begin{proof}[Proof of Theorem~\ref{thm:A}(b), crude form]
Let $A(m,b)$ be the number of $S$-tuples on $[m]$ with $H\le b$.  We show
$A(m,b)\le m!e^{Cm}m^{Cb}$.  For $b\ge\varepsilon m$ the trivial bound
$(m!)^{\abs S}\le m!\,m^{(\abs S-1)b/\varepsilon}$ suffices; fix $k$ and then
$\varepsilon$ small.  For each $s\in S$ choose a small cylinder $W_s$
disjoint from $\operatorname{supp}(s)$ so that $U=\bigcup_sW_s$ is proper,
let $\theta=\theta_U$, and take $K$ in the complement of $U$ with
$P_0(k)/L\le1/4$, $L=2^k\ge4$.  Apply
Propositions~\ref{prop:exact}--\ref{prop:swap-linear}: with $N=\abs Y$ and $n$
free orbits,
\[
 m\le N\le m+C_kb\le2m,\qquad n\le m/2,\qquad N-Ln\le C_kb,\qquad H(\bsigma_0)\le b/4 .
\]
Label the new points $m+1,\dots,N$.  The original tuple is recovered from:
(1) $N$, $n$ and the action $\rho$, in at most $N!e^{O_k(N)}/n!$ ways (finitely
many orbit types; permuting free orbits does not change the action; order the
orbits by their least label); (2) the tuple $\bsigma_0$, at most $A(n,b/4)$
ways; the lifts of the $B_s$ to free orbits, determined by the image of one
representative per orbit, at most $L^{\abs S n}$ ways; the $B_s$ on non-free
orbits, $N^{O_k(b)}$ ways; and the differences between $B_s$ and
$\sigma(\theta(s))$, $e^{O_k(m)}m^{O_k(b)}$ ways; (3) the permutations
$\sigma(s)$.  For (3), choose words for the generators of $V_{W_s}$ by
substitution in $\theta(S)$, so their permutations are now known; by Lemma~\ref{lem:copies} their tuple has
$O(b)$ orbits, and $\sigma(s)$ commutes with them except at $O(D)$ arrows
(disjoint supports).  After deleting the violating arrows, $\sigma(s)$ is
determined by one image in each of the $O(b)$ weakly connected components,
at cost $e^{O(m)}m^{O(b)}$.  Since $N!/m!\le(2m)^{C_kb}$, there is $C_0$ with
\[
 A(m,b)\le m!\,e^{C_0m}m^{C_0b}\max_{0\le n\le m/2}\frac{A(n,b/4)}{n!}.
\]
By induction $A(n,b/4)/n!\le e^{Cm/2}m^{Cb/4}$, and $C\ge2C_0$ closes the
induction.
\end{proof}

The factor $e^{O(m)}$ comes from the $L^n$ choices of lifts, which are in
fact compensated by the automorphisms of the free orbits.  Making this
precise gives the refined form.

\begin{lemma}[lifting]\label{lem:lifting}
Let $K$ be fixed of order $L$, acting freely on $n$ orbits, and fix an
$S$-tuple $\gamma$ on the set of orbits.  The number of $S$-tuples $(B_s)$ of
permutations commuting with $K$, inducing $\gamma$, and with $H(B)=o(n)$,
is at most $L^ne^{o(n)}$ when $H(\gamma)=o(n)$, uniformly in $\gamma$ and for
any prescribed sublinear bounds.
\end{lemma}

\begin{proof}
Fix a point $x_i$ in each free orbit $i$.  For any word $w$ the
destination of $x_i$ lies in the prescribed orbit $\gamma(w)i$.
Choosing its image there determines $B(w)$ on the entire source orbit,
since $B(w)(a x_i)=a B(w)x_i$ for $a\in K$.  Thus a single orbit image
costs $L$ choices even when there are many orbits.

Choose small cylinders $W_s$ disjoint from $\operatorname{supp}(s)$
with proper union $U$, let $T$ be a fixed generating set of $V_U$, fix an
integer $j\ge2$, and let $z$ be an element of order $j$ supported in a
cylinder disjoint from $U$ (permute $j$ subcylinders cyclically).
\begin{itemize}
\item Specify $B(z)$ in at most $L^n$ ways.  A point on a cycle of
 $\gamma(z)$ shorter than $j$ is fixed by $\gamma(z)^i$ for some
 $1\le i<j$.  Each $z^i$ is non-trivial, so Theorem~\ref{thm:A}(a)
 bounds the total number of such points by $O_j(H(\gamma))=o_j(n)$.
 The other cycles use at least $j$ points each, leaving at most
 $n/j+o_j(n)$ cycles in all.
\item For each $t\in T$ delete the arrows $i\to\gamma(z)i$ on which
 $B(t)B(z)x_i=B(z)B(t)x_i$ fails.  There are $o_j(n)$ such arrows by
 Lemma~\ref{lem:hamming} and $H(B)=o(n)$.  Each deletion increases
 the number of weak components by at most one.  In each component
 choose the image under $B(t)$ of one representative.  Commutation
 propagates it along surviving arrows, in either direction, and
 $K$-equivariance supplies every other image on the same orbit.
 Including the deletion sets, the cost for all $t$ is
 $L^{\abs T n/j}e^{o_j(n)}$.
\item For each $s$, write the generators of the copy $V_{W_s}$ as
 fixed words in $T$.  Their lifts are now known.  Their graph on the
 $n$ orbits has $O(H(\gamma))$ components by Lemma~\ref{lem:copies}.
 Since $s$ has disjoint support from this copy, deleting $o(n)$
 exceptional arrows again lets one propagate $B_s$ from one image
 per remaining component.  There are $o(n)$ components, so the cost
 is $e^{o(n)}$.
\end{itemize}
The positions of $o(n)$ exceptions among $O(n)$ arrows cost
$\sum_{i\le o(n)}\binom{O(n)}i=e^{o(n)}$; no destination needs to be paid
because destinations of orbits are known.  Thus for each fixed $j$ the logarithm of the number of lifts is at most
$n\log L+(\abs T/j)n\log L+o_j(n)$, uniformly under the prescribed bounds.
Divide by $n$, take the upper limit, then let $j\to\infty$ with $T$
and $K$ fixed.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:A}(b), refined form]
For $b\ge m/\sqrt{\log m}$ the crude form suffices, since then
$e^{Cm}\le m^{Cb/\sqrt{\log m}}$.  For smaller $b$ run the same recursion.  Since $N=m+O_k(b)$ and
$N-Ln=O_k(b)$ we have $n\sim m/L$.  The free part is invariant under
every $B_s$, so its restriction has $H=O_k(b)=o(n)$, as does the
induced tuple.  This verifies both hypotheses of Lemma~\ref{lem:lifting}.
Put $a=N-Ln$.  Choose the $a$ non-free points and bound the number of
actions on them by $(a!)^{\abs K}$.  On the other points label $n$
copies of the regular $K$-set.  Two labellings give the same action
precisely when they differ by a $K$-equivariant bijection.  Such a
bijection permutes the $n$ copies and chooses the image of the identity
freely in each destination copy.  Thus the automorphism group has order
$L^n n!$, giving at most
\[
 \binom Na\frac{(Ln)!}{L^nn!}(a!)^{\abs K}\le\frac{m!}{L^nn!}m^{O_k(b)}
\]
choices of $\rho$.  Order its free orbits by least label.  The orbit
tuple then costs at most $A(n,b/4)$ choices.  Lemma~\ref{lem:lifting}
bounds its lifts by $L^ne^{o(m)}$, cancelling the factor $L^{-n}$
from the labellings and leaving $A(n,b/4)/n!$ in the recursion.
The images on the $a=O_k(b)$ non-free points cost $m^{O_k(b)}$.
To undo the repairs, specify the positions and new
targets of $O_k(b)$ arrows.  To recover each $\sigma(s)$, record the
$O_k(b)$ deleted arrows from step (3) and one image per remaining
component.  Together with $N,n$ these choices cost $m^{O_k(b)}$,
since $b\ge1$ for a nonempty family on $m>0$ points.  Hence
\[
 \frac{A(m,b)}{m!}\le e^{o(m)}m^{C_1b}\max_{0\le n\le m/2}\frac{A(n,b/4)}{n!},
\]
where $A(0,b)=1$.  The exponent of $m$ sums geometrically.
For any $\epsilon>0$, above a fixed size the logarithmic remainders
sum to at most $\epsilon(m+m/2+\cdots)=2\epsilon m$.
Smaller sizes cost $O_\epsilon(1)$.  The crude estimate at a large-$b$
stopping point is absorbed as above.  This gives $A(m,b)\le m!e^{o(m)}m^{Cb}$
with $o(m)$ uniform in $b$.  Another finite presentation changes $H$ by a
constant factor and the back-translation costs $m^{O(D)}$.
\end{proof}

\begin{corollary}[test (E) for $V$]\label{cor:E-V}
For every finite presentation and $u>0$,
\[
 \limsup_{m\to\infty}\frac{\log\#\{\bsigma\ \text{transitive on }[m]:D(\bsigma)\le um\}}{\log m!}\le1+Cu,
\]
and every approximable law $\eta$ satisfies $h^+(\eta)\le1-c(\eta)+Cd(\eta)$.
In particular, if $V$ is sofic, $s^-(V)=s^+(V)=1$.
\end{corollary}

\begin{proof}
A transitive tuple on $m\ge2$ points has $f=0$, so $H=D$.
Theorem~\ref{thm:A}(b) with $b=um$ bounds the count in the display by
$m!\,e^{o(m)}m^{Cum}$.  Taking logarithms and using
$\log m!\sim m\log m$ proves the transitive bound.
For $\eta$ supported on infinite orbits, apply this bound with
$u>d(\eta)$ and let $u\downarrow d(\eta)$ as in
Lemma~\ref{lem:h-basic}(d).  This proves test~(E), \eqref{eq:E}.
We can now apply \eqref{eq:E-all} to include the finite orbits and
obtain $h^+(\eta)\le1-c(\eta)+Cd(\eta)$ for every approximable law.
For a sofic $V$, $d(\omega)=0$ gives $s^+\le1$ and
Lemma~\ref{lem:h-basic}(d) gives $s^-\ge1$.
\end{proof}

For $u=0$ there are no transitive tuples on $m\ge2$ points satisfying
the constraint.  Under soficity the exponent $1$ describes the right
limit $u\downarrow0$.

\subsection{Sharpness; conditional on Input~\ref{input:CJM}}

\begin{proposition}\label{prop:sharp}
Assume that $V$ is sofic.  For every finite presentation (with $\abs S\ge2$
letters and $b_0=\abs B\ge1$ relators) and every word $w$ non-trivial in
$V$, there are transitive tuples with $D/m\to0$, $D\to\infty$ and
$\#\Fix w(\bsigma)\asymp_wD$.  So the dependence on $D$ in
Theorem~\ref{thm:A}(a) cannot be improved to $o(D)$ for any fixed $w$.
\end{proposition}

\begin{proof}
By soficity and Lemma~\ref{lem:h-basic}(d) there are transitive tuples on
$n$ points (for all large $n$) with $D_n=o(n)$.  Choose a primitive
$v\in\Z^S$ orthogonal to the vector of exponent sums of $w$ and, on a
separate block of $a_n=\lceil\sqrt{n(1+D_n)}\rceil$ points with one
$a_n$-cycle $c$, let the letter $s$ act by $c^{v_s}$; this block is transitive
($v$ primitive) and $w$ acts trivially on it.  Join the two blocks by
exchanging one image of one letter.  Then $m=n+a_n$, $D\le
D_n+b_0a_n+O(1)\le(1+b_0)a_n+O(1)$, $D/m\to0$, and $\#\Fix w\ge a_n-2\abs w$;
the upper bound is Theorem~\ref{thm:A}(a) with $f=0$.
\end{proof}

\begin{proposition}[the best linear coefficient]\label{prop:chi}
Let $\cH(u)$ be the left side of Corollary~\ref{cor:E-V} and
\[
 \chi=\sup\Bigl\{\frac{h^+(\eta)-1}{d(\eta)}:\eta\in\cX_r^\infty,\ d(\eta)>0\Bigr\}.
\]
Write $r=\abs S$ and $b_0=\abs B$.  Without assuming soficity,
$(r-1)/b_0\le\chi<\infty$ and, for $u>0$,
\[
 \cH(u)\le\sup\{h^+(\eta):\eta\in\cX_r^\infty,\ d(\eta)\le u\}
 \le 1+\chi u
 \qquad(\sup\varnothing=-\infty).
\]
If $V$ is sofic the first inequality is an equality, the supremum is
attained, and
\[
 \lim_{u\downarrow0}\frac{\cH(u)-1}{u}=\chi,\qquad
 \cH(u)\ge 1+\frac{r-1}{b_0}u \quad(0<u\le b_0).
\]
\end{proposition}

\begin{proof}
The regular law of the free group on $S$ has exponent $r$.
Take all letters independent
and uniform.  Exposing a fixed reduced nonempty word from a uniform
point gives a collision with probability $O_w(1/m)$, by revealing
previously unused images or preimages.  Thus a fraction $1-o(1)$ of
all tuples lies in each neighbourhood of the free law.  This law has
$d\le b_0$ and $d>0$ since the presented group is not free, which gives
the lower bound on $\chi$.  Corollary~\ref{cor:E-V} gives the upper
bound and handles $d=0$.  Every limit of the constrained transitive
tuples belongs to the compact set in the supremum, so a finite
neighbourhood cover gives the first inequality
(Lemma~\ref{lem:families}(b)).  A nonempty such set has a maximizer by
upper semicontinuity.

For the reverse bound, simply shrinking a neighbourhood at $d=u$ would
not enforce the constraint.  Assume $V$ is sofic.  Given
$\eta\in\cX_r^\infty$ with $d(\eta)>0$ and $0<z<1$ with $zd(\eta)<u$, take
transitive tuples near $\eta$ on $m_1$ points, numbering
$(m_1!)^{h^+(\eta)-o(1)}$ along a subsequence, and conjugates of
low-violation transitive tuples on $m_2$ points (available for every
large $m_2$ by Lemma~\ref{lem:h-basic}(d) applied to $\omega$, with at
least $m_2!/m_2$ conjugates), with
$m_1/(m_1+m_2)\to z$; join them by swapping images of one letter at two prescribed
points, one in each block.
This is reversible up to polynomial factors and adds $O(1)$ violations, so
\[
 \cH(u)\ge1+z\bigl(h^+(\eta)-1\bigr).
\]
For $0<d(\eta)\le u$ let $z\uparrow1$.  When $d(\eta)=0$,
$h^+(\eta)=1$ and the approximations to $V$ alone give the lower
bound.  This proves equality for each $u>0$.  For a fixed law with
$d(\eta)>0$ take $0<u<d(\eta)$ and let $z\uparrow u/d(\eta)$.
Taking the supremum of the resulting slope bounds proves the limit.
Using the free law with $z\uparrow u/b_0$ yields the last inequality.
\end{proof}

%% file: sections/selection.tex
\section{The phase of \texorpdfstring{$V$}{V}}\label{sec:selection}

Throughout this section $G$ is the base of Section~\ref{subsec:base} with
$\pi_1(X(G))\cong V$, the presentation is its triangle presentation
($r$ letters, one relator for each of the $b_0$ triangles), the field $h\in\R$
is fixed, all edges carry the same $J>0$, and $t=\tanh J$, $a=\sech^2h$.
We write $\omega$ for the regular law and $\iota$ for the trivial law, and
$p_t$ for the pressure.  The number $\pV=p_t(\omega)$ is defined by the
convergent expansion of Appendix~\ref{app:expansion} applied to the normal
$V$-cover of $G$, with one copy of the chosen spanning tree per element of
$V$.  Sum the local coefficients over one such copy.  This gives the
pressure of a local law in the sense of
Lemma~\ref{lem:pressure} only when $\omega\in\cX_r$, which is where soficity
enters.

\subsection{Pressure gaps (Theorem~\ref{thm:B}(a),(b))}

\begin{lemma}[the coefficient of a simple cycle]\label{lem:cycle-coefficient}
Give the edges of $G$ independent variables $t_e$ and lift them to every
cover.  Let $C$ be a simple cycle of $G$ of length $j$ and $\mu_C$ the
multilinear monomial $\prod_{e\in C}t_e$.  For every finite cover $H$ with
$M$ sheets, the coefficient of $\mu_C$ in $\log Z_H$ equals
\[
 M\,\kappa_C+a^j\,\#\Fix(\mathrm{hol}_C),
\]
where $\kappa_C$ does not depend on the cover and $\mathrm{hol}_C$ is the
holonomy of $C$ (from any base point on $C$).
\end{lemma}

\begin{proof}
The coefficient of a monomial is unchanged if all variables outside its
support are set to $0$.  Then the lift of $C$ is a disjoint union of cycles,
one cycle of length $lj$ for every cycle of length $l$ of $\mathrm{hol}_C$,
and the remaining vertices are isolated.  After removing the factors $(2\cosh h)^{|V(H)|}\prod_e\cosh J_e$
in Appendix~\ref{app:expansion}, a cycle of length $lj$ contributes $\Tr(P^l)$ with
\[
 P=\prod_{e\in C}M_e,\qquad M_e(x,y)=\frac{e^{h(x+y)/2}}{2\cosh h}(1+t_exy),\quad x,y\in\{\pm1\}.
\]
At $t=0$ each $M_e$ is a rank-one projection, so $P$ has eigenvalues
$\mu_+=1+O(t)$ and $\mu_-$, analytic near $0$, and
$\mu_-\mu_+=\det P=\prod_e\det M_e=\prod_e at_e$.  Hence
\[
 \log\Tr(P^l)=l\log\mu_++\log\bigl(1+(\mu_-/\mu_+)^l\bigr),\qquad
 \frac{\mu_-}{\mu_+}=\frac{\prod_eat_e}{\mu_+^2}.
\]
Summing $l\log\mu_+$ over the cycles of $\mathrm{hol}_C$ gives $M\log\mu_+$.
The second term contains $\mu_C$ only for $l=1$, with coefficient $a^j$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:B}(a),(b)]
By the expansion of Appendix~\ref{app:expansion} (Proposition~\ref{prop:expansion}),
for $t\le t_0$ and every finite cover,
$M^{-1}\log Z_H=c_0(t,h)+\sum_{j\ge3}t^j\kappa_j(H)$, where $\kappa_j(H)$ is the
average over sheets of a function of the projected ball of radius $j$,
bounded by $C_0^j$, and the same expansion with the same local functions
defines $p_t$ on $\cX_r$ and on this normal cover.  Introduce edge variables
as in Lemma~\ref{lem:cycle-coefficient}.  The coefficient of a monomial
depends only on the lift of its support; it vanishes if the support is
disconnected; and if every simple cycle of a connected support is trivial in
$V$, then every closed walk in the support is trivial in $V$ (closed walks
are products of conjugates of simple cycles), so under $\omega$ the lift of
the support is a disjoint union of copies, exactly as under $\iota$, and the
coefficients per sheet agree.

\emph{Order three.}  A connected edge multiset of size at most three in a
simple graph that contains a cycle is a triangle with each edge once; all
other supports are trees, whose coefficients do not depend on the cover.
Every triangle closes under $\omega$, so by
Lemma~\ref{lem:cycle-coefficient} the third-order coefficients of $\omega$
and $\eta$ differ by $a^3\sum_T(1-R_\eta(w_T))=a^3d(\eta)$.

\emph{Higher orders.}  The projected ball of radius $j$ is determined by the
returns of the words of length at most $2j+1$, of which there are at most
exponentially many.  Under $\eta$, a word that is trivial in $V$ fails to
return with probability at most $C(1+j)^\delta d(\eta)$
(Lemma~\ref{lem:hamming} and invariance), and a non-trivial word returns with
probability at most $C(1+j)^\delta d(\eta)$ when $\eta$ puts no mass on
one-point orbits (Corollary~\ref{cor:F-V}).  Hence
$\abs{\kappa_j(\omega)-\kappa_j(\eta)}\le C_1^jd(\eta)$, and
$\sum_{j\ge4}(C_1t)^jd=O(t^4d)$.  This proves (a), with a relative error
uniform in $d$.

For (b) compare $\iota$ with $\omega$.  A connected support of size at most
$g$ that contains a cycle non-trivial in $V$ contains a simple cycle
non-trivial in $V$, of length at least $g$, hence is such a cycle of length
exactly $g$ with each edge once.  The coefficient per sheet is
$\kappa_C+a^g$ under $\iota$ and $\kappa_C$ under $\omega$.
Indeed, a nonidentity holonomy of finite order $l$ lifts the cycle to
cycles of length $lg$ with $l\ge2$, so Lemma~\ref{lem:cycle-coefficient}
applies on each component.  For infinite order each lift is a bi-infinite line with edge
labels repeating every $g$ steps.  On this support alone, close the line
after $l\ge3$ periods.  Since $lg>2g+1$, the projected radius-$g$ balls
are unchanged.  By locality the degree-$g$ coefficient per period on the
line equals the coefficient per sheet on this finite cyclic cover.
Its holonomy is an $l$-cycle with no fixed points, so the lemma gives
$\kappa_C$ with no $a^g$ term.  All other
coefficients of order at most $g$ agree, and the tail is $O(t^{g+1})$.
\end{proof}

\begin{remark}
For a numerical check of Lemma~\ref{lem:cycle-coefficient}, take a triangle and
its connected double cover (a hexagon).  Then $\log Z_{\mathrm{triangle}}-\frac12\log
Z_{\mathrm{hexagon}}=(at)^3(1+O(t))$; at $h=0$ and $t=0.005$ the ratio to
$(at)^3$ is $0.9999999$, and at $h=0.4$ it is $0.9957$.  This is an
illustration, not part of the proof.
\end{remark}

\subsection{The end point without soficity (Theorem~\ref{thm:B}(c))}

Put $\Delta=\pG-\pV>0$, $\Lambda=1/\Delta$, $K_t=\Lambda(at)^3$; by
Theorem~\ref{thm:B}(b) and $g\ge4$, $K_t\to\infty$ as $t\downarrow0$.  Let
$\mathcal R_m$ be the set of tuples on $m\ge2$ points with no common fixed
point, $p_{\bsigma}$ the pressure per sheet of the corresponding $m$-sheeted
cover, and
\[
 E(\bsigma)=\Lambda m(\pV-p_{\bsigma}).
\]
A tuple in $\mathcal R_m$ has no one-point orbit, so by
Theorem~\ref{thm:B}(a), for $k_\pm=K_t(1\pm C_2t)$,
\begin{equation}\label{eq:E-D}
 k_-D(\bsigma)\le E(\bsigma)\le k_+D(\bsigma),
\end{equation}
and $E$ is additive under disjoint unions.  We take $t$ so small that
$k_->C+1$, $C$ the constant of Theorem~\ref{thm:A}(b).  For $M\ge m$ set
\[
 R_m(M)=\frac1{m!}\sum_{\bsigma\in\mathcal R_m}M^{-E(\bsigma)},\qquad R_0(M)=1,\quad R_1(M)=0 .
\]

\begin{lemma}\label{lem:Rm-upper}
$M^{-1}\log R_m(M)\le o(1)$ uniformly in $2\le m\le M$, and the part of
$R_m(M)$ coming from tuples with $D\ge Am/\log m$ is at most
$\exp\{-(k_--C)Am+o(m)\}$.
\end{lemma}

\begin{proof}
Every $\bsigma\in\mathcal R_m$ has $D\ge1$ (a finite action of $V$ is
trivial).  By Theorem~\ref{thm:A}(b) (with $f=0$),
\[
 R_m(M)\le e^{o(m)}\sum_{D\ge1}\bigl(m^CM^{-k_-}\bigr)^D.
\]
Here $m^CM^{-k_-}\le m^{-(k_--C)}\le 1/m\le1/2$ since $M\ge m\ge2$
and $k_->C+1$.  The sum is at most one.  The same comparison bounds
the restricted contribution by $e^{o(m)}\sum_{D\ge Am/\log m}m^{-(k_--C)D}$.
Its first term is at most $e^{-(k_--C)Am}$ and the geometric tail costs
a factor of at most two.  The remainder $o(m)$ is uniform in $M\ge m$
and hence is $o(M)$ uniformly in $m\le M$.
\end{proof}

Let $x$ be the fraction of sheets fixed by all $r$ tree-aligned permutations,
i.e.\ lying in one-sheet components.  A cover with $k=xM$ such sheets is a
choice of the $k$ sheets and a tuple in $\mathcal R_m$, $m=M-k$, on the rest,
and its pressure is
\begin{equation}\label{eq:pH-x}
 p_H=P(x)-\frac{E(\bsigma)}{\Lambda M},\qquad P(x)=\pV+x\Delta .
\end{equation}

\begin{proof}[Proof of Theorem~\ref{thm:B}(c)]
With $q_M=\Lambda\log M+y+o(1)$ the weight of a cover is
$M^{\Lambda Mp_H}e^{(y+o(1))Mp_H}$, and $M^{\Lambda MP(x)}=M^{\Lambda M\pV}M^k$.
Summing over the choices of the $k$ sheets and dividing by $(M!)^r$,
\begin{equation}\label{eq:window-sum}
 \E_0Z_H^{q_M}=M^{\Lambda M\pV}\Bigl(\frac{1}{M!}\Bigr)^{r-1}
 \sum_{k=0}^M\frac{M^k}{k!}\cdot\frac1{m!}\sum_{\bsigma\in\mathcal R_m}
 M^{-E(\bsigma)}e^{(y+o(1))Mp_H},
\end{equation}
with the empty tuple for $m=0$.  For $m\ge2$, a residual tuple with
$D=0$ would give a finite action of $V$ without a common fixed point.
Thus $D\ge1$ and \eqref{eq:E-D} gives $E\ge k_-D>0$.  For $m=0$ we have
$E=0$, and $m=1$ contributes nothing.  Hence $p_H\le P(x)$ by
\eqref{eq:pH-x}, so $e^{yMp_H}\le e^{yMP(x)}$ for $y\ge0$.  The remaining
factor $e^{o(1)Mp_H}$ is $e^{o(M)}$ uniformly since $p_H$ is bounded.
Write $\phi(x)=x(1-\log x)$ for $x>0$ and $\phi(0)=0$.
By Lemma~\ref{lem:Rm-upper} and Stirling's formula
($M^k/k!=e^{M\phi(x)+O(\log M)}$), the terms with
$k\le(1-\varepsilon)M$ contribute at most
$\exp\{M\max_{x\le1-\varepsilon}(\phi(x)+yP(x))+o(M)\}$, while the term $k=M$ is
$\exp\{M(1+yP(1))+o(M)\}$.  As $\phi$ and $P$ are increasing on $[0,1]$,
the ratio is at most $e^{-c_\varepsilon M+o(M)}$ for some $c_\varepsilon>0$.
\end{proof}

For a strictly positive shift we can resolve even a single exceptional
component.  The exponent is an infimum over finite covers.  Its leading
term at high temperature is the cost of the fewest possible violations.

\begin{corollary}[probability of a non-trivial cover]\label{cor:defect}
Under the assumptions of Theorem~\ref{thm:B}(c), let $y>0$ and set
\[
 E_{\rm exc}=\inf_{m\ge2}\ \min_{\bsigma\in\mathcal R_m} E(\bsigma),
 \qquad D_{\min}=\min_{m\ge2}\ \min_{\bsigma\in\mathcal R_m}D(\bsigma).
\]
Then $0<E_{\rm exc}<\infty$ and
\[
 \P_{q_M}(x<1)=M^{-E_{\rm exc}+o(1)},\qquad
 E_{\rm exc}=\frac{D_{\min}}{b_g(at)^{g-3}}(1+O(t))\quad(t\downarrow0).
\]
For sufficiently small fixed $t$, conditional on $x<1$, with probability
tending to one there is exactly one component with more than one sheet
and it has $D_{\min}$ violations.  None of this requires soficity.  At $y=0$ we assert only the
concentration of the fraction in Theorem~\ref{thm:B}(c).
\end{corollary}

\begin{proof}
Every tuple under consideration violates at least one relation, and
one transposition on two points with the other generators trivial gives a
finite upper bound on $D_{\min}$.  Since $D$ is integer-valued, this
minimum is attained.  Thus \eqref{eq:E-D} gives
$k_-D_{\min}\le E_{\rm exc}\le k_+D_{\min}$.  At fixed field,
Theorem~\ref{thm:B}(b) gives $\Delta=b_g(at)^g(1+O(t))$, so
\[
 k_\pm=\frac{(at)^3}{\Delta}(1\pm C_2t)
      =\frac{1+O(t)}{b_g(at)^{g-3}}.
\]
This proves the expansion without requiring that $E_{\rm exc}$ be attained.

Write $y_M=q_M-\Lambda\log M$.  Dividing
the term with $m$ exceptional sheets in \eqref{eq:window-sum} by the
all-trivial term gives
\[
 T_m=\frac{M!}{(M-m)!\,M^m}e^{-y_M m\Delta}
 \frac1{m!}\sum_{\bsigma\in\mathcal R_m}
 M^{-E(\bsigma)}e^{-y_M E(\bsigma)/\Lambda}.
\]
For each fixed tuple this gives $T_m\ge c_{\bsigma}M^{-E(\bsigma)}$
for large $M$, since the factorial ratio tends to one at fixed $m$.
Thus $\liminf_{M\to\infty}\log(\sum_{m=2}^M T_m)/\log M$ is at least
$-E(\bsigma)$ for every such tuple, hence at least $-E_{\rm exc}$.

For the upper bound, take $M$ large enough that $y_M\ge y/2>0$.
The factorial ratio is $\prod_{i=0}^{m-1}(1-i/M)\le1$ and
$E(\bsigma)\ge0$, so $e^{-y_M E(\bsigma)/\Lambda}\le1$.
It follows that $T_m\le e^{-ym\Delta/2}R_m(M)$ uniformly in $m$.
The proof of Lemma~\ref{lem:Rm-upper} gives $R_m(M)\le e^{o(m)}$
uniformly for $M\ge m$, so the tail $m>(\log M)^2$ is smaller than
every power of $M^{-1}$.  For $2\le m\le(\log M)^2$ fix $0<\epsilon<1$ and group tuples by their
actual violation count $d$.  On each group
$E(\bsigma)\ge(1-\epsilon)E_{\rm exc}+\epsilon k_-d$.
Theorem~\ref{thm:A}(b) bounds the size of the group by
$m!\,e^{o(m)}m^{Cd}$, uniformly in $d$.  Consequently
\[
 \frac1{m!}\sum_{\substack{\bsigma\in\mathcal R_m\\D(\bsigma)=d}}
 M^{-E(\bsigma)}
 \le e^{o(m)} M^{-(1-\epsilon)E_{\rm exc}}
          \bigl(m^C M^{-\epsilon k_-}\bigr)^d .
\]
After extracting $M^{-(1-\epsilon)E_{\rm exc}}$ the remaining sum is at most
\[
 \sum_{2\le m\le(\log M)^2}e^{-ym\Delta/2+o(m)}
 \sum_{d\ge1}\bigl(m^C M^{-\epsilon k_-}\bigr)^d=O(1).
\]
Indeed the inner ratio is at most $1/2$ eventually, uniformly in this
range, and the outer weights are summable because $y\Delta>0$.  The
logarithmic upper limit is at most $-(1-\epsilon)E_{\rm exc}$.
Let $\epsilon\downarrow0$ and use
$\P_{q_M}(x<1)=(\sum_{m=2}^M T_m)/(1+\sum_{m=2}^M T_m)$.

For $d=D(\bsigma)>D_{\min}$, integrality gives $d\ge D_{\min}+1$ and hence
\[
 E(\bsigma)\ge k_-d
 \ge (1-\epsilon)k_-(D_{\min}+1)+\epsilon k_-d .
\]
The same summation therefore bounds the probability of $D>D_{\min}$
by $M^{-k_-(D_{\min}+1)+o(1)}$.  Since $k_+/k_-\to1$ and $D_{\min}$
depends only on the presentation, for sufficiently small fixed $t$ we have
\[
 k_-(D_{\min}+1)>k_+D_{\min}\ge E_{\rm exc}.
\]
Dividing by $\P_{q_M}(x<1)$ shows that the conditional probability
of $D>D_{\min}$ tends to zero.  Each non-trivial orbit contributes at least $D_{\min}$
violations, so equality forces a single such orbit.
\end{proof}

\subsection{The selection interval (Theorem~\ref{thm:C})}

From now on we assume that $V$ is sofic (Input~\ref{input:CJM}).  Then
$\omega\in\cX_r^\infty$, $h^\pm(\omega)=s^\pm(V)=1$ (Corollary~\ref{cor:E-V}),
and $p_t(\omega)=\pV$.

\begin{proof}[Proof of Theorem~\ref{thm:C}]
\emph{(a) Connected covers.}  On $\cX_r^\infty$ we have $1\le h^-\le h^+\le
1+Cd$ (Lemma~\ref{lem:h-basic}(d), Corollary~\ref{cor:E-V}), and a law with
$d=0$ is $\omega$ (no relator fails and, by Corollary~\ref{cor:F-V}, no
non-trivial word returns).  For $\eta\ne\omega$ in $\cX_r^\infty$,
$\Psi_\lambda(\omega)-\Psi_\lambda(\eta)=\lambda(\pV-p_t(\eta))-(h^+(\eta)-1)$,
and $\pV-p_t(\eta)>0$ by Theorem~\ref{thm:B}(a).  So $\omega$ maximizes if and
only if $\lambda\ge\lin$, and uniquely if $\lambda>\lin$.  By
Theorem~\ref{thm:B}(a) the denominator in $\lin$ is
$(at)^3d(\eta)(1+O(t))$ uniformly, so
$\lin=(at)^{-3}\chi(1+O(t))$ with $\chi$ of Proposition~\ref{prop:chi}, which
is positive and finite.  At $\lambda=\lin$ we do not decide whether other
maximizers exist.

\emph{(b) All covers.}  Split a law into its parts on one-point orbits, on
other finite orbits and on infinite orbits (Lemma~\ref{lem:h-basic}(c)); by
affinity of $p_t$, $\Psi_\lambda$ is at most the weighted average of its
values on the parts.  On the finite orbits without one-point orbits,
$h^+=1-c<1$ (Lemma~\ref{lem:h-basic}(b)) and $p_t\le\pV$
(Theorem~\ref{thm:B}(a)), so such parts lose strictly to $\omega$.  The
one-point part is $\iota$ with $h^\pm(\iota)=0$, and
$\Psi_\lambda(\iota)-\Psi_\lambda(\omega)=\lambda\Delta-1$.  Hence $\omega$
maximizes if and only if $\lin\le\lambda\le\lout$, and $\lout>\lin$ for
small $t$ since $g\ge4$.  In the interior any maximizer has no mass on
finite orbits and its infinite part is $\omega$.  At $\lambda=\lout$ the
maximizers are exactly the laws $(1-x)\omega+x\iota$: they are approximable
(disjoint unions), $h^-\ge1-c=1-x$ by Lemma~\ref{lem:h-basic}(b), and
$\Psi_{\lout}$ is constant on the segment.  For $\lambda>\lout$, $\iota$ is the
unique maximizer.

\emph{(c)} follows from Lemma~\ref{lem:pressure}, since the maximizer is
unique and has $h^-=h^+$; the perturbation $q_M-\lambda\log M=o(\log M)$
changes $\log\E Z_H^{q_M}$ by $o(M\log M)$ because $\log Z_H=O(M)$.

\emph{(d)} was shown in (a) for $\lin$ and follows from
Theorem~\ref{thm:B}(b) for $\lout$.
\end{proof}

At $\lambda=\lout$ the two pure laws already realize the same
lower and upper exponents.  Thus the full leading limit exists there,
as it also does for $\lambda>\lout$ by uniqueness of $\iota$.
At $\lambda=\lin$ the law $\omega$ likewise gives the matching lower
bound, even if other maximizers exist.

The upper comparisons use only the number $\lambda\pV+1-r$.
Soficity makes $\omega$ admissible and supplies its matching lower
bound.  The positivity of $\chi$ itself follows from the free law.
Indeed, even without soficity, the all-cover limit at $\Lambda$ is
$\Lambda\pG-r$, by \eqref{eq:window-sum} at $y=0$ and the all-trivial
term.  Above $\Lambda$ the all-trivial term still attains the leading
limit: $p_H\le\pG$ by \eqref{eq:pH-x}, so raising the tilt from
$\Lambda\log M$ gives the matching upper bound.

\begin{corollary}[a simple group selected; conditional on Input~\ref{input:CJM}]\label{cor:V-selected}
For the base $G$ and every fixed field, at every sufficiently small fixed
$t>0$, the regular action of the infinite simple group $V$, which has upper
and lower sofic dimension one and is neither $\Z$ nor $\Dinf$, is the unique
maximizer on an interval of positive length, for all covers and for
connected covers.
\end{corollary}

This answers negatively, under Input~\ref{input:CJM}, the question whether a
selected infinite normal quotient of upper sofic dimension one must be $\Z$
or $\Dinf$ (compare Corollary~\ref{cor:quotients}(d) and
Corollary~\ref{cor:elementary-amenable}, which give that conclusion under
extra hypotheses).

\subsection{The second-order term at \texorpdfstring{$\lout$ (Theorem~\ref{thm:D})}{the upper threshold (Theorem D)}}

We specialize Part~I, Conjecture~8.1~\cite{watanabe2026partI}, to
$\lout$.  Theorem~\ref{thm:C} gives the required two lines in a
neighbourhood of this point.

\begin{conjecture}[second-order term at a crossing]\label{conj:III}
In the setting of Theorem~\ref{thm:C}, with
$\Phi(\lambda)=\lim_M(M\log M)^{-1}\log\E_0Z_H^{\lambda\log M}$ (all covers),
there is a finite upper semicontinuous function $S_c$ on $[\pV,\pG]$ such
that for every continuous $f:\R\to\R$
\[
 \lim_{M\to\infty}\frac1M\log\E_0\exp\bigl(M\log M\,(\lout p_H-\Phi(\lout))+Mf(p_H)\bigr)
 =\max_{\pV\le p\le\pG}\bigl\{S_c(p)+f(p)\bigr\}.
\]
\end{conjecture}

Recall $\Phi(\lout)=\lout\pV+1-r$.  Define, for $m\ge2$,
\[
 \beta_m=\frac1m\log R_m(m),\qquad \delta_m=\min_{\bsigma\in\mathcal R_m}\frac{D(\bsigma)}m,\qquad z_m=\delta_m\log m .
\]

\begin{lemma}\label{lem:beta-bounds}
$-(k_++1)z_m\le\beta_m\le-(k_--C)z_m+o(1)$.  If $\beta_m$ is bounded below
along a set of $m$ and $M/m$ stays bounded, then
$m^{-1}\log R_m(M)=\beta_m+o(1)$ along that set.
\end{lemma}

\begin{proof}
Lower bound: the conjugates of a minimizer $\bsigma$ are at least
$m!/m^{D}$ in number, because its centralizer is determined by one image per
orbit and every orbit carries a violation; each has
$m^{-E}\ge m^{-k_+D}$.  The upper bound is Lemma~\ref{lem:Rm-upper} summed
from $D\ge\delta_mm$.  For the second claim, discard the tuples with $D\ge
Am/\log m$ (Lemma~\ref{lem:Rm-upper}, $A$ large); on the others
$E\le k_+Am/\log m$, so replacing $M$ by $m$ changes $M^{-E}$ by a factor
$e^{O(m/\log m)}$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:D}]
Write the left side of Conjecture~\ref{conj:III} before the limit as
$F_M(f)$.  As in \eqref{eq:window-sum},
\[
 e^{MF_M(f)}=\Bigl(\frac{M^M}{M!}\Bigr)^{r-1}\sum_{k=0}^M\frac{M^k}{k!}\cdot
 \frac1{m!}\sum_{\bsigma\in\mathcal R_m}M^{-E(\bsigma)}e^{Mf(P(x)-E(\bsigma)/(\Lambda M))}.
\]
Tuples with $D\ge\epsilon M$ contribute $e^{-\Omega_\epsilon(M\log M)}$ by
Theorem~\ref{thm:A}(b) and \eqref{eq:E-D}; on the others $f$ may be evaluated
at $P(x)$ up to an error that vanishes as $\epsilon\downarrow0$, by uniform
continuity on a compact interval containing all pressures.  With Stirling's
formula,
\begin{equation}\label{eq:FM}
 F_M(f)=r-1+\max_{0\le k\le M,\ m\ne1}\Bigl\{\phi(x)+f(P(x))+\frac{\log R_m(M)}M\Bigr\}+o(1).
\end{equation}
\emph{Sufficiency.}  Suppose $\beta_m\to\beta>-\infty$.  If $m/M\to z>0$, the
last term tends to $z\beta$ by Lemma~\ref{lem:beta-bounds}; for $m=o(M)$ it is
at most $o(1)$, with equality for $m=0$.  So $F_M(f)\to
r-1+\max_x\{\phi(x)+(1-x)\beta+f(P(x))\}$, which is the conjecture with the
stated $S_c$; since $\phi'(x)=-\log x$, for $f(p)=yp$ the maximum is at
$x=\min(1,e^{y\Delta-\beta})$, and the same comparison of restricted sums
gives the concentration of $x$.

\emph{Necessity.}  Assume the conjecture and let $B=S_c(\pV)-(r-1)$.  Taking
$f(p)=-L(p-\pV)$, the term $k=0$ of \eqref{eq:FM} gives
$\limsup\beta_M\le\max_p\{S_c(p)-L(p-\pV)\}-(r-1)$, which tends to $B$ as
$L\to\infty$ by upper semicontinuity.  Conversely the maximum in
\eqref{eq:FM} is at least $B-o(1)$; for large fixed $L$ it is attained with
$x<\epsilon$, and since $R_m(M)\le R_m(m)$ there is, for every large $M$, some
$m\ge(1-\epsilon)M$ with
$(m/M)\beta_m\ge B-\phi(\epsilon)-o(1)$.
In fact $\phi(x)\le1$ and $-Lx\Delta\le-L\epsilon\Delta$ for
$x\ge\epsilon$, so choosing $1-L\epsilon\Delta<B-1$ suffices.
Taking a diagonal sequence of decreasing tolerances gives such an
$m=M-o(M)$ with $\beta_m\ge B-o(1)$ for every large $M$.  Apply this
at $M-2$ instead of $M$, so that $s=M-m\ge2$.  Apply it also at
$\lfloor\sqrt M\rfloor$ to obtain $n\sim\sqrt M$ with $\beta_n$ bounded below,
hence $\delta_n=O(1/\log M)$ by Lemma~\ref{lem:beta-bounds}.  Fill the $s$
points with copies of an $n$-point minimizer and a remainder of at most $n+1$
points; if the remainder is $1$, merge it with one copy, and on a remainder
of at least two points let one letter act as a full cycle.  There is no
common fixed point, the total violation is $O(s/\log M+\sqrt M)$, and the
conjugates of this filling contribute $e^{-o(M)}$ after division by $s!$.
Placing the main tuple on the first $m$ points loses a factor
$\binom Mm^{-1}=e^{-o(M)}$, so by Lemma~\ref{lem:beta-bounds}
$R_M(M)\ge e^{MB-o(M)}$, i.e.\ $\beta_M\to B$.  The maxima over all
continuous $f$ determine the upper semicontinuous $S_c$ (localize with
$-L\abs{p-p_0}$), so $S_c$ has the stated form.

\emph{Sofic profile.}  For a finite $E\subset V$ containing $1$ and $R>1$, let
$\sigma_E(R)$ be the least degree of a map $E\to\Sym_n$ sending $1$ to the
identity, with product defects at most $1/R$ for $x,y,xy\in E$ and distinct elements of
$E$ at normalized Hamming distance at least $1-1/R$
(Cornulier~\cite[Definition~3.4]{cornulier2013sofic}).  Let
$N(R)=\min\{n\ge2:\delta_n\le1/R\}$.  Then $\sigma_E(R)\le N(C_ER)$: map each
element to its fixed word, so products have defects $O(D)$ by
Lemma~\ref{lem:hamming}, and distinct elements are separated by
Theorem~\ref{thm:A}(a) with $f=0$.  Conversely, for the finite set $E_0$ of
generators, their inverses, $1$ and all prefixes of relators,
$N(R)\le\sigma_{E_0}(C'R)$ for large $R$: the relator defects add up to
$O(1/R)$ by telescoping along prefixes (using the product of a
generator and its inverse), and common fixed points are at most a $1/R$ fraction, which we
remove.  By Lemma~\ref{lem:beta-bounds}, $\liminf\beta_m>-\infty$ iff
$z_m=O(1)$, and $\beta_m\to0$ iff $z_m\to0$.  If $z_m\le A$ eventually, take
$m=\lceil e^{AR}\rceil$ to get $\log N(R)\le AR+o(1)$; if $\log N(R)\le AR$
eventually, for $0<\eta<1$ and $R=(1-\eta)\log m/A$ copies of an $N(R)$-point
tuple (with a filled remainder as above) give $z_m\le A/(1-\eta)+O(m^{-\eta}\log m)$.
\end{proof}

\begin{remark}[what the construction of~\cite{chaudkhariJuschenkoMuliarchyk2026sofic} gives]\label{rem:profile-CJM}
In~\cite[\S4.1 and Theorem~6.1]{chaudkhariJuschenkoMuliarchyk2026sofic} the
approximating sets $\Omega_n$ consist of pairs of self-maps of $[n]$, so
$\abs{\Omega_n}=n^{2n}$, and for a ball of fixed radius an error $1/R$ is
reached with $n=O(R)$.  Use a ball containing $E$ and $E^{-1}E$
and reduce the error by a constant factor to separate pairs of
distinct elements using their differences.  Hence their construction gives
$\log\sigma_E(R)=O_E(R\log R)$ for fixed $E$.  This upper bound reaches
neither condition of Theorem~\ref{thm:D}, and it is not a lower bound.
\end{remark}

\begin{corollary}\label{cor:many-temperatures}
Assume Input~\ref{input:CJM}.  If Conjecture~\ref{conj:III} holds at the end
points $\lout(t_j)$ for a sequence $t_j\downarrow0$ (same base and field),
then $z_m=\delta_m\log m$ converges to a finite limit $z$, and $\log N(R)/R\to z$.
\end{corollary}

\begin{proof}
The sequence $z_m$ does not depend on $t$.  At each $t_j$, $\beta_m$
converges, so Lemma~\ref{lem:beta-bounds} gives
$(k_--C)\limsup z_m\le-\lim\beta_m\le(k_++1)\liminf z_m$, and
$(k_++1)/(k_--C)\to1$ as $j\to\infty$.  The statement on $N(R)$ follows from
the last part of the proof above and $\delta_n>0$ for each $n$.
\end{proof}

Consequently, if $z_m$ has no finite limit, Conjecture~\ref{conj:III}
fails at all sufficiently small $t$ in this family.  Unbounded $z_m$
already rules it out at each fixed $t$ covered by Theorem~\ref{thm:D}.
For a finite positive limit of $z_m$, the two constants in
Lemma~\ref{lem:beta-bounds} need not coincide at fixed $t$.

%% file: sections/simple.tex
\section{Distinguishing simple groups by their actions}\label{sec:simple}

Simple groups have no proper quotients, so Corollary~\ref{cor:quotients}(a)
says nothing about them.  The fibre-product inequality applies, however, to
\emph{any} competing action, not only to quotients.  In this section the
temperature is arbitrary.  The hypothesis \emph{(Sel)} is that the normal law
$\delta_N$ of an infinite sofic quotient $\Gamma=\Fr_r/N$ maximizes
$\Psi_\lambda$ at one finite $\lambda>0$, over $\cX_r$ (all covers) or over
$\cX_r^\infty$ (connected covers).  Statements that do not use (Sel) say so.
We write $J_*=\max_eJ_e$.

\subsection{Four counting tools}\label{subsec:tools}

For a finite set $S$ we write $\cX_S$ for the closure of the empirical local
laws of finite $S$-tuples of permutations (so $\cX_r=\cX_S$ for the $r$
tree-aligned letters), and use $h^\pm$ on $\cX_S$ as in
Definition~\ref{def:h}.  We fix a metric on the compact metrizable space
$\cX_S$; ``the local laws of $T_k$ converge to $\nu$'' for sets
$T_k\subseteq\Sym_{M_k}^S$ means that the largest distance from $\nu$ of a
local law of a tuple in $T_k$ tends to zero.

\begin{lemma}[approximating families and compactness]\label{lem:families}
Let $\nu\in\cX_S$.
\begin{enumerate}[label=(\alph*)]
\item There are $M_k\to\infty$ and $T_k\subseteq\Sym_{M_k}^S$ whose local laws
 converge to $\nu$ with $\abs{T_k}\ge e^{(h^+(\nu)-o(1))s_{M_k}}$.  For every
 large $M$ there is $T_M\subseteq\Sym_M^S$ whose local laws converge to $\nu$
 with $\abs{T_M}\ge e^{(h^-(\nu)-o(1))s_M}$.
\item Let $F\subseteq\cX_S$ be closed and $c\in\R$.  Suppose there are
 $M_k\to\infty$ and $T_k\subseteq\Sym_{M_k}^S$ with
 $\abs{T_k}\ge e^{(c-o(1))s_{M_k}}$ such that every limit point of local laws
 of tuples $\sigma_k\in T_k$ (along any subsequence) lies in $F$.  Then some
 $\eta\in F$ has $h^+(\eta)\ge c$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) For each $k$ the ball of radius $1/k$ about $\nu$ is a neighbourhood, so
by the definition of $h^+$ there are infinitely many $M$ with at least
$e^{(h^+(\nu)-1/k)s_M}$ tuples in it; choose such $M_k>M_{k-1}$.  For $h^-$
there are $M_k'$, which we may take increasing, such that for $M\ge M_k'$ the
ball of radius $1/k$ contains at least $e^{(h^-(\nu)-1/k)s_M}$ tuples; use
this ball for $M_k'\le M<M_{k+1}'$.
(b) Let $W\supseteq F$ be open.  For large $k$ every tuple of $T_k$ has its
local law in $W$, since otherwise a subsequence of tuples outside $W$ has a
limit point in the closed set $\cX_S\setminus W$.  Hence
$\limsup_M s_M^{-1}\log\#\{\sigma:\text{local law in }W\}\ge c$ for every
open $W\supseteq F$.  If every $\eta\in F$ had $h^+(\eta)<c$, each $\eta$
would have an open neighbourhood $U_\eta$ with
$\limsup_Ms_M^{-1}\log\#\{\sigma:\text{local law in }U_\eta\}<c_\eta<c$; a
finite subcover $W$ of the compact set $F$ would give
$\limsup\le\max c_\eta<c$, a contradiction.
\end{proof}

Let $\Gamma$ be a finitely generated group and $\pi:\Fr_S\to\Gamma$,
$\pi':\Fr_{S'}\to\Gamma$ two surjections from free groups of finite rank.  A
law $\zeta$ on $\Sub(\Gamma)$ defines laws $\zeta_S,\zeta_{S'}$ of the
preimages in $\Fr_S$, $\Fr_{S'}$.  Choose a homomorphism
$u:\Fr_{S'}\to\Fr_S$ with $\pi\circ u=\pi'$; for an $S$-tuple $\sigma$ put
$u(\sigma)=(u(s')(\sigma))_{s'\in S'}$.

\begin{lemma}[change of generators]\label{lem:relabel}
$\zeta_S\in\cX_S$ if and only if $\zeta_{S'}\in\cX_{S'}$, and then
$h^\pm(\zeta_S)=h^\pm(\zeta_{S'})$.  More precisely, for every open
$U'\ni\zeta_{S'}$ and $\theta>0$ there are an open $U\ni\zeta_S$ and $M_0$
such that for $M\ge M_0$ the map $\sigma\mapsto u(\sigma)$ sends $S$-tuples
with local law in $U$ to $S'$-tuples with local law in $U'$ and is at most
$e^{\theta s_M}$-to-one on them.
\end{lemma}

\begin{proof}
A point is fixed by all $u(w')(\sigma)$, $w'\in W'$, exactly when it is fixed
by all $w'(u(\sigma))$; so the local law of $u(\sigma)$ is the image of that
of $\sigma$ under the continuous map $K\mapsto u^{-1}(K)$, which sends
$\zeta_S$ to $\zeta_{S'}$.  This gives $U$ with the first property.  Choose
$v:\Fr_S\to\Fr_{S'}$ with $\pi'\circ v=\pi$ and put $n_s=s^{-1}u(v(s))$; then
$n_s\in\ker\pi$, so $R_{\zeta_S}(n_s)=1$, and after shrinking $U$ each
$n_s(\sigma)$ moves at most $\theta'M$ points.  Since $u(v(s))(\sigma)$ is the
word $v(s)$ evaluated at $u(\sigma)$, the permutation $\sigma_s$ is determined
by $u(\sigma)$ outside the points moved by $n_s(\sigma)$.  So $\sigma$ is
determined by $u(\sigma)$, a set of at most $\abs S\theta'M$ points and the
values of the $\sigma_s$ there: at most $2^MM^{\abs S^2\theta'M}\le
e^{\theta s_M}$ choices for small $\theta'$ and large $M$.  Approximating
tuples are mapped to approximating tuples, and the count gives
$h^\pm(\zeta_S)\le h^\pm(\zeta_{S'})+\theta$; exchange the roles.
\end{proof}

In particular $s^\pm(\Gamma)$ does not depend on the generating set, and for
laws concentrated on subgroups containing $N$ we may count tuples in any
finite generating set of $\Gamma$.

\begin{lemma}[intertwiners of a finite group]\label{lem:intertwine}
Let $A$ be a finite group of order $a$ with a finite generating set $S_A$
and fixed words $w_g$ ($g\in A$, $w_1$ empty).  For an $S_A$-tuple $\alpha$ on
a finite set $X$, call $x$ \emph{regular} if $g\mapsto w_g(\alpha)x$ is
injective on $A$ and $\alpha(s)w_g(\alpha)x=w_{sg}(\alpha)x$ for all
$s\in S_A$, $g\in A$.
\begin{enumerate}[label=(\alph*)]
\item The regular points are a disjoint union of sets $O_x=\{w_g(\alpha)x\}$
 of size $a$, each invariant under all $\alpha(s)$, on which
 $w_g(\alpha)x\mapsto g$ identifies $\alpha$ with the left regular action.
\item The fraction of non-regular points is at most
 $\sum_{b\ne1}t_{\{w_b\}}(\alpha)+\sum_{g,h}\bigl(1-t_{\{w_{gh}^{-1}w_gw_h\}}(\alpha)\bigr)
 +\sum_{s,g}\bigl(1-t_{\{w_{sg}^{-1}sw_g\}}(\alpha)\bigr)$.
\item Let $\alpha,\beta$ be $S_A$-tuples on sets $X,Y$ of size $M$ with at most
 $\epsilon M$ non-regular points each, and let $I_\delta(\alpha,\beta)$ be the
 set of bijections $\phi:X\to Y$ with $\phi\alpha(s)x=\beta(s)\phi x$ for all
 $s$ and all $x$ outside a set of at most $\delta M$ points.  Then
 \[
  \abs{I_{\epsilon+a/M}(\alpha,\beta)}\ge\bigl\lfloor(1-\epsilon)M/a\bigr\rfloor!,
  \qquad
  \abs{I_\delta(\alpha,\beta)}\le2^MM^{(\epsilon+a\delta)M+M/a}.
 \]
 In particular when $\epsilon=o(1)$, the set
 $I_{\epsilon+a/M}$ has size $\exp\{(1/a+o(1))s_M\}$.
 For arbitrary $\delta=o(1)$ only the upper bound is asserted.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) If $x$ is regular and $y=w_h(\alpha)x$, then
$\alpha(s)^{\pm1}w_k(\alpha)x=w_{s^{\pm1}k}(\alpha)x$ for all $k$ (for the
inverse, apply regularity at $w_{s^{-1}k}(\alpha)x$), and by induction on the
length of $w_g$ we get $w_g(\alpha)y=w_{gh}(\alpha)x$.  Hence $O_x$ is
invariant, $y$ is regular with $O_y=O_x$, and the identification is
equivariant.  Two such sets that meet coincide.
(b) If the product relations hold at $x$ and $w_g(\alpha)x=w_h(\alpha)x$ with
$g\ne h$, apply $w_{h^{-1}}$: the product relations give
$w_{h^{-1}g}(\alpha)x=x$, so some $w_b$, $b\ne1$, fixes $x$.
(c) Lower bound: fix $k=\lfloor(1-\epsilon)M/a\rfloor$ of the sets $O_x$ in
$X$ with base points $x_i$, and $k$ of those in $Y$ with base points $y_i$.
For $\pi\in\Sym_k$ and $g_1,\dots,g_k\in A$ map $w_g(\alpha)x_i$ to
$w_{gg_i}(\beta)y_{\pi(i)}$ and complete by a fixed bijection of the
complements; these bijections are pairwise distinct and the relation can fail
only outside the chosen sets, at most $\epsilon M+a$ points.  Upper bound: for
$\phi\in I_\delta$ with exceptional set $E$, call $O_x$ \emph{clean} if it
does not meet $E$.  On a clean $O_x$, $\phi(w_g(\alpha)x)=w_g(\beta)\phi(x)$
by induction on $w_g$, so $\phi$ is determined there by $\phi(x)$.  At most
$(\epsilon+a\delta)M$ points lie outside clean sets, so $\phi$ is determined
by that set ($\le2^M$ choices), its values on it, and one value on each clean
set ($\le M^{M/a}$ choices).  Finally $s_M=M\log M-M+O(\log M)$.
\end{proof}

\begin{lemma}[merging orbits]\label{lem:merge}
For every $\eta\in\cX_r$ there is $\eta'\in\cX_r^\infty$ with
$h^+(\eta')\ge h^+(\eta)$ and $p(\eta')\ge p(\eta)-2J_*\,c(\eta)$.
\end{lemma}

\begin{proof}
Whether the orbit of $x$ has exactly $\ell$ points is decided by the ball of
radius $\ell$ about $x$, so $c(\nu)=\E_\nu[1/\abs{\text{orbit}}]$ is a uniform
limit of continuous functions and is continuous on $\cX_r$, and a tuple whose
local law is near $\eta$ has at most $(c(\eta)+\theta)M$ orbits.  Take $T_k$
as in Lemma~\ref{lem:families}(a); passing to a subset of relative size at
least $1/(M+1)$ we may assume all tuples in $T_k$ have the same number $k_*$
of orbits, $O_1,\dots,O_{k_*}$, ordered by their least points $x_j$.  For a
cyclic permutation $\pi$ of $[k_*]$ let $\sigma^\pi$ agree with $\sigma$
except $\sigma^\pi_1(x_j)=\sigma_1(x_{\pi(j)})$.  Deleting the arrow
$x_j\to\sigma_1x_j$ does not disconnect $O_j$ (it lies on a cycle of
$\sigma_1$), and the new arrows join $O_j$ to $O_{\pi(j)}$, so $\sigma^\pi$
is transitive.  An output determines $\sigma$ up to the choice of the $k_*$
changed points and of the permutation of their images, at most
$\binom M{k_*}k_*!$ possibilities, while each $\sigma$ gives $(k_*-1)!$
outputs; so there are at least $\abs{T_k}2^{-M}M^{-2}$ outputs.  Exactly
$k_*$ lifts of one edge of $G$ are removed and $k_*$ added, so
$\log Z$ changes by at most $2J_*k_*$ and the pressure per sheet by at most
$2J_*(c(\eta)+\theta)$.  Limit points of local laws of transitive tuples lie
in $\cX_r^\infty$, so Lemma~\ref{lem:families}(b), applied to the closed set
$\{\nu\in\cX_r^\infty:p(\nu)\ge p(\eta)-2J_*(c(\eta)+2\theta)\}$, gives a
law there with $h^+\ge h^+(\eta)$.  Let $\theta\to0$ and take a limit point;
$h^+$ is upper semicontinuous and $p$ continuous.
\end{proof}

\subsection{Graphs of groups and their finite models}\label{subsec:gog}

Let $Y$ be a finite connected graph (loops and multiple edges allowed) with
vertex set $\mathcal V$ and edge set $\mathcal E$, each edge with a fixed
orientation from $o(e)$ to $t(e)$.  A graph of groups $\mathcal G$ on $Y$
assigns to each $v$ a finitely generated group $H_v$ with a finite
generating set $S_v$, and to each $e$ a finite group $A_e$ with injective
homomorphisms $\alpha_e:A_e\to H_{o(e)}$, $\omega_e:A_e\to H_{t(e)}$; elements
of $H_v$ are written as fixed words in $S_v$.  Fix a maximal tree $\mathcal T$
of $Y$ and a base vertex $v_0$.  The fundamental group $\pi_1(\mathcal G)$ is
generated by $S=\bigsqcup_vS_v\sqcup\{t_e:e\notin\mathcal T\}$ subject to the
relations of each $H_v$ and
\[
 t_e^{-1}\alpha_e(a)t_e=\omega_e(a)\qquad(a\in A_e),\qquad t_e:=1\ \ (e\in\mathcal T),
\]
and each $H_v$ embeds in it; every element $g\ne1$ is represented by a
reduced path word $h_0e_1^{\epsilon_1}h_1\cdots e_n^{\epsilon_n}h_n$ (a closed
path in $Y$ at $v_0$ with vertex elements, no subword
$e^{\epsilon}he^{-\epsilon}$ with $h$ in the image of $A_e$ on that side), and
reduced path words with $n\ge1$ are non-trivial
(Serre~\cite[Ch.~I, \S\S5.1--5.2]{serre1980trees}).  We say $\Gamma$
\emph{is the fundamental group of $\mathcal G$} if an isomorphism
$\pi_1(\mathcal G)\cong\Gamma=\Fr_r/N$ is fixed; one vertex and no edges is
allowed.  By Lemma~\ref{lem:relabel} we may then count $S$-tuples instead of
$\Fr_r$-tuples for laws on $\Sub(\Gamma)$.

A \emph{model of size $M$} consists of an $S_v$-tuple $\tau_v$ on a set
$X_v=[M]$ for each $v$ and a bijection $\phi_e:X_{o(e)}\to X_{t(e)}$ for each
$e$.  Let $\gamma_v:X_{v_0}\to X_v$ be the composite of the $\phi_e^{\pm1}$
along the tree path from $v_0$ to $v$.  The \emph{aligned tuple}
$\sigma=\Pi(\tau,\phi)$ is
\[
 \sigma_s=\gamma_v^{-1}\tau_v(s)\gamma_v\ \ (s\in S_v),\qquad
 \sigma_{t_e}=\gamma_{o(e)}^{-1}\phi_e^{-1}\gamma_{t(e)}\ \ (e\notin\mathcal T);
\]
the same formula gives the identity for $e\in\mathcal T$.

\begin{lemma}[alignment]\label{lem:align}
\begin{enumerate}[label=(\alph*)]
\item $\Pi$ maps the models of size $M$ onto $\Sym_M^S$, and every fibre has
 exactly $(M!)^{\abs{\mathcal V}-1}$ elements.
\item The restriction of $\sigma$ to $S_v$ has the local law of $\tau_v$.  The
 number of points moved by the relator $t_e^{-1}\alpha_e(a)t_e\omega_e(a)^{-1}$
 of $\sigma$ equals $\#\{x:\phi_e\alpha_e(a)x\ne\omega_e(a)\phi_ex\}$, and a
 relator of $H_v$ moves as many points of $\sigma$ as of $\tau_v$.
\item $\Pi$ commutes with products: the product model on $X_v\times X_v'$,
 with $\tau_v\times\tau_v'$ and $\phi_e\times\phi_e'$, aligns to
 $\sigma\times\sigma'$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) Given $\sigma$ and arbitrary bijections $\gamma_v$ ($v\ne v_0$,
$\gamma_{v_0}=\mathrm{id}$), put $\tau_v=\gamma_v\sigma|_{S_v}\gamma_v^{-1}$,
$\phi_e=\gamma_{t(e)}\gamma_{o(e)}^{-1}$ on tree edges and
$\phi_e=\gamma_{t(e)}\sigma_{t_e}^{-1}\gamma_{o(e)}^{-1}$ otherwise; the
composites along the tree telescope to $\gamma_v$, so this inverts $\Pi$ on
the fibre.  (b) Conjugation by $\gamma_v$ preserves local laws, and
$\sigma_{t_e}^{-1}\sigma_{\alpha_e(a)}\sigma_{t_e}=\gamma_{t(e)}^{-1}\phi_e\alpha_e(a)\phi_e^{-1}\gamma_{t(e)}$
while $\sigma_{\omega_e(a)}=\gamma_{t(e)}^{-1}\omega_e(a)\gamma_{t(e)}$.  (c) is
immediate from the formulas.
\end{proof}

We use two elementary facts about relators.  If a word $n$ is a product of
conjugates of words $b_1,\dots,b_m$ then the number of points moved by
$n(\sigma)$ is at most the sum of those moved by the $b_i(\sigma)$, because
$\Fix(gbg^{-1})=g\Fix(b)$ and $\Fix(xy)\supseteq\Fix x\cap\Fix y$.  And for a
law on $\Sub(\Fr_S)$, being concentrated on subgroups containing the kernel of
$\Fr_S\to\Gamma$ is a closed condition.

\subsection{Replacing the action of one vertex group}

\begin{proposition}[replacement]\label{prop:replacement}
Let $\Gamma=\Fr_r/N$ be an infinite sofic group which is the fundamental
group of a graph of groups as above, $H=H_{v_1}$ a vertex group and
$\xi\in\cX_{S_H}$ a law satisfying the relations of $H$ under which every
incident edge group acts freely, i.e.\ $R_\xi(b)=0$ for every non-trivial
element $b$ of the image in $H$ of an edge group at $v_1$.  There
is $\eta\in\cX_r$ concentrated on subgroups $K\supseteq N$, such that the law
of $(K/N)\cap H$ is $\xi$, with
\[
 h^+(\eta)\ \ge\ s^+(\Gamma)-s^+(H)+h^-(\xi);
\]
if $\xi$ has infinite orbits, so has $\eta$.  (Sel) is not used, and neither
is the approximation of the other vertex groups beyond that of $\Gamma$.
\end{proposition}

\begin{proof}
Let $\mathcal E_1$ be the set of edges with an end at $v_1$ (loops counted
once), $q=\abs{\mathcal E_1}$, and $\delta_\Gamma\in\cX_S$ the regular law.
Take $T_k\subseteq\Sym_{M_k}^S$ for $\delta_\Gamma$ and $T'_M\subseteq\Sym_M^{S_H}$
for $\xi$ as in Lemma~\ref{lem:families}(a); write $M=M_k$.  Let
$\mathcal A_k=\Pi^{-1}(T_k)$, so $\abs{\mathcal A_k}=(M!)^{\abs{\mathcal V}-1}\abs{T_k}$,
and let $\rho(\omega)$ be the model $\omega$ with $\tau_{v_1}$ and the
$\phi_e$, $e\in\mathcal E_1$, forgotten.

\emph{The forgotten data.}  Under $\delta_\Gamma$ every non-trivial element
fixes almost no point and every relator fixes almost every point.  So for
$\omega\in\mathcal A_k$: the local law of $\tau_{v_1}$ tends to the regular
law of $H$, whose upper exponent is $s^+(H)$ (Lemma~\ref{lem:relabel}); the
actions of each $A_e$ at both ends have $o(M)$ non-regular points
(Lemma~\ref{lem:intertwine}(b)); and each $\phi_e$ intertwines them outside
$o(M)$ points (Lemma~\ref{lem:align}(b)).  By the definition of $h^+$ and
Lemma~\ref{lem:intertwine}(c), each fibre of $\rho$ on $\mathcal A_k$ has at
most $\exp\{(s^+(H)+\sum_{e\in\mathcal E_1}1/\abs{A_e}+o(1))s_M\}$ elements,
hence
\[
 \abs{\rho(\mathcal A_k)}\ge(M!)^{\abs{\mathcal V}-1}\abs{T_k}\,
 \exp\Bigl\{-\Bigl(s^+(H)+\sum_{e\in\mathcal E_1}\frac1{\abs{A_e}}+o(1)\Bigr)s_M\Bigr\}.
\]

\emph{Insertion.}  For $\rho\in\rho(\mathcal A_k)$, $\tau\in T'_M$, and for
each $e\in\mathcal E_1$ a bijection in $I_{\epsilon_M+a_e/M}$ between the two
actions of $A_e$ at its ends (one of which is now $\tau$; for a loop both are),
form the model $\omega'=(\rho,\tau,\phi')$.  Here $\epsilon_M\to0$ bounds the
non-regular fractions: at the end $v_1$ because $\xi$ is free on $A_e$ and the
relations of $H$ hold under $\xi$ (Lemma~\ref{lem:intertwine}(b)), at the other
end as before.  Distinct choices give distinct models, so by
Lemma~\ref{lem:intertwine}(c) and Lemma~\ref{lem:align}(a) the aligned tuples
$\Pi(\omega')$ form a set $T_k''$ with
\[
 \abs{T_k''}\ge\abs{T_k}\,e^{(h^-(\xi)-s^+(H)-o(1))s_M}\ge
 e^{(s^+(\Gamma)-s^+(H)+h^-(\xi)-o(1))s_M}.
\]

\emph{Limits.}  Every relator of $\Gamma$ is a product of conjugates of
finitely many defining relators; in $\Pi(\omega')$ the relators of $H_v$,
$v\ne v_1$, and of edges outside $\mathcal E_1$ move $o(M)$ points (they are
those of $\omega$), the relators of $H$ move $o(M)$ points since $\tau\in T'_M$,
and those of $e\in\mathcal E_1$ move at most $(\epsilon_M+a_e/M)M$ points.
The restriction to $S_H$ has the local law of $\tau$.  Hence every limit point
of local laws of tuples in $T_k''$ lies in the closed set $F$ of laws
concentrated on subgroups containing the kernel of $\Fr_S\to\Gamma$ whose
restriction to $H$ is $\xi$.  Lemma~\ref{lem:families}(b) gives $\eta\in F$ with
$h^+(\eta)\ge s^+(\Gamma)-s^+(H)+h^-(\xi)$; transport it to $\cX_r$ by
Lemma~\ref{lem:relabel}.  Finally $[\Gamma:K/N]\ge[H:(K/N)\cap H]$.
\end{proof}

\begin{theorem}[vertex groups of dimension one]\label{thm:vertex-dim-one}
Assume (Sel), and let $H$ be an infinite vertex group with $s^+(H)=1$.
\begin{enumerate}[label=(\alph*)]
\item Every law $\xi$ as in Proposition~\ref{prop:replacement} with infinite
 orbits is the regular law of $H$.
\item In every finite transitive $H$-set on which the incident edge groups
 act freely, each $g\ne1$ has at most $(1/\lambda+2J_*)/a_w$ fixed
 points ($w\in\Fr_r$ a word for $g$, $a_w$ as in Theorem~\ref{thm:fibre}; the
 term $2J_*$ may be dropped for all covers).
\item If $U\lhd H$ has finite index and meets every incident edge group
 trivially, then every finite index $W\le U$ satisfies: each $g\ne1$ in $W$
 has at most $C\exp(C\abs g_H)$ fixed points in every finite transitive
 $W$-set, and every approximable law of $W$ satisfying its relations with
 infinite orbits is the regular law.  Here $C$ depends on the base, the
 model, the presentation and the generating set of $H$, not on $W$.
\end{enumerate}
\end{theorem}

\begin{proof}
Let $\eta$ be the law of Proposition~\ref{prop:replacement} for $\xi$.  Since
$\eta$ is concentrated on $K\supseteq N$, $\delta_N\wedge\eta=\delta_N$, and
for $g\in H$ represented by $w\notin N$ we have $R_\eta(w)=R_\xi(g)$.
Theorem~\ref{thm:fibre} gives
\begin{equation}\label{eq:replace-gain}
 p(\eta)-p(\delta_N)\ge a_wR_\xi(g).
\end{equation}
(a) For infinite orbits $h^-(\xi)\ge1$ (Lemma~\ref{lem:h-basic}(b) with
$c=0$), so $h^+(\eta)\ge s^+(\Gamma)$ and $\eta\in\cX_r^\infty$; (Sel) gives
$\lambda a_wR_\xi(g)\le0$.  Hence $R_\xi(g)=0$ for every $g\ne1$, and since $H$
is countable the stabilizer is trivial almost surely.
(b) For a transitive $n$-point $H$-set, $h^-(\xi)=1-1/n$
(Lemma~\ref{lem:h-basic}(b)), so $h^+(\eta)\ge s^+(\Gamma)-1/n$, and
$R_\xi(g)=\abs{\Fix g}/n$.  For all covers, (Sel) and \eqref{eq:replace-gain}
give $\lambda a_w\abs{\Fix g}/n\le1/n$.  For connected covers, the orbits of
$\eta$ have at least $n$ points, so $c(\eta)\le1/n$, and
Lemma~\ref{lem:merge} gives $\eta'\in\cX_r^\infty$ with
$h^+(\eta')\ge s^+(\Gamma)-1/n$ and $p(\eta')\ge p(\delta_N)+a_w\abs{\Fix g}/n-2J_*/n$;
compare with $\delta_N$.
(c) Induce: for a $W$-set $Z$ let $H\times_WZ$ be the induced $H$-set.  An
element $a\ne1$ of an incident edge group fixes $[h,z]$ only if
$h^{-1}ah\in W\subseteq U$, impossible as $U$ is normal and meets the edge
groups trivially; so these act freely.  For $g\in W$, $g[1,z]=[1,gz]$, so the
fixed points of $g$ on $Z$ inject into those on the induced set, which is
transitive if $Z$ is; (b) applies, and $a_w\ge e^{-C(1+\abs g_H)}$ by
Theorem~\ref{thm:fibre}, as $g$ is a closed walk of length at most
$C\abs g_H$.  For a law $\zeta$ of $W$, fix coset representatives
$h_1=1,h_2,\dots,h_d$ of $H/W$ and induce finite approximating tuples: the
generator $s$ of $H$ acts on $[d]\times Z$ by
$(i,z)\mapsto(j,u_{s,i}(z))$ with $sh_i\in h_jW$ and $u_{s,i}$ a fixed word for
$h_j^{-1}sh_i\in W$.  These are permutations.  For a finite list $L$ of words of $H$, only
cosets fixed by every word in $L$ can contribute to a joint return.
On such a coset $i$, let $L_i$ be the corresponding list of words
obtained by reading the $u_{s,i}$ along the paths.  The joint return
frequency is exactly
\[
 d^{-1}\sum_{i:\,\ell h_i W=h_iW\ \forall \ell\in L}t_{L_i}.
\]
Thus induction is continuous and affine on laws satisfying the
relations of $W$, and it sends
$\zeta$ to an approximable law $\mathrm{Ind}\,\zeta$ of $H$ satisfying its
relations, with infinite orbits if $\zeta$ has them, with free edge groups
(as above), and with $R_{\mathrm{Ind}\zeta}(g)\ge R_\zeta(g)/d$ for $g\in W$
(take $i=1$).  By (a), $R_\zeta(g)=0$.
\end{proof}

\subsection{Finite quotients and linear images}

For $\Gamma$ itself (no edges) with $s^+(\Gamma)=1$ under (Sel),
Theorem~\ref{thm:vertex-dim-one}(c) applies to $U=\Gamma$: every non-trivial
element has at most $B(g)\le C\exp(C\abs g)$ fixed points in all finite
transitive sets of every finite index subgroup.  The following consequences
are pure group theory.  They use three external results: a theorem on
automorphisms of prime order with few fixed points, in the form stated by
Khukhro~\cite[\S1]{khukhro2008rank} (a finite group with an automorphism of
prime order $p$ having $m$ fixed points has a nilpotent subgroup of
$(p,m)$-bounded index and $p$-bounded class); Vdovin's
theorem~\cite[Theorem~2]{vdovin2015odd} that a finite group with a Carter
subgroup (a nilpotent self-normalizing subgroup) of odd order not divisible
by $3$ is solvable; and, for part (d) only, Proposition~3.1 of the preprint of
Lubotzky and Yao~\cite{lubotzkyYao2026nonuniform}: a finitely generated
linear group over a field that is not virtually solvable has a finite index
subgroup mapping onto every finite product of infinitely many pairwise
non-isomorphic non-abelian finite simple groups.

\begin{theorem}\label{thm:finite-quotients}
Let $U$ be an infinite finitely generated group such that every $g\ne1$ has
at most $B(g)<\infty$ fixed points in every finite transitive $U$-set.
\begin{enumerate}[label=(\alph*)]
\item Every surjection from a finite index subgroup onto an infinite
 residually finite group is injective; either the finite quotients of $U$
 have bounded order or $U$ is residually finite; if a finite index subgroup
 maps onto $\Z$, then $U\cong\Z$ or $\Dinf$.
\item If $U$ has arbitrarily large finite quotients and a non-trivial
 element of finite order, then $U\cong\Dinf$.
\item No finite index subgroup has infinitely many pairwise non-isomorphic
 non-abelian finite simple quotients.
\item If a finite index subgroup of $U$ has an infinite image in
 $\mathrm{GL}_d(k)$ for some field $k$, then $U\cong\Z$ or $\Dinf$
 (conditional on~\cite[Proposition~3.1]{lubotzkyYao2026nonuniform}).
\item If $B(g)\le C_0\exp(C_0\abs g)$ for a word length on $U$ and $U$ has
 exponential growth, then for every finite index $W\le U$ and every prime $p$,
 \[
  \dim_{\mathbb F_p}H_1(W,\mathbb F_p)\le1+C\,\frac{\log(2[U:W])}{\log p},
 \]
 with $C$ depending only on $U$, the word length and $C_0$.
\end{enumerate}
\end{theorem}

\begin{proof}
The hypothesis passes to every finite index $W\le U$ with the same $B$: a
finite transitive $W$-set $Z$ induces a finite transitive $U$-set in which
$g\in W$ fixes $[1,z]$ whenever it fixes $z$.

(a) Let $W\le U$ have finite index and $\phi:W\to Q$ be onto, $Q$ infinite and
residually finite.  $Q$ is finitely generated, so it has finite quotients of
unbounded order, and an element $g\ne1$ of $\ker\phi$ fixes every point of the
regular actions of $W$ on them; so $\ker\phi=1$.  Let $R$ be the intersection
of all finite index normal subgroups of $U$.  If $U/R$ is infinite, it is
residually finite and $R=1$ by the first part; otherwise every finite quotient
of $U$ is a quotient of $U/R$.  If $W\to\Z$ is onto, $W\cong\Z$; let $A$ be the
normal core of $W$ in $U$ (infinite cyclic, finite index) and $W_0$ its
centralizer, of index at most two.  As $A$ is central in $W_0$, the transfer
$W_0\to A$ restricts to $a\mapsto a^{[W_0:A]}$ on $A$, so it has infinite
image and is injective by the first part: $W_0\cong\Z$.  An element outside
$W_0$ inverts $A$, hence $W_0$; its square lies in $W_0$ and is inverted and
fixed, hence trivial.  So $U\cong\Z$ or $\Dinf$.

(b) By (a), $U$ is residually finite.  Let $t$ have prime order $p$ and let
$Q$ be a finite quotient in which the image $z$ of $t$ is non-trivial.  In the
transitive action of $U$ on $Q/\langle z\rangle$, $t$ fixes $c\langle z\rangle$
for every $c\in C_Q(z)$, so $\abs{C_Q(z)}\le pB(t)$.  If $z$ is central,
$\abs Q\le pB(t)$.  Otherwise conjugation by $z$ is an automorphism of order
$p$ with at most $pB(t)$ fixed points, and by the theorem quoted from
Khukhro, $Q$ has a nilpotent subgroup $P_Q$ of index at most $f(p,B(t))$ and
class at most $c(p)$.  Choose finite quotients $U/K_j$ with $K_j$ decreasing,
$\bigcap K_j=1$, and $\abs{U/K_j}>pB(t)$, $t\notin K_j$.  The preimages of the
$P_{U/K_j}$ have index at most $f$; as $U$ is finitely generated it has
finitely many subgroups of index at most $f$, so one of them, $U_0$, occurs for
infinitely many $j$.  Then $\gamma_{c+1}(U_0)\subseteq K_j$ for these $j$, so
$U_0$ is an infinite finitely generated nilpotent group.  Its abelianization is
infinite (if it were finite, every quotient $\gamma_i(U_0)/\gamma_{i+1}(U_0)$,
an image of a tensor power of it, would be finite), so $U_0$ maps onto $\Z$, and
by (a) $U\cong\Z$ or $\Dinf$; as $U$ has torsion, $U\cong\Dinf$.

(c) Suppose $W\le U$ of finite index maps onto pairwise non-isomorphic
non-abelian finite simple groups $S_1,S_2,\dots$.  Then $W$ maps onto each
$S_1\times\dots\times S_k$: if the image $L$ in the product of $k$ factors
projects onto the first $k-1$ factors and onto $S_k$, then $L\cap S_k$ is
normal in $S_k$; if it is trivial, $L$ is the graph of a surjection from
$S_1\times\dots\times S_{k-1}$ onto $S_k$, whose kernel is a product of all
but one factor, so $S_k\cong S_i$ for some $i<k$, which is excluded; hence
$L\supseteq S_k$ and $L$ is everything.  $U$ has arbitrarily large finite
quotients (induce), so by (b) $U$ is torsion-free, since $\Dinf$ has no
non-abelian simple sections in finite index subgroups.  Fix $x\ne1$ in $W$ and
$g=x^6\ne1$.  Let $y_i$ be the image of $x$ in $S_i$ and
$D_i=\langle y_i^6\rangle$.  Then $[N_{S_i}(D_i):D_i]\ge2$: if the order of
$y_i$ is not prime to $6$, then $y_i\notin D_i$ normalizes $D_i$; otherwise
$D_i=\langle y_i\rangle$ is cyclic of order prime to $6$ (possibly trivial,
in which case $N_{S_i}(D_i)=S_i$), and if it were self-normalizing it would be
a Carter subgroup of odd order not divisible by $3$, so $S_i$ would be
solvable by Vdovin's theorem.  In the transitive action of $W$ on
$\prod_{i\le k}S_i/D_i$, the element $g$ fixes every $(c_iD_i)$ with
$c_i\in N_{S_i}(D_i)$, at least $2^k$ points; for $2^k>B(g)$ this contradicts
the hypothesis.

(d) The image $L$ is finitely generated.  If it is not virtually solvable,
Proposition~3.1 of~\cite{lubotzkyYao2026nonuniform} gives a finite index
subgroup of $L$ with infinitely many pairwise non-isomorphic
non-abelian finite simple quotients.  Its preimage in the original
finite index subgroup of $U$ contradicts (c).  If it is virtually solvable,
let $L_0$ be a solvable subgroup of finite index; passing along the derived
series while the abelianizations are finite, we reach a finite index subgroup
with infinite (finitely generated) abelianization, which maps onto $\Z$.  Its
preimage has finite index in $U$, and (a) applies.

(e) Let $m=[U:W]$ and $B_U(R)$ the ball of radius $R$.  If $\abs{B_U(R)}\ge
e^{\kappa R}>m$, two distinct elements $a,b\in B_U(R)$ lie in the same coset
$aW=bW$, so $g=b^{-1}a\in W\setminus\{1\}$ and $\abs g\le2R$; we may take
$R\le C\log(2m)$.  Let $E=H_1(W,\mathbb F_p)$, of dimension $\ell$, and
$\bar E=E/\langle\bar g\rangle$, of dimension at least $\ell-1$.  The regular
action of $W$ on $\bar E$ is transitive and $g$ fixes all its points, so
$p^{\ell-1}\le B(g)\le C_0e^{2C_0C\log(2m)}$.
\end{proof}

In particular, under (Sel), an infinite linear group of upper sofic dimension
one can be selected only if it is $\Z$ or $\Dinf$ (part (d), conditional on
the preprint~\cite{lubotzkyYao2026nonuniform}); this does not assert that
linear groups have dimension one.

\begin{remark}[pro-$p$ completions]\label{rem:pro-p}
Let $Q$ be a finite group, $z\in Q$ of order $m$, and
$b=[N_Q(\langle z\rangle):\langle z\rangle]$.  In the transitive $Q$-set
$Q/\langle z\rangle$, $z$ fixes $c\langle z\rangle$ if and only if
$c^{-1}zc\in\langle z\rangle$, which happens exactly for $c\in N_Q(\langle
z\rangle)$ (conjugation preserves the order), so $z$ has exactly $b$ fixed
points there.  Conversely, let $A$ be the union of the conjugates of the
generators of $\langle z\rangle$, so $\abs A=\abs Q\varphi(m)/(mb)$.  In any
transitive $Q$-set every element of $A$ has as many fixed points as $z$
(a generator $z'$ of $\langle z\rangle$ and $z$ are powers of each other),
and by Burnside's lemma the fixed points of all elements of $Q$ sum to
$\abs Q$; so $z$ has at most $\abs Q/\abs A=mb/\varphi(m)$ fixed points.
Hence, along an inverse system of finite quotients in which the orders of the
images $z_i$ of $g$ involve only finitely many primes, the fixed points of the
$z_i$ in finite transitive sets are uniformly bounded if and only if the
$b_i$ are bounded.  Under the conclusion of
Theorem~\ref{thm:vertex-dim-one}(c), this applies to the quotients by the
dimension subgroups of a pro-$p$ group onto which a finite index subgroup maps
densely.  Combined with the structure theory of $p$-adic analytic pro-$p$
groups (see the survey statements in~\cite[\S6]{barneaEtAl2025cyclic}) it
gives further necessary conditions; we do not use or develop them here.
\end{remark}

\subsection{Return probabilities and minimal subshifts}

\begin{theorem}[supremum of return probabilities]\label{thm:returns}
Assume (Sel).  Let $H$ be an infinite vertex group with $s^+(H)=1$ and $S_*$
the union of the non-trivial elements of the images of the incident edge
groups.  For every approximable law $\xi$ of $H$ (satisfying its relations)
with infinite orbits,
\[
 \sup_{g\in H\setminus\{1\}}R_\xi(g)=\max_{a\in S_*}R_\xi(a)\qquad(\max\varnothing=0).
\]
In particular, if some approximable law of $H$ with infinite orbits has
$R_\xi(g)<1$ for all $g\ne1$ and $\sup_{g\ne1}R_\xi(g)=1$, then no graph of
groups with finite edge groups having $H$ as a vertex group (in particular
$H$ itself) satisfies (Sel).
\end{theorem}

\begin{proof}
\emph{Step 1: $R_\xi(g)\le C_g\,\epsilon$ with $\epsilon=\sum_{a\in S_*}R_\xi(a)$
and $C_g$ independent of $\xi$.}  We can assume $\epsilon<1/2$,
since otherwise $C_g\ge2$ suffices.  We repeat the construction of
Proposition~\ref{prop:replacement} without freeness.  By
Lemma~\ref{lem:intertwine}(b), under tuples in $T'_M$ the actions of $A_e$ at
$v_1$ have at most $(\epsilon+o(1))M$ non-regular points, so the inserted
edge bijections can be taken in $I_{\epsilon+o(1)}$ and there are at least
$e^{((1-\epsilon)/\abs{A_e}-o(1))s_M}$ of them.  As $s^+(H)=1\le h^-(\xi)$,
the aligned tuples form sets $T_k''$ with
$\abs{T_k''}\ge e^{(s^+(\Gamma)-C_0\epsilon-o(1))s_M}$, where
$C_0=1+\sum_{e\in\mathcal E_1}1/\abs{A_e}$ accounts for all incident
edge bijections. In them all defining
relators move $o(M)$ points except those of the edges at $v_1$, which move at
most $(\epsilon+o(1))M$.  Convert to $\Fr_r$ by $x=u(\sigma')$ as in
Lemma~\ref{lem:relabel}: now each $n_s$ moves at most $(C\epsilon+o(1))M$
points, so the conversion is at most $e^{(C\epsilon+o(1))s_M}$-to-one and the
$\Fr_r$-tuples form sets $T_k'''$ of size at least
$e^{(s^+(\Gamma)-C_1\epsilon-o(1))s_M}$.  Let $\zeta$ be a limit point of
their local laws, $w\in\Fr_r$ a word for $g$ and $g_H$ a word in $S_H$.  We
show
\begin{align}
 R_\zeta(w)&\ge R_\xi(g)-C_2\epsilon,\label{eq:ret-a}\\
 p(\delta_N\wedge\zeta)&\ge p(\delta_N)-C_3\epsilon,\label{eq:ret-b}\\
 c(\zeta)&\le C_4\epsilon.\label{eq:ret-c}
\end{align}
For \eqref{eq:ret-a}: $u(w)g_H^{-1}$ is a product of conjugates of finitely
many defining relators, so $w(x)$ and $g_H(\sigma')$ agree outside
$(C_2\epsilon+o(1))M$ points, and $g_H(\sigma')$ is conjugate to $g_H(\tau)$.
For \eqref{eq:ret-c}: the orbits of $\sigma'$ are unions of orbits of its
$S_H$-part, of which there are $o(M)$; $v(x)$ differs from $\sigma'$ in at
most $(C\epsilon+o(1))M$ arrows, each change adding at most one orbit; and
every orbit of $x$ is a union of orbits of $v(x)$.

For \eqref{eq:ret-b}, the \emph{repair}: let $\rho^{(k)}$ be $S$-tuples with
local laws tending to $\delta_\Gamma$ (soficity), with models
$(\tau^1,\phi^1)$, and let $(\tau^2,\phi^2)$ be models of tuples
$\sigma'$ along a subsequence for which $u(\sigma')$ tends in local
law to $\zeta$.  By
Lemma~\ref{lem:align}(c) the product model aligns to $\rho\times\sigma'$, and
$u(\rho\times\sigma')=u(\rho)\times u(\sigma')$ has local laws tending to
$\delta_N\wedge\zeta$.  We change only $\phi_e$ for $e\in\mathcal E_1$.  Fix
such $e$ and write $A=A_e$, $a=\abs{A}$, $X^i=X^i_{o(e)}$, $Y^i=X^i_{t(e)}$.  Call an
$A$-orbit $O\subseteq X^1$ \emph{good} if it is a regular orbit mapped by
$\phi^1$ equivariantly onto a regular orbit; all but $o(1)$ of $X^1$ is good.
For each $g\in A$ use its specified word at each end, with
$w_1$ empty.  Call $y\in X^2$ \emph{honest} if all product relations of $A$ hold at the
points $w_h y$; the honest points form an invariant set on which $A$ acts
(by the computation in Lemma~\ref{lem:intertwine}(a)), with complement
$o(\abs{X^2})$, and similarly in $Y^2$.  For a good $O$ with base point
$x_O$, the diagonal action on $O\times\mathrm{Hon}(X^2)$ is free and its
orbits correspond to the fibre $\{x_O\}\times\mathrm{Hon}(X^2)$, and
likewise over $\phi^1(O)$.  The two honest sets may differ in size,
but each omits only $o(M)$ points.  Let $E^2$ be the set of honest
$y$ such that $\phi^2(gy)=g\phi^2(y)$ for all $g$ and $\phi^2(y)$ is honest;
its complement in $X^2$ has at most $(a\epsilon+o(1))\abs{X^2}$ points.
Use the full bijection $\psi=\phi^2:X^2\to Y^2$ and put
\[
 \tilde\phi_e(w_g x_O,y)=\bigl(\phi^1(w_gx_O),\,w_g\psi(w_{g^{-1}}y)\bigr)
 \quad(x_O\text{ in a good orbit}),\qquad
 \tilde\phi_e=\phi^1\times\phi^2\ \text{elsewhere}.
\]
For each first coordinate the second coordinate is a composition of
three bijections on the full fibres.  Parametrize the input on a good
orbit as $(gx_O,gy)$ with $y$ honest.  Whenever $\psi(y)$ is also
honest, the output is $(\phi^1(gx_O),g\psi(y))$, so the map intertwines
every element of $A$ there.  At most $o(M)$ choices of $y$ in each
fibre fail these honesty requirements, since $\psi$ is bijective.
For $y\in E^2$ the output agrees with the original product.  Thus
the fraction of changed points is $O(\epsilon)+o(1)$ while the
fraction of violations after repair is $o(1)$.  Let $\kappa$ be
the aligned tuple of the repaired product model.  Its first coordinate is
$\rho$, so the first coordinate of $u(\kappa)$ is $u(\rho)$.  Each
$w\notin N$ therefore fixes at most a fraction $R_{u(\rho)}(w)\to0$
of the points.  Every fixed defining relator of the graph of groups moves
an $o(1)$ fraction, so the same holds for each fixed $w\in N$ after the
change of generators.  Thus the local laws of $u(\kappa)$ tend to $\delta_N$.
The tuples
$u(\kappa)$ and $u(\rho\times\sigma')$ differ in at most $(C\epsilon+o(1))$ of
the arrows of each letter, each changed arrow changing $\log Z$ by at most
$2J_*$; continuity of $p$ gives \eqref{eq:ret-b}.

By Theorem~\ref{thm:fibre} and \eqref{eq:ret-a}--\eqref{eq:ret-b},
$p(\zeta)\ge p(\delta_N)-C_3\epsilon+a_w(R_\xi(g)-C_2\epsilon)$ for every
limit point $\zeta$.  Lemma~\ref{lem:families}(b), with the closed set of laws
satisfying this inequality and \eqref{eq:ret-c}, gives such $\zeta$ with
$h^+(\zeta)\ge s^+(\Gamma)-C_1\epsilon$.  For connected covers replace $\zeta$
by the law of Lemma~\ref{lem:merge}, losing at most $2J_*C_4\epsilon$ of
pressure.  (Sel) gives
$\lambda a_wR_\xi(g)\le(\lambda C_3+\lambda a_wC_2+2\lambda J_*C_4+C_1)\epsilon$.

\emph{Step 2: powers.}  The law $\xi_k$ of the intersection of $k$ independent
stabilizers under $\xi$ is approximable (diagonal actions of approximating
tuples), satisfies the relations of $H$, has infinite orbits, and has
$R_{\xi_k}(g)=R_\xi(g)^k$.  Step 1 gives
$R_\xi(g)^k\le C_g\sum_{a\in S_*}R_\xi(a)^k\le C_g\abs{S_*}\max_aR_\xi(a)^k$;
take $k$-th roots and let $k\to\infty$.  The reverse inequality is trivial.
\end{proof}

\begin{corollary}[minimal subshifts]\label{cor:matui}
Let $(X,T)$ be an infinite minimal subshift and $H$ the commutator subgroup
of its topological full group, which is finitely generated, infinite,
simple, amenable and not finitely presented
(Matui~\cite[Theorems~4.9, 5.4, 5.7]{matui2006full}; amenability by Juschenko
and Monod~\cite[Theorem~A]{juschenkoMonod2013cantor}).  Then neither $H$ nor
any graph of groups with finite edge groups having $H$ as a vertex group
satisfies (Sel), at any temperature, field and finite $\lambda>0$.
\end{corollary}

\begin{proof}
$s^+(H)=1$ by Proposition~\ref{prop:folner}.  Take a $T$-invariant
probability measure $\mu$ (full support by minimality, atomless since the
subshift is infinite) and the law of the stabilizer of a $\mu$-random point.
To see approximability, write each generator as $s(x)=T^{n_s(x)}x$,
where the continuous integer cocycles have a common bound $K$. On
$\{0,\ldots,L-1\}$ retain the arrows $j\mapsto j+n_s(T^jx)$ whose targets
lie in this interval. Aperiodicity and injectivity make each partial map
injective, so complete it arbitrarily to a permutation. For a word of
length at most $m$, all arrows and inverse arrows from indices at distance
greater than $mK$ from the ends agree with the orbit computation. Thus the
expected frequency of each radius-$m$ pattern differs from its probability
by $O(mK/L)$, by invariance of $\mu$. Disjoint unions of independent such
intervals approximate these expectations simultaneously for all the finitely
many patterns, by the law of large numbers. Let $L$ and then $m$ grow.  Orbits are infinite, because for a point
$x$ and $T^jx\ne x$ a $3$-cycle of small clopen pieces $A,T^jA,T^kA$ lies in
$H$ and moves $x$ to $T^jx$.  Such $3$-cycles fix a set of measure
$1-3\mu(A)$, which tends to one, while a non-trivial element fixes a set of
measure less than one.  So the supremum of the returns is $1$, and
Theorem~\ref{thm:returns} applies (with $S_*$ empty when $H$ is alone; for a
vertex group, the finitely many elements of $S_*$ have returns $<1$).
\end{proof}

The groups in Corollary~\ref{cor:matui} have no non-trivial finite quotient
and no infinite proper quotient, so none of the quotient arguments of
Section~\ref{sec:normal} applies to them.  Benli and Ozdemir show that every
finitely presented group mapping onto such $H$ contains a non-abelian free
subgroup~\cite{benliOzdemir2026covers} (a preprint); this concerns covering
groups, not selection.  The groupoid of the one-sided binary full shift gives
$V$~\cite{matui2015topological}, which is finitely presented and,
under Input~\ref{input:CJM}, selected (Corollary~\ref{cor:V-selected}).
For $V$ any approximable law with infinite orbits and zero violation
density must be the regular law
(Corollary~\ref{cor:F-V}), so no such competing action exists.

\subsection{Graphs of groups and truncated presentations}

\begin{proposition}[finite edge groups]\label{prop:graph-of-groups}
If every vertex group of a finite graph of groups is finite or an infinite
sofic group with $s^+=1$, and every edge group is finite, then the
fundamental group $\Gamma$ is sofic and
\[
 s^-(\Gamma)=s^+(\Gamma)=1+\sum_e\frac1{\abs{A_e}}-\sum_v\frac1{\abs{H_v}}\qquad(1/\infty=0).
\]
If moreover (Sel) holds for $\Gamma$ and each infinite vertex group is
linear, or virtually maps onto $\Z$ and has a finite quotient injective on the
incident edge groups, or is residually finite with torsion in every finite
index subgroup, or is a group as in Corollary~\ref{cor:matui}, then the last
two cases do not occur, every vertex group is finite or virtually infinite
cyclic, and $\Gamma$ is virtually free (hence finitely presented).  The linear
case uses Theorem~\ref{thm:finite-quotients}(d) and is conditional on the
preprint~\cite{lubotzkyYao2026nonuniform}.
\end{proposition}

For an amalgam of two groups the formula is within the scope of Dykema, Kerr
and Pichot's formula for amalgams over amenable
groups~\cite[Theorems~4.10, 4.12]{dykemaKerrPichot2012sofic}; the counting
proof below covers loops as well.

\begin{proof}
Write $\kappa=1+\sum_e1/\abs{A_e}-\sum_v1/\abs{H_v}$.  The regular law of a
finite $H_v$ has $h^\pm=1-1/\abs{H_v}$ and that of an infinite $H_v$ has
$h^-\ge1=s^+$ (Lemma~\ref{lem:h-basic}(b)).

\emph{Upper bound.}  For $S$-tuples near the regular law $\delta_\Gamma$, by
Lemma~\ref{lem:align} each $\tau_v$ is near the regular law of $H_v$ and each
$\phi_e$ lies in $I_{o(1)}$ for actions with $o(M)$ non-regular points.  So
the models number at most
$\exp\{(\sum_v(1-1/\abs{H_v})+\sum_e1/\abs{A_e}+o(1))s_M\}$, and dividing by
$(M!)^{\abs{\mathcal V}-1}$ gives $h^+(\delta_\Gamma)\le\kappa$.

\emph{Lower bound.}  For every large $M$ fix an $S_v$-tuple $\tau_v^0$ on
$[M]$ whose local law tends to the regular law of $H_v$ (for finite $H_v$:
copies of the regular action and $<\abs{H_v}$ fixed points; for infinite $H_v$:
repeat an approximating tuple and add fewer fixed points than its size).  Its
conjugacy class $\mathcal C_v$ has at least $e^{(1-1/\abs{H_v}-o(1))s_M}$
elements (Lemma~\ref{lem:h-basic}(b)).  For $(\tau_v)\in\prod\mathcal C_v$, and
each edge, fix $k_e=\lfloor(1-\epsilon_M)M/\abs{A_e}\rfloor$ regular orbits at
each end ($\epsilon_M\to0$ bounds the non-regular fractions), and let
$\phi_e$ be uniform among the bijections of Lemma~\ref{lem:intertwine}(c)
built on them (a uniform matching of the orbits, uniform base point images,
a fixed completion).  There are at least $\prod_ve^{(1-1/\abs{H_v}-o(1))s_M}\prod_ek_e!$
such models, and all their relators move $o(M)$ points.  We show that for a
fixed $g\ne1$ the expected fraction of points fixed by $g$ is $o(1)$, given
any $(\tau_v)$; by Markov's inequality, for every finite set of non-trivial
elements, at least half of the models then have local laws in a prescribed
neighbourhood of $\delta_\Gamma$, which gives $h^-(\delta_\Gamma)\ge\kappa$.

Let $g$ have the reduced path word $h_0e_1^{\epsilon_1}h_1\cdots e_n^{\epsilon_n}h_n$.
We follow the path from left to right.  Since the permutations act
on the left and the aligned letter $t_e$ uses $\phi_e^{-1}$,
this evaluates the \emph{inverse} of the displayed word: at each
vertex apply the inverse of the chosen permutation for $h_i$, and
cross $e_i^{\epsilon_i}$ by $\phi_{e_i}^{\epsilon_i}$.
The tree transports telescope.  A different representative of $g^{-1}$
changes only $o(M)$ outputs by the relator bounds, and a permutation
and its inverse have the same fixed points.  If $n=0$, $h_0\ne1$ fixes $o(M)$ points.  Let $n\ge1$ and run the
path from a uniform $x_0$, revealing for each crossing only the matched pair
of orbits used.  Let $B_i$ be the event that the point $y_{i-1}$ from which
$e_i^{\epsilon_i}$ is crossed is non-regular, unmatched, or in an orbit already
revealed at that end.  If no $B_j$, $j\le i$, occurs, the landing point $z_i$
is uniform on the points of the unrevealed matched orbits at the arrival end,
a set of size at least $M(1-\epsilon_M)-an$ ($a=\max\abs{A_e}$).  Then
$y_i=h_i^{-1}z_i$ is uniform on a set of that size, so it lies in a fixed set of
$o(M)+an$ points (non-regular, unmatched, or revealed before $z_i$ was drawn)
with probability $o(1)$.  The only revealed orbit not fixed before $z_i$ is
drawn is the arrival orbit $Az_i$ itself, relevant only when
$e_{i+1}^{\epsilon_{i+1}}=e_i^{-\epsilon_i}$; then $h_i^{-1}z_i\in Az_i$ means that
$z_i$ is fixed by $c^{-1}h_i^{-1}$ for some $c$ in the image of $A_{e_i}$, and
$c^{-1}h_i^{-1}\ne1$ because the word is reduced, so this has probability $o(1)$.
For a loop crossed twice in the same direction, the departure orbit of the
earlier crossing was revealed before $z_i$ is drawn.  Finally, if no $B_i$
occurs, $h_n^{-1}z_n=x_0$ has probability at most $1/(M(1-\epsilon_M)-an)$.  So
$g$ fixes $x_0$ with probability $o(1)$.

\emph{Virtual freeness.}  Assume (Sel) and let $H$ be an infinite vertex group.
In the first and third cases, residual finiteness gives a finite
quotient injective on the finitely many incident edge groups
(use Mal'cev's theorem~\cite{malcev1940isomorphic} in the linear case).
In the second case this quotient is given by hypothesis.
Its kernel $U\lhd H$ meets all these groups trivially, and Theorem~\ref{thm:vertex-dim-one}(c) makes
Theorem~\ref{thm:finite-quotients} applicable to $U$.  If $H$ is linear, so is
$U$, and part (d) gives $U\cong\Z$ or $\Dinf$.  If $W\le H$ of finite index
maps onto $\Z$ and $U$ is the kernel of the given finite quotient, the image of
$U\cap W$ in $\Z$ is non-trivial, and part (a) applies.  In the third case $U$
is infinite residually finite with torsion, so $U\cong\Dinf$ by part (b), and
its infinite cyclic subgroup of index two is a torsion-free finite index
subgroup of $H$, a contradiction.  The fourth case is excluded by
Theorem~\ref{thm:returns}.  So every infinite $H_v$ has a normal infinite
cyclic subgroup $B_v$ of finite index; put $B_v=1$ for finite $H_v$.  As $B_v$
is torsion-free, $H_v/B_v$ is injective on every incident edge group.  Let $m$
be a common multiple of the $\abs{H_v/B_v}$, let $H_v$ act on $m$ points by
copies of the regular action of $H_v/B_v$, and choose equivariant bijections
on the edges (the edge groups act freely on both sides with equally many
orbits); aligning gives an action of $\Gamma$ on $m$ points whose kernel $W$
satisfies $W\cap H_v=B_v$.  $W$ acts on the Bass--Serre tree of the graph of
groups with vertex stabilizers conjugate to the $B_v$, trivial edge
stabilizers (as $W\cap A_e\subseteq B_v\cap A_e=1$) and finitely many orbits
of vertices and edges; by the structure theorem for groups acting on
trees~\cite[Ch.~I, \S\S5.4--5.5]{serre1980trees} it is the free product of finitely
many groups $B_v$ (trivial or infinite cyclic) and a free group of finite
rank, hence free of finite rank.  A group with a finitely presented subgroup
of finite index is finitely presented.
\end{proof}

Let $N_L$ be the normal closure in $\Fr_r$ of the words of $N$ of length at
most $L$, and $\Gamma_L=\Fr_r/N_L$; $\Gamma$ is finitely presented if and
only if $N=N_L$ for some $L$.  We first compare pressures of local laws that
agree on short words.  Let $D_{\max}$ be the maximal degree of $G$ and
$t_*=\max_e\tanh J_e$.

\begin{lemma}[pressure under agreement of short returns]\label{lem:ball-pressure}
Let $\nu,\nu'\in\cX_r$ and $R\ge2$ be such that the joint laws of
$(\one_{w\in K})_{\abs w\le2R+4}$ under $\nu$ and $\nu'$ coincide.  Then
\[
 \abs{p(\nu)-p(\nu')}\le
 \begin{cases}
 C_he^{-2\abs hR}, & h\ne0,\\
 C\bigl((D_{\max}-1)t_*\bigr)^R, & h=0,\ (D_{\max}-1)t_*<1,\\
 C/R & \text{always},
 \end{cases}
\]
with $C$ depending on $G$ and the couplings, and $C_h$ also on $h$.
\end{lemma}

\begin{proof}
\emph{Balls.}  For a base vertex $v$, the walks of length at most $\varrho$
in $G$ from $v$ lift to a cover from a uniformly chosen sheet over $v$; two
of them end at the same vertex exactly when the closed walk they form fixes
the sheet, and the tree-aligned word of that closed walk (conjugated back to
$o$ along the tree) has length at most $2\varrho$.  So the law of the
isomorphism class of the ball of radius $\varrho$ about a uniform lift of
$v$, with all edges having an end at distance less than $\varrho$, is
determined by the joint law of the returns of words of length at most
$2\varrho+2$.  Under the hypothesis these laws agree for $\varrho\le R+1$.

\emph{Non-zero field.}  By symmetry $h>0$.  Let $z=e^{-2h}$.  For a finite
cover $H$, with $S$ the set of minus spins,
$Z_H=e^{nMh+M\sum_eJ_e}P_H(z)$ with
$P_H(z)=\sum_{S}z^{\abs S}\prod_{e\in\partial S}e^{-2J_e}$, a polynomial of
degree $nM$ with $P_H(0)=1$ and all zeros on the unit circle by the Lee--Yang
theorem~\cite{leeYang1952lattice}.  Hence
$p_H=nh+\sum_eJ_e-\sum_{j\ge1}z^jm_j(H)/j$ with
$m_j(H)=M^{-1}\sum_k\zeta_k^{-j}$ over the zeros, $\abs{m_j}\le n$.  For $\abs z$
small, $P_H$ is the partition function of a polymer gas of connected vertex
sets with activities $z^{\abs S}\prod_{\partial S}e^{-2J_e}$, the
Koteck\'y--Preiss series converges as in Proposition~\ref{prop:expansion},
and comparing Taylor coefficients, $-m_j(H)/j$ is the sum of the cluster terms
of total size $j$; distributing each cluster over its vertices, $m_j(H)$ is
$M^{-1}$ times a sum over vertices of a function of the ball of radius $j$.  So
$m_j$ is a continuous function on $\cX_r$, the same for $\nu,\nu'$ if $j\le R$,
and
$\abs{p(\nu)-p(\nu')}\le2n\sum_{j>R}z^j/j\le2nz^{R+1}/(1-z)$.

\emph{General case.}  Let $\mu_H$ be the normalized counting measure of the
arguments of the zeros; it is symmetric, its Fourier coefficients are
$m_j/n$, and $\mu_\nu$ denotes the limit for $\nu\in\cX_r$ (unique since the
coefficients converge).  For $0<z<1$ and a zero $e^{i\theta}$,
\[
 \frac{1-z^2}{\abs{1-ze^{i\theta}}^2}=1-2\,\mathrm{Re}\,\frac{z}{z-e^{i\theta}},
 \quad\text{so}\quad
 \int\frac{1-z^2}{\abs{1-ze^{i\theta}}^2}\,d\mu_H=1-\frac{2zP_H'(z)}{nMP_H(z)}\le1,
\]
as $P_H$ has non-negative coefficients; this passes to $\mu_\nu$.  For
$z=e^{-s}$, $0<s\le1$, and $\abs\theta\le s$ the integrand is at least
$1/(4s)$, so $\mu_\nu\{\abs\theta\le s\}\le4s$.  Since $p$ is $n$-Lipschitz in
$h$, we may replace $h$ by $\max(\abs h,1/(2R))$ at a cost $n/R$ and assume
$z=e^{-u/R}$ with $u\ge1$.  Then $p(\nu)=nh+\sum_eJ_e+n\int F\,d\mu_\nu$ with
$F(\theta)=\log\abs{1-ze^{i\theta}}=-\mathrm{Re}\sum_jz^je^{ij\theta}/j$.  Fix
a smooth $\psi$ equal to $1$ on $[0,1/2]$ and to $0$ on $[1,\infty)$, and let
$T$ be the trigonometric polynomial with $\psi(j/R)$ inserted, of degree less
than $R$; $\int T\,d\mu_\nu=\int T\,d\mu_{\nu'}$.  The coefficients
$b_j=(1-\psi(j/R))z^j/j=R^{-1}f_u(j/R)$ of $F-T$, where
$f_u(x)=(1-\psi(x))e^{-ux}/x$ vanishes on $(-\infty,1/2]$ and satisfies
$\abs{f_u''(x)}\le Ce^{-x/2}$ uniformly in $u\ge1$, have $\sum\abs{b_j}\le C$ and
$\sum_j\abs{b_j-2b_{j-1}+b_{j-2}}\le C/R^2$.  Summing by parts twice,
$\abs{(F-T)(\theta)}\le C\min(1,(R\theta)^{-2})$.  With the arc bound on dyadic
annuli $2^k/R\le\abs\theta\le2^{k+1}/R$,
$\int\abs{F-T}\,d\mu_\nu\le C/R$, and the same for $\nu'$.

\emph{Zero field, high temperature.}  Scale the couplings by $u\in[0,1]$:
$\frac{d}{du}p_H=M^{-1}\sum_{xy\in E(H)}J_{xy}\langle\sigma_x\sigma_y\rangle_u$ and
$p_H(0)=n\log2$.  Fix an edge $xy$ of $H$, let $B$ be the set of vertices at
distance less than $R$ from $\{x,y\}$ and $\partial B$ those at distance $R$.
Given the spins outside $B$, the law in $B$ depends only on a boundary
condition $\tau$ on $\partial B$.  For boundary conditions $\tau\le\tau'$ there
is a coupling with $\sigma^\tau\le\sigma^{\tau'}$: run the single-site
heat-bath chains with common uniform variables, which preserves the order
because the conditional probability of $+$ is non-decreasing in the
neighbours, and take a stationary law of the pair chain; its marginals are
the unique stationary laws.  Hence $P(\sigma^\tau_x\ne\sigma^+_x)=\frac12
(E^+\sigma_x-E^\tau\sigma_x)\le E^+\sigma_x$, using $E^-=-E^+$, and
\[
 \abs{\langle\sigma_x\sigma_y\rangle_{H,u}-E^+[\sigma_x\sigma_y]}\le2(E^+\sigma_x+E^+\sigma_y).
\]
$E^+\sigma_x$ is the correlation of $x$ with a ghost vertex to which all of
$\partial B$ is contracted, and by the high-temperature expansion (choose a
simple path from $x$ to the ghost inside each edge set with boundary
$\{x,\text{ghost}\}$; the rest is even) it is at most the sum over simple
paths from $x$ to $\partial B$ of $\prod\tanh(uJ_e)$, at most
$C((D_{\max}-1)t_*)^R$.  The quantity $E^+[\sigma_x\sigma_y]$ is a function of
the ball, so averaging over the lifts of each base edge and integrating in
$u$ gives the bound.
\end{proof}

\begin{proposition}[truncations]\label{prop:truncation}
Assume (Sel).  Let $f(L)=e^{-bL}$ if $h\ne0$ or
$(D_{\max}-1)t_*<1$ (with $b>0$ depending on the model), and $f(L)=1/L$
otherwise.  For every approximable law $\eta$ satisfying the relations of
$\Gamma_L$ and every $w\notin N$,
\[
 e^{-C(1+\abs w)}R_\eta(w)+\frac{h^+(\eta)-s^+(\Gamma)}{\lambda}\le Cf(L)+2J_*\,c(\eta)
\]
(the last term absent for all covers), with $C$ independent of $L,w,\eta$.  If
$s^+(\Gamma)=1$ and $\Gamma\not\cong\Z,\Dinf$, the least index $d_L$ of a
subgroup of $\Gamma_L$ mapping onto $\Z$ satisfies $d_L\ge cL$ in the first
case of $f$ and $d_L\ge c\log L$ in general, for all large $L$.
\end{proposition}

\begin{proof}
Let $\zeta=\delta_N\wedge\eta$; its subgroups satisfy $N_L\subseteq N\cap K\subseteq N$,
so a word of length at most $L$ returns under $\zeta$ if and only if it lies in
$N$, as under $\delta_N$.  Lemma~\ref{lem:ball-pressure} with
$R=\lfloor(L-4)/2\rfloor$ gives $\abs{p(\zeta)-p(\delta_N)}\le Cf(L)$ (small
$L$ go into $C$).  Theorem~\ref{thm:fibre} gives
$p(\eta)\ge p(\zeta)+a_wR_\eta(w)$ with $a_w\ge e^{-C(1+\abs w)}$.  For all
covers compare $\eta$ with $\delta_N$ under (Sel); for connected covers first
replace $\eta$ by the law of Lemma~\ref{lem:merge}.

For $d_L$: $\Gamma$ has no abelian subgroup of finite index (such a subgroup
would contain $\Z^k$, $k\ge1$, of finite index, mapping onto $\Z$, and
Corollary~\ref{cor:quotients}(d) would give $\Gamma\cong\Z$ or $\Dinf$).  Let
$\tilde W\le\Fr_r$ be the preimage of a subgroup of index $d$ of $\Gamma_L$
mapping onto $\Z$.  Its Schreier generators have length at most $2d-1$, and
their images in $\Gamma$ generate a non-abelian group, so two of them have a
commutator $w\notin N$, of length at most $8d$, lying in the kernel of the map
to $\Z$.  The law $\eta$ of Corollary~\ref{cor:quotients}(b) built from this
map (for $\Gamma_L$; the counting there does not use (Sel)) satisfies the
relations of $\Gamma_L$, has infinite orbits, $h^+(\eta)\ge1$ and
$R_\eta(w)\ge1/d$.  So $e^{-C(1+8d)}/d\le Cf(L)$, which gives the bounds.
\end{proof}

Agreement of all relations up to a finite length does not imply that all
relations follow from finitely many; Proposition~\ref{prop:truncation} is a
constraint on how slowly the truncations can acquire virtual maps onto $\Z$,
not a proof of finite presentability.

\begin{proposition}[exclusion at the level of probabilities]\label{prop:exclusion}
If $q_M/\log M\to\lambda\in(0,\infty)$ and a normal law violates one of the
necessary conditions of this section and of Section~\ref{sec:normal} (with
its own hypotheses), then some neighbourhood of it has tilted probability at
most $\exp(-\alpha M\log M)$ for some $\alpha>0$ along a subsequence
$M\to\infty$. This holds for all large $M$ if an admissible competitor
$\eta$ satisfies $\lambda p(\eta)+h^-(\eta)-r>\Psi_\lambda(\nu)$, where
$\nu$ is the excluded law. In particular this suffices when the better
competitor has $h^-=h^+$. The all-large-$M$ bound also holds for
violations of Theorems~\ref{thm:vertex-dim-one} and~\ref{thm:returns},
including the groups of Corollary~\ref{cor:matui}.
\end{proposition}

\begin{proof}
Violation rules out maximality, so take an admissible $\eta$ with
$\Psi_\lambda(\eta)>\Psi_\lambda(\nu)+3\alpha$. Upper semicontinuity gives
a closed neighbourhood on which the supremum is below
$\Psi_\lambda(\nu)+\alpha$. By Lemma~\ref{lem:pressure} the restricted
exponent has at most this limsup, while the unrestricted limsup is at
least $\Psi_\lambda(\eta)$. Taking a subsequence realizing the latter
limsup and dividing gives the bound, since $\log(M!)\sim M\log M$.
If the strict inequality already holds with $h^-$, choose $\alpha$ for
that smaller gap and use the unrestricted liminf instead.

For the last assertion suppose there were no such exponential bound.
Choose a decreasing neighbourhood basis at $\nu=\delta_N$ and a
subsequence $\mathcal M$ along which the corresponding neighbourhoods
have tilted probability at least $\exp(-o(M\log M))$. Define
$h_{\mathcal M}$ by taking the limsup in $h^+$ only along $\mathcal M$.
Then $\nu$ maximizes $\lambda p+h_{\mathcal M}-r$. Indeed, along this
subsequence the normalizing sum and its restriction to the shrinking
neighbourhoods have the same upper exponent. Bounding the latter on
each fixed neighbourhood and shrinking gives the upper bound at $\nu$.
Restricting the normalizing sum to a fixed neighbourhood of any competitor
and then shrinking gives the opposite bound at that competitor. For
connected covers the orbit joining argument of Lemma~\ref{lem:h-basic}
works at each size and hence on $\mathcal M$.

To verify the replacement argument with this maximization, start with
tuples approaching $\nu$ on sizes in $\mathcal M$ attaining
$h_{\mathcal M}(\nu)$. The deletion bound still uses the full upper
exponent $s^+(H)=1$, and insertion uses $h^-(\xi)$, available at every
large size. Alignment, changes of generators and the orbit merging of
Lemma~\ref{lem:merge} all preserve size. The finite-cover argument in
Lemma~\ref{lem:families}(b) therefore gives the replacement inequality
\[
 h_{\mathcal M}(\eta)\ge h_{\mathcal M}(\nu)-1+h^-(\xi).
\]
With imperfect freeness, Step~1 of Theorem~\ref{thm:returns} likewise
gives $h_{\mathcal M}(\zeta)\ge h_{\mathcal M}(\nu)-C_1\epsilon$.
Products that change size in that proof establish pressure or return
estimates only. Thus the same cancellation against the maximizing value
proves both theorems on this subsequence, a contradiction.
\end{proof}

\subsection{A comparison table}

\begin{center}
\small
\begin{tabular}{@{}lllll@{}}
\toprule
group & finite action & approximable & selected & finite presentation\\
\midrule
$\Z$ & yes & yes & yes (Prop.~\ref{prop:Z-Dinf}) & yes\\
$\Dinf$ & yes & yes & yes (Prop.~\ref{prop:Z-Dinf}) & yes\\
$[[T]]'$ & none & yes (amenable) & never (Cor.~\ref{cor:matui}) & no\\
$V$ & none & Input~\ref{input:CJM} & if sofic (Thm.~\ref{thm:C}) & yes\\
\bottomrule
\end{tabular}
\end{center}

A finite action here means a non-trivial one, and $T$ denotes an infinite
minimal subshift.  The column ``selected'' asks whether the regular law is
the unique maximizer on an interval of positive length for some base
and some temperature.

%% file: sections/chains.tex
\section{Chains of quotients and mixtures}\label{sec:chains}

For maximizers at two strengths $\lambda_1<\lambda_2$, the two
optimality inequalities give
$\lambda_1(p_2-p_1)\le I_2-I_1\le\lambda_2(p_2-p_1)$,
where $I_i=r-h^+(\nu_i)$.  Both pressure and cost are therefore
non-decreasing.  One might expect the selected groups to form
a chain of quotients compatible with the labels, each new phase closing more
words.  This section shows a family where this holds through six phases for all covers and five for connected covers. We also examine mixtures of laws with the same pressure and cost.  By the remark at the beginning of
Section~\ref{sec:normal}, a sequence of single-quotient phases is a chain of
labelled quotients if and only if every return probability $R(w)$ is
non-decreasing along it.

\subsection{A genus-two family}

We use the following result of Part~II
\cite[Theorems~7.3, 7.11 and 7.12(a), equation~(7.8)]{watanabe2026partII}, restated in the form
needed here; its precise hypotheses are recalled in
Appendix~\ref{app:genus-two}.

\begin{inputthm}[genus-two family, companion paper]\label{input:genus-two}
For every integer $v\ge24$ there is a finite simple base $G_v$, whose
triangles form a closed orientable surface $\Sigma$ of genus two with
$T=24v-8$ faces, of cycle rank $r=T+3$, and a constant $t_v>0$, such that at
zero field and every fixed $t\in(0,t_v]$ the following hold for the tilt
$q=\lambda\log M$.  Here $\pB=|V(G_v)|\log2+|E(G_v)|\log\cosh J$
is the zero-field Bethe pressure per sheet at these temperatures.
\begin{enumerate}[label=(\alph*)]
\item There is a chain of labelled quotients
 \[
  \Fr_r\twoheadrightarrow\Fr_{r-6}\twoheadrightarrow\pi_1(\Sigma)
  \twoheadrightarrow\Fr_2\twoheadrightarrow\Z\twoheadrightarrow1,
 \]
 with costs $c_k=r-e(Q_k)$ equal to $0,6,T,T+1,T+2,T+3$, where
 \[
 e(Q)=\lim_{M\to\infty}\frac{\log\abs{\mathrm{Hom}(Q,\Sym_M)}}{\log M!}.
 \]
 With excess pressures $u_k$ ($u_0=0$), for all covers and every
 $\lambda\ge0$,
 \[
 \lim_{M\to\infty}\frac{\log\E_0 Z_H^{\lambda\log M}}{M\log M}
 =\lambda\pB+\max_{0\le k\le5}(\lambda u_k-c_k).
 \]
 For connected covers the same holds with $k\le4$.  In each ensemble
 each listed line is maximal on a non-degenerate interval.
\item Off the break points, the projected local law of the tilted cover
 concentrates on the regular law of the maximal $Q_k$, with deviation
 probability $e^{-cM\log M}$.
\item At the first break point $\lambda_1=6/w$, use $w=\log W_{D_0}(t)$
 for the six-face disc $D_0$ of Appendix~\ref{app:genus-two}.  In a tree
 gauge extending a spanning tree of this disc let $P_1,\ldots,P_6$ be its
 off-tree permutations, $Q_1,\ldots,Q_b$ the others, $b=r-6$, and
 $S=\bigcap_i\Fix(P_i)$.  For $q=\lambda_1\log M+O(1)$, given $|S|=m$
 with $x_M=m/M$ in a compact subset of $(0,1)$, the tilted local law
 concentrates at $\mu_{x_M}$, with deviation probability $e^{-\Omega(M)}$
 for each fixed radius and tolerance, for both ensembles.
 In $\mu_x$ the root has type A with probability $x$, type B otherwise.
 The $P_i$ are loops at type A and their fresh arrows at type B lead
 to new type-B vertices.  Every fresh $Q_i$-arrow leads independently
 to a new vertex of type A with probability $x$ and type B otherwise.
 This rule includes inverse arrows, retaining already explored edges.

 We also use the conditional moment bound in part (a) of the companion
 first-window theorem.  With $\mathcal R=\log Z_H-M\pB-|S|w$,
 \begin{equation}\label{eq:disc-residual}
 \mathcal R\ge0,\qquad \E_0[e^{(1+\alpha)q\mathcal R}\mid |S|=m]\le e^{o(M)}
 \end{equation}
 for some $\alpha>0$, in the same range and at $m=0,M$.  Only the
 untilted all-cover law is needed in this estimate.
\end{enumerate}
\end{inputthm}

\begin{corollary}\label{cor:genus-two-chain}
In the genus-two family the typical labelled quotients of the open phases
form a chain, for all covers ending at the trivial group and for connected
covers ending at $\Z$.  On connected covers the slope is constant beyond
the fourth break point.
\end{corollary}

\begin{proof}
The chain is Input~\ref{input:genus-two}(a),(b).  For connected covers the
last law is the regular law of $\Z$, which satisfies
Proposition~\ref{prop:folner} with $A=\Z$, so
Proposition~\ref{prop:last-slope} applies.  That proposition holds at every
temperature and field; it requires identifying the selected local law at one
point.
\end{proof}

\subsection{Mixing or separating two laws of equal pressure and cost}

At the first window of the genus-two family the leading term does not
distinguish two different laws.

\begin{proposition}\label{prop:mix-separate}
In the setting of Input~\ref{input:genus-two}(c), let $\mu_0$, $\mu_1$ be
the regular laws of $\Fr_r$ and $\Fr_{r-6}$, and $\eta_x=(1-x)\mu_0+x\mu_1$.
For $0<x<1$ the laws $\mu_x$ and $\eta_x$ are different (an outer generator
joins two type-A sheets with probability $x^2$ under $\mu_x$ and $x$ under
$\eta_x$), but
\[
 p(\mu_x)=p(\eta_x)=\pB+xw,\qquad h^\pm(\mu_x)=h^\pm(\eta_x)=r-6x,
\]
where $\pB$ is per sheet.  Set $q=\lambda_1\log M+O(1)$, $m/M\to x$,
and count one direction of the cut,
\[
 k=\sum_{i=1}^b |Q_i S\setminus S|.
\]
For either ensemble and any integer sequence $1\le k_M=o(M/\log M)$,
\[
 \lim_{M\to\infty}M^{-1}\log\P_q(k\le k_M\mid |S|=m)=-bH_2(x),
 \qquad H_2(x)=-x\log x-(1-x)\log(1-x).
\]
Given also this cut event the local law converges in probability to $\eta_x$.
Without the cut condition it converges to $\mu_x$ and $k/M\to bx(1-x)$.
For all covers one may allow $k_M=0$.  Connected covers necessarily have
$k\ge1$ for $0<m<M$.
\end{proposition}

\begin{proof}
First work under the untilted all-cover law.  The probability of $|S|=m$
is
\[
 \binom Mm \left(\frac{(M-m)!}{M!}\right)^6(1-O((M-m)^{-5})).
\]
Indeed, given a prescribed set of common fixed points the six remaining
permutations are uniform on its complement and their expected number of
additional common fixed points is $(M-m)^{-5}$.  Condition henceforth on
the exact set $S$.  By symmetry \eqref{eq:disc-residual} still holds.
The $Q_i$ are independent uniform permutations.  Fixed-radius exploration
gives the law $\mu_x$ in the limit, since a fresh outer arrow samples $S$
with probability $m/M+O(1/M)$ and unintended collisions have probability
$O(1/M)$.  Frequencies concentrate exponentially at speed $M$ by exposing
successive permutation images.  Completions at two choices are paired
by a transposition changing only $O_R(1)$ radius-$R$ balls, so Azuma's
inequality applies before imposing no additional common fixed point,
which costs a bounded factor.  Also $\mathcal R/M\to0$ in probability by
\eqref{eq:disc-residual}.  Continuity of pressure gives $p(\mu_x)=\pB+xw$,
and affinity gives the same for $\eta_x$ from the two endpoint pressures.

To obtain $\eta_x$ impose $k=0$, which costs the factor $\binom Mm^{-b}$.
Then the two sides are independent endpoint ensembles of sizes $m,M-m$.
The same exploration and concentration on each side give the desired
local limit.  The log probabilities of realizing either neighbourhood
are thus at least $-6xM\log M+o(M\log M)$ for every large $M$, giving
$h^-\ge r-6x$ for both laws.  At $\lambda_1$,
Input~\ref{input:genus-two}(a) and Lemma~\ref{lem:pressure} give
$\lambda_1 p+h^+-r\le\lambda_1\pB$.  This proves the matching upper
bounds since $\lambda_1 w=6$.

For the conditional probability under the tilt, use the all-cover
expectation with an indicator $I$ of transitivity for connected covers
and $I=1$ otherwise.  The common part $q(M\pB+mw)$ cancels.  The
denominator $\E_0[Ie^{q\mathcal R}\mid S]$ is at most $e^{o(M)}$ and at least
$1/M$ by taking $Q_1$ to be a single cycle.  On $k=0$ the residual $\mathcal R$
adds over the two sides.  On either size $N=m,M-m$ we have
$q=\lambda_1\log N+O(1)$, so the endpoint estimates imply
\[
 \binom Mm^{-b}\ \le\ \E_0[\mathbf{1}_{k=0}e^{q\mathcal R}\mid S]
 \ \le\ \E_0[\mathbf{1}_{k=0}e^{(1+\alpha)q\mathcal R}\mid S]
 \ \le\ \binom Mm^{-b}e^{o(M)} .
\]
These three quantities omit the transitivity indicator.

For the upper bound repair each pair of opposite crossings of a given
$Q_i$ by exchanging its two images.  It takes $k$ such swaps to reach
$k=0$, leaving $S$ fixed.  A swap replaces two edges, changing $\log Z_H$
by at most $4J$ by termwise comparison.  The inverse histories number at
most $\sum_{l=0}^{k_M}(bM^2)^l=e^{o(M)}$ and the weight ratio is at most
$e^{4Jqk_M}=e^{o(M)}$.  For the connected lower bound, among the preserving
tuples take $Q_1$ to be a single cycle on each side, a fraction
$1/[m(M-m)]$.  Swap images at one predetermined row on each side.
This injective operation makes $Q_1$ transitive and gives $k=1$.
Use $e^{q\mathcal R}\ge1$ on the output.  The two bounds and Stirling's formula
give the stated exponent.

Finally, at $k=0$ any fixed-width deviation from $\eta_x$ at fixed
radius costs a further factor $e^{-\Omega(M)}$ before tilting.  By
H\"older's inequality conditional on $S,k=0$ and the endpoint moments,
it still does after multiplication by $e^{q\mathcal R}$.  Repair moves frequencies
by $O_R(k_M/M)=o(1)$, and its inverse costs only $e^{o(M)}$.
The lower bounds above therefore give concentration also with the cut
condition, including on connected covers.  Without it,
Input~\ref{input:genus-two}(c) gives $\mu_x$ and the asserted limit of
$k/M$ by reading the two endpoint types of each outer arrow.
\end{proof}

Thus the second-order term at the crossing decides
between a mixture of two quotients and a single law in which the types are
interleaved along the outer generators.  At the end point of the phase of $V$
(Theorem~\ref{thm:B}(c)) the same mechanism selects the pure law $\iota$.

%% file: sections/open.tex
\section{Open phases, rational costs and finite presentability}\label{sec:open}

Let $\Phi(\lambda)$ denote the leading term $\lim(M\log M)^{-1}\log\E_0Z_H^{\lambda\log M}$
when it exists.  On an open interval where $\Phi(\lambda)=\lambda p_*-I_*$
is affine, every maximizer at an interior point has $p=p_*$ and
$h^+=r-I_*$; we call $I_*$ the cost of the open phase.  This section collects
what is known about these costs and states the two conjectures to which the
example of $V$ is relevant.

\subsection{An irrational cost at a break point}

\begin{proposition}[an irrational cost at a crossing]\label{prop:irrational}
Let $G$ consist of $j\ge2$ triangles sharing one vertex, at zero field and a
sufficiently small fixed $t>0$, and condition on connected covers.  At the critical window
$q_M=\log M/\log(1+t^3)+v+o(1)$ the local law converges, with deviation
probability $e^{-\Omega(M)}$, to an explicit law $\nu_{j,v}$ whose upper and
lower exponents coincide and equal $jy$, where $u>1$ solves
$u-u^{1-j}=e^{-v\log(1+t^3)}$ and $y=(u-1)/(u-u^{1-j})$.  For $j=2$ ($r=2$, five
vertices) and $v=0$ this gives $h^\pm(\nu_{2,0})=\sqrt5-1$ and cost $3-\sqrt5$.
\end{proposition}

To define $\nu_{j,v}$ put $A=\log(1+t^3)$ and give the root a nonempty
set $S$ of moving colours with distribution
\[
 \rho(S)=\frac{(u-1)^{|S|}}{u^j-1}.
\]
The other colours are loops.  For each unexposed arrow of a moving
colour $i$, in either direction, attach a fresh vertex with independent
type drawn from $\rho(\cdot\mid i\in S)$.  Keep the inverse of each
exposed arrow.  In particular the types seen along a moving edge are
biased by its colour.

\begin{proof}
\emph{A uniform bound after conditioning.}  We start with the uniform law on
all covers and impose transitivity when summing over types.  Gauge each triangle to one
permutation $\pi_i$ on the central fibre.  Its moving set $U_i$ has
size $d_i$.  In the even-subgraph expansion the degree-two vertices force
all three edges of each lifted path to be used together or omitted.
Thus a directed arrow of $\pi_i$ gives one undirected edge of weight
$z=t^3$ between its endpoints, retaining parallel edges.  Each fixed
point supplies a factor $1+z$.  Apart from the deterministic factor $e^{M\pB}$, where
$\pB=(2j+1)\log2+3j\log\cosh J$, and
$\exp(A\sum_i(M-d_i))$, the partition function is the even-subgraph
sum of the loopless graph of moving arrows.  Write $R\ge0$ for its
logarithm.  For any fixed $0<\epsilon<1/4$ we claim, uniformly over all
feasible moving sets $\mathcal U=(U_i)_i$,
\[
 \E_0[\exp((1+\epsilon)q_M R)\mid\mathcal U]\le e^{o(M)} .
\]

Every even set decomposes into simple cycles, including digons.
Bounding by the product of $1+z^{|\gamma|}$ over all such cycles gives
$R\le\sum_\gamma z^{|\gamma|}$.  Let $k$ be the minimum number of
arrows meeting all cycles of length at most $L=\lfloor a\log M\rfloor$.
The degree is at most $2j$, so for $2jz<1/2$
\[
 R\le C_j z^2 k+C_jM(2jz)^L .
\]
\emph{Counting the hidden arrows.}  For a minimum hitting set, each hidden arrow has a witness cycle avoiding
the other hidden arrows.  Reveal all images except the $k$ chosen ones,
first taking uniform permutations on $U_i$ without the derangement
condition.  Each hidden target must lie in the revealed ball of radius
$L$ about its source, of size at most $(2j+1)^L$.  With $k_i$ hidden
images of colour $i$ the remaining assignments are uniform among
$\prod_i k_i!$ choices.  Conditioning on derangements costs at most $3^j$.
A union bound over $\binom{jM}k$ possible sets and
$\prod_i k_i!\ge(k/(ej))^k$ give, for $k\ge1$,
\[
 \log\P_0(k\text{ is the minimum}\mid\mathcal U)
 \le -k\log M+O_j\bigl(k(1+L+\log_+(M/k))+1\bigr).
\]
Choose $t$ small so $(1+\epsilon)q_M C_jz^2\le(\log M)/4$ eventually,
then $a,\delta>0$ so small that the error for $k\ge M^{1-\delta}$
is at most $(k\log M)/2$.  Smaller $k$ contribute at most
$\exp(O(M^{1-\delta}\log M))$ before the long-cycle factor.
Since $M(2jz)^L\log M=o(M)$, this proves the claim.

\emph{The type table.}  Transitivity excludes the empty type for $M>1$.
Let $a_S$ be the frequency of $S=\{i:x\in U_i\}$ and
$y_i=\sum_{S\ni i}a_S$.  The untilted probability of this table is at
most $M!\prod_S((Ma_S)!)^{-1}\prod_i(d_i!/M!)$.  Retain the indicator
of transitivity and divide out $e^{q_M M\pB}$ from the tilt.
Stirling's formula and the moment bound give a log weight at most
\[
 M\left[H(a)+\sum_{i=1}^j
    \{1-y_i+y_i\log y_i+vA(1-y_i)\}\right]+o(M)
\]
with $H$ the Shannon entropy in nats.

\emph{Optimizing the type frequencies.}  To maximize the bracket put
$c=e^{-vA}$ and use
$y\log y-y=\sup_{s\ge0}(y\log s-s)$ with the limiting conventions at
zero.  Maximizing first over the table leaves, up to an additive constant,
\[
 \log\left(\prod_i(1+cs_i)-1\right)-\sum_i s_i .
\]
At fixed positive sum the product is uniquely maximized at equal $s_i=s$.
With $u=1+cs$ the derivative in $s$ has the sign of $c-(u-u^{1-j})$.
There is a unique optimum and the entropy maximizer is exactly $\rho$
with all $y_i=y=(u-1)/c$.

\emph{A transitive lower bound.}  Round this table to multiples of $1/M$.
All $U_i$ intersect in a common vertex and their union is the whole set.
Taking one cycle on each $U_i$ ensures transitivity, costs only
$\prod_i d_i^{-1}$ relative to the factorial bound and gives the
matching lower exponent since $R\ge0$.  There are polynomially many
tables, hence exponential concentration at $\rho$.

\emph{Local law.}  For tables near $\rho$ all $d_i$ are of
order $M$.  Exploring independent uniform permutations on $U_i$ gives
the stated conditional type probabilities with $a$ in place of $\rho$,
up to $O(1/M)$ at fixed radius, including the probability of accidental
collisions.  Exposing one image changes the conditional mean of a ball
frequency by $O(1/M)$ by pairing completions by a swap.  Azuma's inequality
gives exponential concentration, preserved by conditioning on derangements.
Given the moving sets, imposing transitivity and tilting increases the
probability of an event of original conditional probability $p$ to at most
$M^j e^{o(M)}p^{\epsilon/(1+\epsilon)}$, by the one-cycle lower bound,
the moment estimate and H\"older's inequality.  Continuity in the table
now gives the asserted limit and deviation bound.

\emph{Counting exponents.}  In a small local neighbourhood every moving fraction is close to $y$.
There are at most $2^{jM}$ assignments of moving sets and $\prod_i d_i!$
tuples per assignment, giving $h^+(\nu_{j,v})\le jy$ on shrinking the neighbourhood.
Conversely take one rounded assignment for each $M$.  The exponentially
small exceptional fraction in the untilted exploration is negligible
compared with $\prod_i d_i^{-1}$, so at least
$(1-o(1))\prod_i(d_i-1)!$ transitive tuples lie in each fixed neighbourhood.
This gives $h^-(\nu_{j,v})\ge jy$.  For $j=2$ and $v=0$, the equation
$u-u^{-1}=1$ gives $u=(1+\sqrt5)/2$.  Thus
\[
 h^\pm(\nu_{2,0})=2(u-1)=\sqrt5-1,\qquad
 r-h^+(\nu_{2,0})=2-(\sqrt5-1)=3-\sqrt5 .
\]
\end{proof}

\emph{Why this is a crossing.}  On tables near $\rho$, the one-cycle
lower bound and the conditional moment estimate give, for fixed $\delta>0$,
\[
 \P_{q_M}(R>\delta M\mid\mathcal U,\ \text{transitive})
 \le M^j\exp\{o(M)-\epsilon q_M\delta M\}.
\]
Indeed, on this event $e^{q_M R}\le e^{(1+\epsilon)q_M R-\epsilon q_M\delta M}$.
Since the tables concentrate at $\rho$, we obtain $R/M\to0$ in tilted
probability.  The pressure therefore tends to $\pB+jA(1-y)$.
As $v$ increases, $e^{-vA}$ decreases, hence so does $u$ because
$u-u^{1-j}$ is strictly increasing.  Now
\[
 y=\frac{1}{1+u^{-1}+\cdots+u^{1-j}}
\]
decreases strictly with $v$, so distinct shifts give distinct pressures.
Yet each law attains the same leading value at $\lambda=1/A$,
\[
 \frac{\pB+jA(1-y)}{A}+jy-j=\frac{\pB}{A},
\]
by the table bounds and the counting exponents above.
Thus this example is consistent with rationality on open phases.  To disprove rationality one needs an ergodic law with infinite
orbits and irrational $h^+$ that maximizes on an open interval.  A computed
irrational dimension alone does not give maximality on an interval
(compare~\cite[proof of Proposition~5.1]{ioanaTuckerDrob2026continuum}, where
irrational first $\ell^2$-Betti numbers of Gaboriau's
groups~\cite{gaboriau2000cout,gaboriau2002invariants} are used).  For a proposed normal example, Proposition~\ref{prop:truncation}
also requires a quantitative comparison with all approximable laws
satisfying the truncated relations.

\subsection{Finite blocks}

Call two edges of a cover \emph{linked} if they lie on a common simple cycle,
and the classes of the transitive closure (with their end points) the
\emph{blocks}; bridges are blocks of one edge.  For a graph $B$ let
$b(B)=\abs{E(B)}-\abs{V(B)}+1$.

\begin{proposition}[normal covers with finite blocks]\label{prop:finite-blocks}
Let $X\to G$ be a connected normal cover with kernel $N$, deck group
$\Gamma=\Fr_r/N$ and finite blocks.
\begin{enumerate}[label=(\alph*)]
\item The blocks fall into finitely many $\Gamma$-orbits; the stabilizer of a
 block $B_i$ of orbit $i$ is a finite group of some order $d_i$, and $B_i$ is a
 connected normal $d_i$-sheeted cover of $A_i=B_i/\mathrm{Stab}(B_i)$, a graph
 obtained from $G$ by splitting vertices, each edge of $G$ being used in
 exactly one $A_i$.  $\Gamma$ is the fundamental group of a finite graph of
 groups with trivial edge groups whose non-trivial vertex groups are the
 $\mathrm{Stab}(B_i)$; in particular $\Gamma$ is virtually free and finitely
 presented.
\item $h^-(\delta_N)=h^+(\delta_N)$ and
 $r-h^\pm(\delta_N)=\sum_ib(B_i)/d_i$, a rational number.
\item (\emph{isolation}) Assume $h\ne0$, or $h=0$ and $(D_{\max}-1)t_*<1$.  Fix
 $\Lambda<\infty$.  There is no sequence of normal laws $\delta_{N_j}\ne\delta_N$
 with finite blocks, each maximizing $\Psi_{\lambda_j}$ (over $\cX_r$, or
 over $\cX_r^\infty$) at some $\lambda_j\in[0,\Lambda]$, converging to $\delta_N$.
 Consequently, if on a compact interval of $\lambda$ there is at every point a
 normal maximizer with finite blocks and all accumulation points of such
 maximizers have finite blocks, then on that interval the normalized moments
 converge to a maximum of finitely many lines $\lambda p_i-I_i$ with rational
 $I_i$.
\end{enumerate}
\end{proposition}

\begin{proof}
(a) Two blocks meet in at most one vertex, and the bipartite incidence graph
$\mathcal T$ of blocks and vertices is a tree: from a cycle in $\mathcal T$,
joining in each block on it its two vertices on the cycle by a path inside
the block, one obtains a closed walk whose decomposition into simple cycles
contains a simple cycle meeting two blocks, a contradiction.  $\Gamma$ acts on
$X$ freely on vertices and preserves linking, so it acts on $\mathcal T$
without inversions, with trivial stabilizers of vertices of $X$ and of
incidences.  It is transitive on the lifts of each edge $e$ of $G$, so the
lifts of $e$ lie in one orbit of blocks; if $\gamma$ maps a lift of $e$ in a
block $B$ to another lift in $B$, then $\gamma B$ and $B$ share an edge, so
$\gamma B=B$.  Hence $\mathrm{Stab}(B)$ acts transitively on the lifts of $e$
in $B$, and freely, so it is finite of order $d_i$ (the number of these lifts),
and $B\to B/\mathrm{Stab}(B)=A_i$ is a normal $d_i$-sheeted cover in which $e$
appears once.  The orbits of vertices of $\mathcal T$ correspond to the $n$
vertices of $G$ and to finitely many block orbits, so $\Gamma\backslash\mathcal T$
is finite, and by Bass--Serre theory~\cite[Ch.~I, \S5.4]{serre1980trees} $\Gamma$
is the fundamental group of the quotient graph of groups, with vertex groups
$1$ (at vertices of $G$) and $\mathrm{Stab}(B_i)$, and trivial edge groups.
(b) By Proposition~\ref{prop:graph-of-groups} and Lemma~\ref{lem:relabel},
$h^\pm(\delta_N)=s^\pm(\Gamma)=1+\#\{\text{edges}\}-n-\sum_i1/d_i$, where the
edges of the quotient graph are the incidences modulo $\Gamma$, that is
$\sum_i\abs{V(A_i)}$ of them.  On the other hand
$b(B_i)=d_i(\abs{E(A_i)}-\abs{V(A_i)})+1$ and $\sum_i\abs{E(A_i)}=\abs{E(G)}$, so
$r-\sum_ib(B_i)/d_i=1-n+\sum_i\abs{V(A_i)}-\sum_i1/d_i$.

(c) Suppose such $\delta_{N_j}$ exist, with covers $Y_j$.  As $\Gamma$ is
finitely presented, $N\subseteq N_j$ for large $j$, so $X\to Y_j$ is a covering
with deck group $K_j=N_j/N\ne1$.  Let $L_j$ be the largest $L$ such that $N$
and $N_j$ contain the same words of length at most $L$; $L_j\to\infty$.  Let
$E_*$ be the largest number of edges of a block of $X$ and $C_G$ a constant
such that the closed walk of a word $w$ has length at most $C_G\abs w$ and a
closed walk of length $\ell$ has a word of length at most $\ell$.

\emph{Pieces.}  For large $j$ the covering is injective on every block of $X$,
since two vertices of a block with the same image are joined inside the block
by a walk of length at most $E_*$ that closes in $Y_j$ but not in $X$.  The
images of the blocks, the \emph{pieces}, partition $E(Y_j)$ (the lifts of an
edge of $Y_j$ lie in blocks that differ by elements of $K_j$), and each block
of $Y_j$ is a union of pieces.  For a block $B$ of $Y_j$ let $D_B$ be the
incidence graph of its pieces and its vertices.  Then
$b(B)=\sum_{P\subseteq B}b(P)+b(D_B)$, and for each piece type $P$ occurring in $B$ (with $d_P$, $A_P$
as in (a)), its copies number $d_B/d_P$ in $B$ (count the
lifts in $B$ of one edge of $A_P$).  With (b) for $X$ and $Y_j$ this gives
\[
 I(Y_j)-I(X)=\sum_B\frac{b(D_B)}{d_B},\qquad
 \frac{b(D_B)-1}{d_B}=\abs{E(A_B)}-\abs{V(A_B)}-\sum_{P\in\mathcal I_B}\frac{b(P)}{d_P},
\]
with $I=r-h^\pm$.  The first sum runs over block orbits of $Y_j$,
and $\mathcal I_B$ indexes the distinct piece types in $B$.  The right-hand
side of the second identity takes values in a finite set depending only on
$X$ and $G$, so if it is positive it is at least some $c_X>0$.  Maximality at
$\lambda_j$ gives $0\le I(Y_j)-I(X)\le\lambda_j(p(Y_j)-p(X))\le\Lambda\,
\abs{p(Y_j)-p(X)}$, which tends to $0$ by continuity of $p$.  Hence for large
$j$ every $b(D_B)\le1$.

\emph{Rings.}  If $b(D_B)=1$, delete from $D_B$ all vertex nodes incident
to just one piece.  Each remaining vertex node has degree at least two.
Each piece meets the other pieces in at least two distinct vertices,
since otherwise the sole attachment would be a cut vertex of $B$.
Thus the remaining graph is connected of minimum degree two and cycle
rank one, hence a cycle: $B$ is a ring of $m_B$ pieces, and
$d_B\le\abs{E(B)}\le E_*m_B$.  Let $D_Y$ be the incidence graph of all pieces
and vertices of $Y_j$; its simple cycles are the cycles of the rings.  The
covering $X\to Y_j$ induces a covering $\mathcal T\to D_Y$ of graphs (locally
bijective at piece nodes, since blocks map isomorphically, and at vertex
nodes since, for each incident piece, one lifts an incident edge
and hence the piece.  If two blocks through the same lift projected to
that piece, their isomorphisms onto the piece would lift this same edge,
forcing the blocks to coincide).  A closed walk $\gamma$ in $Y_j$ determines a closed
walk in $D_Y$ of length at most $2\abs\gamma$ (insert $P\to y\to P'$ when it
passes from a piece $P$ to a piece $P'$ at $y$), and the lift of $\gamma$ to
$X$ closes if and only if this walk lifts to a closed walk of the tree
$\mathcal T$, i.e.\ is null-homotopic in $D_Y$.  Take a word $w\in N_j\setminus
N$ of length $L_j+1$.  Its closed walk in $D_Y$ is not null-homotopic, so it
uses all edges of some ring cycle, of length $2m_B$.  Hence $2m_B\le2C_G(L_j+1)$
and
\[
 I(Y_j)-I(X)\ge\frac1{d_B}\ge\frac1{E_*C_G(L_j+1)}.
\]
\emph{Pressure.}  $\delta_N$ and $\delta_{N_j}$ give the same (deterministic)
returns to all words of length at most $L_j$, so by
Lemma~\ref{lem:ball-pressure}, $\abs{p(Y_j)-p(X)}\le Ce^{-bL_j}$ with $b>0$.  With
the previous display, $1/(E_*C_G(L_j+1))\le\Lambda Ce^{-bL_j}$, false for large
$j$.

For the consequence: normal laws form a closed set (all returns are $0$ or
$1$), limits of maximizers are maximizers ($h^+$ is upper semicontinuous and
$p$ continuous, Lemma~\ref{lem:pressure}), so by isolation and compactness
only finitely many normal laws with finite blocks occur as maximizers on the
interval; each has $h^-=h^+$ by (b), so the lower bound of
Lemma~\ref{lem:pressure} matches the upper bound.
\end{proof}

At zero field outside the high-temperature range of (c), the same
isolation would follow from a bound $p(Y_j)-p(X)\le\sum_B\rho^{m_B}/d_B$
($0<\rho<1$) for rings of $m_B$ pieces, which is what a transfer-matrix
estimate for a single ring gives once the rest of the cover is replaced by
external fields; Lemma~\ref{lem:ball-pressure} gives only $C/L_j$, which does
not beat the cost $1/(E_*C_G(L_j+1))$ for large $\Lambda$.  Establishing such a comparison at zero field outside the high-temperature range remains open here.

\subsection{Rational costs}

\begin{conjecture}[finitely many lines with rational costs]\label{conj:II}
For every fixed base, positive couplings and real field, the normalized
moments $(M\log M)^{-1}\log\E_0Z_H^{\lambda\log M}$ converge for every
$\lambda\ge0$, and the limit is the maximum of finitely many lines
$\lambda p_i-I_i$; every cost $I_i$ that is effective on an open interval
is rational.
\end{conjecture}

The three parts (existence of the limit, finitely many lines, rationality)
are separate questions.  They are known for all covers when they leave the tree phase
before connected covers do (Part~I, Theorem~B~\cite{watanabe2026partI}).
Proposition~\ref{prop:finite-blocks}(c) gives a compact-interval
version under its field or temperature and accumulation hypotheses.  The irrational cost of
Proposition~\ref{prop:irrational} lies at a break point and is consistent
with the conjecture.  For the phase of $V$, Theorem~\ref{thm:C} gives the
cost $r-1$, an integer; the leading term for $\lambda<\lin$ is not
determined.  A disproof by an irrational cost requires a branch effective on
an open interval.

\subsection{Finite presentability}

\begin{conjecture}[finite presentability of selected normal quotients]\label{conj:IV}
For every fixed base, positive couplings and real field, if the regular law
of a single normal quotient $\Fr_r/N$ maximizes $\Psi_\lambda$ at every point
of an open interval of $\lambda$ (for all covers, or for connected covers),
then $\Fr_r/N$ is finitely presented.
\end{conjecture}

Uniqueness of the maximizer is not assumed; it suffices that the same normal
law is a maximizer throughout an open interval.  Known cases: infinite
elementary amenable groups (Corollary~\ref{cor:elementary-amenable}),
normal covers with finite blocks (Proposition~\ref{prop:finite-blocks}),
quotients of upper dimension one with a virtual infinite linear image
(Theorem~\ref{thm:finite-quotients}(d), conditional on the
Lubotzky--Yao input), and the graphs of groups of
Proposition~\ref{prop:graph-of-groups}.  The groups of
Corollary~\ref{cor:matui}, which are not finitely presented, are never
selected.  The example of $V$ (Theorem~\ref{thm:C}) is finitely presented
and therefore consistent with the conjecture.  What remains open:
\begin{itemize}
\item Proposition~\ref{prop:truncation} constrains the groups $\Gamma_L$
 obtained by keeping relations of length at most $L$, but agreement up to
 every finite radius does not imply that the relations of some finite length
 generate all relations.
\item In dimension one, a non-finitely-presented candidate must exclude
 competing actions with returns close to one.  Under the Lubotzky--Yao
 hypothesis it must also have no virtual infinite linear image.
 Maximality on an open interval still requires comparison with all other
 actions.
\item In dimension larger than one, the loss of exponent when one action is
 replaced by another is not controlled.
\item If only non-normal maximizers exist on an interval, the question
 returns to Conjecture~\ref{conj:II}.
\end{itemize}
Finite presentability is not assumed to imply rationality of the cost.

\subsection{The dimension-one question}

The cases treated in Sections~\ref{sec:normal}--\ref{sec:tests} suggested the
following question: \emph{if an infinite normal quotient of upper sofic
dimension one is selected at some finite $\lambda>0$, must it be $\Z$ or
$\Dinf$?}  Corollary~\ref{cor:V-selected} answers it negatively, under
Input~\ref{input:CJM}.  Without that input, our results show only that the
regular law of $V$ would be the unique competitor of its kind
(Theorem~\ref{thm:A}, Corollaries~\ref{cor:F-V} and~\ref{cor:E-V}).  The
behaviour at $\lin$ (whether other maximizers exist) and the leading term for
$\lambda<\lin$ remain open.

\subsection{Further problems}

\begin{problem}
Assume Input~\ref{input:CJM}.  At a fixed sufficiently small $t$,
does $\beta_m$ converge to a finite limit?  This is equivalent to
Conjecture~\ref{conj:III} at $\lout(t)$ by Theorem~\ref{thm:D}.
The auxiliary sequence $z_m=\delta_m\log m$ separates three cases:
\begin{itemize}
\item If $z_m$ is unbounded, the conjecture fails there.
\item If $z_m\to0$, the conjecture holds there with $\beta=0$.
\item If $z_m$ is bounded and $\limsup z_m>0$, the bounds leave room
for the count of near-minimizers to affect $\beta_m$.
Does convergence of $z_m$ to a positive limit suffice?
\end{itemize}
Corollary~\ref{cor:many-temperatures} gives a necessary condition
when the conjecture holds along a sequence of temperatures.
\end{problem}

\begin{problem}
Determine the optimal exponent of $\abs w$ in Theorem~\ref{thm:A}(a) and the
constant $\chi$ of Proposition~\ref{prop:chi}.  Do analogous linear estimates
hold for other finitely presented groups without non-trivial finite actions
such as other Higman--Thompson groups?
\end{problem}

\begin{problem}
Give a proof of the soficity of $V$ independent
of~\cite{chaudkhariJuschenkoMuliarchyk2026sofic}, or a quantitative form
strong enough to decide the conditions of Theorem~\ref{thm:D}.
\end{problem}

%% file: appendices/expansion.tex
\section{The local high-temperature expansion}\label{app:expansion}

We record the form of the high-temperature expansion used in
Sections~\ref{sec:tests} and~\ref{sec:selection}.  It is a standard
polymer expansion; we include the argument for completeness.

Let $H$ be a finite graph of maximal degree at most $\Delta_{\max}$, with
couplings $J_e$ and a common field $h$.  With $t_e=\tanh J_e$ and
$m_h=\tanh h$,
\[
 Z_H=\prod_e\cosh J_e\,(2\cosh h)^{\abs{V(H)}}\sum_{F\subseteq E(H)}
 \prod_{e\in F}t_e\ m_h^{\,\mathrm{odd}(F)},
\]
where $\mathrm{odd}(F)$ is the number of vertices of odd degree in $(V,F)$:
expand $e^{J\sigma\sigma'}=\cosh J(1+t\sigma\sigma')$ and average the spins
under the product measure with mean $m_h$.  The sum factorizes over the
connected components of $F$, so it is a polymer gas whose polymers are the
non-empty connected edge sets $\gamma$, with activity
$\phi(\gamma)=\prod_{e\in\gamma}t_e\,m_h^{\mathrm{odd}(\gamma)}$ and
incompatibility given by sharing a vertex.

\begin{proposition}\label{prop:expansion}
There are $t_0>0$ and $C_0$, depending only on $\Delta_{\max}$, such that if
$0\le t_e\le t_0$ for every edge then
\[
 \log\sum_{F\subseteq E(H)}\prod_{e\in F}t_e\,m_h^{\mathrm{odd}(F)}
 =\sum_{x\in V(H)}\sum_{j\ge1}\kappa_j(H,x),
\]
where $\kappa_j(H,x)$ is a homogeneous polynomial of degree $j$ in the
variables $t_e$ of the edges within distance $j$ of $x$, determined by the
ball of radius $j$ about $x$ (with its edge labels), and
$\abs{\kappa_j(H,x)}\le(C_0\max_et_e)^j$.  For a simple graph the terms with
$j\le2$ are those of trees and do not depend on cycles; the first cycle
contributions have degree $3$.
\end{proposition}

\begin{proof}
A connected $j$-edge set containing $x$ is the range of a walk of
length $2j$ from $x$ (double every edge).  Thus at most
$\Delta_{\max}^{2j}$ sets occur.  At a small fixed radius $s>0$ use
the majorant activities $s^{|\gamma|}$.  Each polymer has at most
$2|\gamma|$ vertices, so
\[
 \sum_{\gamma'\text{ incompatible with }\gamma}
 s^{|\gamma'|}e^{|\gamma'|}
 \le 2|\gamma|\sum_{l\ge1}(e\Delta_{\max}^2 s)^l
 \le |\gamma|.
\]
The Koteck\'y--Preiss criterion~\cite{koteckyPreiss1986cluster}
gives absolute convergence and a bounded sum of absolute cluster
weights touching $x$, uniformly in $H$.  For the latter bound one
can add a zero-activity test polymer at $x$, incompatible exactly with
polymers containing $x$, with criterion weight $1$.
Assign each
cluster of total size $j$ to its vertices with equal weights; a cluster of
size $j$ containing $x$ lies within distance $j$ of $x$, and the sum of the
absolute values of their weights is at most
$(C_0\max t_e)^j$ by scaling from $s$ to $\max t_e\le t_0<s$.
The same bound defines the local series on an infinite
bounded-degree cover by exhaustion.  The support of a cluster of size at most two in a simple
graph has no cycle.
\end{proof}

Applied to a cover $H$ of $G$, the function $\kappa_j(H,\tilde x)$ depends
only on the projected ball of radius $j$ about $\tilde x$, so
$M^{-1}\sum_{\tilde x}\kappa_j$ is a finite linear combination of the
coordinates $t_W$ of the empirical local law with $W$ consisting of words of
length at most $2j+1$; this defines $p$ on $\cX_r$ for small $t$, and on the
regular $V$-cover of $G$ (where summing over one tree copy gives $\pV$).  The common term
$n\log(2\cosh h)+\sum_{e\in E(G)}\log\cosh J_e$ is the same for all covers.  The
coefficient of an individual monomial in the edge variables of $G$ (each
lifted edge carrying the variable of its projection) is a sum of cluster
terms supported on lifts of the monomial's support, which is the property
used in Lemma~\ref{lem:cycle-coefficient} and in the proof of
Theorem~\ref{thm:B}.  For $h\ne0$ the variable $m_h$ enters the activities;
Lemma~\ref{lem:cycle-coefficient} expresses the resulting coefficient of a
simple cycle in closed form through $a=\sech^2h$.

%% file: appendices/genus-two.tex
\section{The genus-two family}\label{app:genus-two}

The example in Corollary~\ref{cor:genus-two-chain} uses
Part~II~\cite[Theorems~7.3, 7.11 and 7.12(a), equation~(7.8)]{watanabe2026partII}
through Input~\ref{input:genus-two}.  We recall how the geometry determines
the quotient chain used in Section~\ref{sec:chains}.

Fix $v\ge24$.  On the torus $\Z/6\times\Z/v$ take the triangular lattice with
edge differences $\pm(1,0)$, $\pm(0,1)$ and $\pm(1,-1)$.  Take two copies, delete the
origin with its open star from each, and glue the two hexagonal links by
$(x,y)_1\sim(y,x)_2$; the result is orientable.  On the first side replace
the edge between $(2,0)$ and $(3,0)$ by a path of three edges through new
vertices $z_1,z_2$ and join the two common neighbours $(2,1)$ and $(3,-1)$ to
$z_1$ and $z_2$.  The resulting simple graph $G_v$ has girth three, its
triangles form a closed orientable surface $\Sigma$ of genus two with
$T=24v-8$ faces, its cycle rank is $r=T+3$, the shortest non-contractible
closed walks have length six, and six triangles around the new path form an
embedded disc $D_0$ whose one-skeleton has cycle rank six.

With a spanning tree extending one of $D_0$, the successive quotients are
\[
 \Fr_r\twoheadrightarrow\Fr_{r-6}\twoheadrightarrow\pi_1(\Sigma)
 \twoheadrightarrow\Fr_2\twoheadrightarrow\Z\twoheadrightarrow1 .
\]
The unrestricted model has six open phases.  For connected covers
the chain stops at $\Z$, which remains selected above the fourth break point.
The first arrow imposes the six face relations of $D_0$ and the second
imposes the remaining $T-6$ face relations.  In the presentation
$\pi_1(\Sigma)=\langle X_1,Z_1,X_2,Z_2\mid[X_1,Z_1][X_2,Z_2]\rangle$,
the third kills both horizontal curves $X_1,X_2$.  The last two kill
$Z_1$ and $Z_2$ in turn.  The costs $0,6,T,T+1,T+2,T+3$ are $r$ minus the exponents
$r,r-6,3,2,1,0$ of the exact homomorphism counts in Input~\ref{input:genus-two}(a).
No identification of these counts with approximate actions is needed.  The excess pressures are
$u_0=0$, $u_1=w=\log W_{D_0}(t)$ with
$W_{D_0}(t)=1+6t^3+10t^4+14t^5+16t^6+10t^7+5t^8+2t^9$, $u_2=a$ (the excess
of the universal cover of $\Sigma$), $u_3=a_0$, $u_4=a_0+b_1$, $u_5=a_{G}$,
where, as $t\downarrow0$ for fixed $v$, $a-w=(T-6)t^3+O(t^4)$,
$a_0-a=(2v-1)t^6+O(t^7)$, and $b_1=h_1t^v+O(t^{v+1})$ with $h_i$ the number
of simple cycles of length $v$ winding once vertically around side $i$.  The break
points satisfy $\lambda_1\sim t^{-3}$, $\lambda_2\sim t^{-3}$,
$\lambda_3\sim t^{-6}/(2v-1)$, $\lambda_4\sim t^{-v}/h_1$ and
$\lambda_5\sim t^{-v}/h_2$.  In the companion paper the tilt is written with
the excess $U_H=\log Z_H-M\log Z^*_B$ over the Bethe pressure; this changes
the leading term by the linear function $\lambda\pB$ and does not affect the
statements used here.